\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.28in,textheight=9.14in,headsep=16pt]{geometry}
\usepackage{amssymb}
\usepackage{microtype,needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={On Fusible Numbers},pdfauthor={Alon Amit}}
\newcommand*{\LeanRepository}{https://github.com/alonamit1729/fusible-numbers}
\newcommand{\hf}{h_{\max}}

\newcommand{\eps}{\varepsilon_0}
\newcommand{\ot}{\operatorname{ot}}
\newcommand{\F}{\mathcal F}
\newcommand{\M}{\mathcal M}
\newcommand{\Z}{\mathbb Z}
\newcommand{\fuse}{\mathbin{\sim}}

\newcommand{\pred}{\operatorname{pred}}
\newcommand{\bits}{P}
\newcommand{\domi}{\sqsubseteq}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\parthead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\allowdisplaybreaks[2]
\title{On Fusible Numbers}
\author{Alon Amit}
\date{December 17, 2026}

\newcommand{\R}{\mathcal R}

\newcommand{\fu}{\fuse}

\newcommand{\norm}[1]{N(#1)}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\topic}[1]{\parthead{#1}}
\newcommand{\id}[1]{{\small\texttt{#1}}}
\newcommand{\revision}{039676a5812ac8a3c85c63053739a80f6f3dbbba}
\newcommand{\source}[2]{\href{\LeanRepository/blob/\revision/#1}{#2}}
\newcommand{\decl}[3]{\href{\LeanRepository/blob/\revision/#1\#L#2}{\id{#3}}}
\newcommand{\gaprule}[1]{\href{\LeanRepository/blob/main/lean/Results/GapRule.lean}{\id{#1}}}
\newcommand{\gapdirect}[1]{\href{\LeanRepository/blob/main/lean/Results/GapRuleDirect.lean}{\id{#1}}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\precis}{\nu}
\newcommand{\flog}[1]{\lfloor\log_2(#1)\rfloor}
\begin{document}
\begin{abstract}
A fusible number is obtained from $0$ by repeated applications of $(a,b)\mapsto(a+b+1)/2$ with $|a-b|<1$. Erickson, Nivasch and Xu proved that the fusible numbers are well ordered, of order type $\varepsilon_0$. We describe them without reference to fusion, by a single rule on binary digits that decides the multiples of $2^{-k}$ once the multiples of $2^{1-k}$ are known. From this description we decide membership in polynomial time and show that the largest gap beyond any nonnegative integer $n$ is the first one. With the fast-growing hierarchy of Erickson, Nivasch and Xu, we locate the reciprocal of this gap strictly between $F_{\varepsilon_0}(n-2)$ and $F_{\varepsilon_0}(n-1)$ for every $n\ge3$. We sharpen the comparison to adjacent ordinal indices at input $2$ and determine when an entire dyadic grid becomes fusible. We compute the order type below every translate $x+1$ of a fusible number and all possible heights of a tree representing a given number, and we prove the conjecture of Erickson, Nivasch and Xu that every fusible number is meek. If a value, once computed, may be used in any number of later fusions, then every fusible $x$ of reduced denominator $2^k$ can be obtained with at most $2\lfloor x\rfloor+2+4k(k+1)$ fusions. Deciding whether a given number of fusions suffices is in NP, even when that number is written in binary. We also obtain sharp bounds for a particular implementation of the membership test on bounded intervals. The main results, including this description, have been formalized in Lean.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

For real numbers $a,b$ with $|a-b|<1$, write
\[
                    a\fuse b=\frac{a+b+1}{2}.
\]
We call this operation a \emph{legal fusion}. The set $\F$ of
\emph{fusible numbers} consists of $0$ and all numbers obtainable from
$0$ by finitely many legal fusions. Equivalently, a fusible number is
the value of a finite binary tree whose leaves have value $0$ and at
each of whose internal nodes the values of the two children can be
legally fused. Every fusible number is a nonnegative dyadic rational.

Erickson, Nivasch and Xu~\cite{ENX}, henceforth ENX, proved that
$\F$ is closed and well ordered, of order type $\varepsilon_0$.
The definition by fusion produces the fusible numbers one tree at a
time, however, and it does not say which dyadic rationals arise.
This paper gives a description of $\F$ in which no fusion occurs. It
consists of a single rule on binary digits. The rule decides the
multiples of $2^{-k}$ once the multiples of $2^{1-k}$ are known, so
that $\F$ is built by increasing resolution, starting from the
integers.

With this description we answer several questions left open
in~\cite[Sections 7 and 8]{ENX}. We pinpoint the rate at which the
largest gap $g(n)$ between consecutive fusible numbers beyond $n$
tends to $0$, bound the running times of the algorithms of ENX for
membership and weak successor, and prove that every height between
two attainable tree heights is itself attainable. We also prove
their conjecture that every fusible number is meek, in the sense
explained below. Beyond these questions, we decide membership in
polynomial time, determine the order type below each translate
$x+1$ of a fusible number, and find the first integer beyond which
every point of a given dyadic grid is fusible. Finally we study how
many fusions are needed to produce a number when a previously
computed value can be used more than once.

To state the rule we need two elementary facts. The positive
fusible numbers below $1$ are $1-2^{-k}$ for $k\ge1$, as we recall
in Section~\ref{sec:notation}, and $x+1$ is fusible whenever $x$
is, since $x+1=(x\fuse x)\fuse(x\fuse x)$. A \emph{power} is a number
$2^j$ with $j\in\Z$, and $\nu(t)$ denotes the least nonnegative
integer $k$ such that $2^kt$ is an integer.

\begin{theorem}[Gap rule]\label{th:rule}
Let $t>1$ be a dyadic rational with $t-1\notin\F$, and let $p<t-1<a$
be the fusible numbers nearest to $t-1$ on either side. Write
$a+1-t=d+S$, where $d$ is the largest power not exceeding $a+1-t$.
Then
\[
     t\in\F\quad\Longleftrightarrow\quad p+1-2S\in\F .
\]
Moreover $\nu(p)<\nu(a)<\nu(t)$, and $\nu(p+1-2S)=\nu(t)-1$ if $S\ne0$.
\end{theorem}
In binary notation, one strikes the leading $1$ of the distance from
$t$ up to $a+1$ and shifts the remaining digits one place to the
left. The result is the distance below $p+1$ of a number with a
smaller denominator, and $t$ is fusible exactly when that number is.

For example, take $t=9/8$. Then $t-1=1/8$ lies between the fusible
numbers $0$ and $1/2$. The distance from $9/8$ up to $3/2$ is $3/8$,
which is $0.011$ in binary. Striking the leading $1$ and shifting
gives $0.01$. The number at this distance below $1$ is $3/4$. It is
fusible, and therefore so is $9/8$. For $t=17/16$ the same steps
lead from $0.0111$ to $0.011$, and so to the number $5/8$. It is not
fusible, and neither is $17/16$.

By the last assertion of the theorem, the numbers $p$ and $a$ and
the number to be tested all have smaller denominators than $t$.
Together with the two elementary facts, the theorem therefore
decides the multiples of $2^{-k}$ once the multiples of $2^{1-k}$
are known. Read in this way it is a definition, by induction on
$k$, and no fusion occurs in it. In Section~\ref{sec:model} we take
it as the definition of a set $\M$ and determine the structure of
$\M$ directly. In particular $\M$ is closed and well ordered, and
its gaps are given by a simple formula. The main task is then to
prove that $\M$ is closed under legal fusion. This gives $\M=\F$
(Theorem~\ref{th:equal}).

The gap rule is related to a rule for building trees that was
proposed by ENX, and their conjecture about it motivated this
paper. The same number can have quite different trees. The rule of
ENX prescribes one child of each node in terms of the value of the
parent, and the other child is then determined. Let $s(x)$ be the
successor of $x\in\F$ and $m(x)=s(x)-x$. Given a prospective parent
$r\ge1$, take $x$ to be the largest fusible number at most $r-1$.
Thus
\[
                      x+1\le r<s(x)+1.
\]
Divide this interval into successive halves of what remains, starting
at the left. On the first half prescribe $s(x)$ as one child, on the
next prescribe $s^{(2)}(x)$, and so on. More precisely, for $n\ge1$ put
\[
 w_n=2^{1-n}m(x),\qquad \ell_n=s(x)+1-w_n,\qquad
 I_{x,n}=[\ell_n,\ell_{n+1}).
\]
Here $s^{(n)}$ denotes $n$ successive applications of $s$. If
$r\in I_{x,n}$, prescribing $s^{(n)}(x)$ forces the other child
to be $2r-1-s^{(n)}(x)$. A number is \emph{meek} if it has a
representation tree that follows this rule at every node of value
at least $1$. At a positive node below $1$ a child must be $0$,
since every positive fusible number is at least $1/2$. ENX
conjectured that every fusible number is meek. This conjecture is
now the following theorem.

\begin{theorem}[Meekness, {\cite[Conjecture 7.1]{ENX}}]\label{th:main}
For every $x\in\F$, every integer $n\ge1$ and every $r\in\F\cap I_{x,n}$,
there exists $z\in\F\cap[x+1-w_n,x+1)$ such that
\[
                         r=s^{(n)}(x)\fuse z.
\]
\end{theorem}
Both children of a legal fusion are strictly smaller than their
parent. Well-founded induction therefore gives a meek tree for every
fusible number.

The two theorems are connected as follows. Let $r$ be a dyadic
rational in the interior of $I_{x,n}$. Then $r-1$ lies strictly
between the consecutive fusible numbers $p=x$ and $a=s(x)$. By
\cite{ENX} the gap $m(x)$ is a power, and hence so is $w_n$. The
distance from $r$ up to $a+1$ lies strictly between $w_n/2$ and
$w_n$, so its leading binary digit is $w_n/2$, and a short
computation shows that the number tested by the gap rule is the
prescribed partner $2r-1-s^{(n)}(x)$. In the interior of each
interval, Theorem~\ref{th:main} is thus the implication from left
to right in the gap rule, read as a statement about trees. The
converse implication holds because the fusion is legal. The
intervals of ENX correspond to the position of the leading digit.
At the dividing points $\ell_n$ the two rules differ slightly, as we
explain in Sections~\ref{sec:model} and~\ref{sec:block}.

The remaining results are consequences of the description of $\F$
by the gap rule.

Let $g(n)$ be the largest gap between consecutive members of
$\F\cap[n,\infty)$. We use the fast-growing hierarchy of ENX, with
$\tau_0=1$, $\tau_{j+1}=\omega^{\tau_j}$ and
$F_{\eps}(j)=F_{\tau_j}(j)$ for $j\ge1$. The lower bound of
\cite[Theorem 1.2]{ENX} is $1/g(n)\ge F_{\eps}(n-7)$ for $n\ge8$.
The following result determines the first positive integer $j$ for
which $F_{\eps}(j)$ exceeds $1/g(n)$.

\begin{theorem}[Largest gap]\label{th:g}
For every nonnegative integer $n$, $g(n)=m(n)$. Every gap starting
at a fusible number strictly larger than $n$ has length at most
$g(n)/2$. For $n\ge3$,
\[
       F_{\eps}(n-2)<\frac1{g(n)}< F_{\eps}(n-1).
\]
\end{theorem}

The \emph{weak successor} of a rational $r$ is the least fusible
number at least $r$. Its \emph{strict successor} is the least one
greater than $r$. We measure input length by the combined binary
lengths of the numerator and denominator.

\begin{theorem}[Binary algorithms]\label{th:poly}
Membership in $\F$ is decidable in polynomial time. For dyadic input,
the weak successor is computable in polynomial time. For arbitrary
rational input, both successors are computable in time polynomial in
the sum of the input and output lengths.
\end{theorem}

The \emph{height} of a tree is the number of edges on a longest
path from the root to a leaf. ENX proved that the heights of trees
representing any $z\in\F$ have a maximum $\hf(z)$ and that
$m(z)=2^{-\hf(z)-1}$. Recall that $2^{-\nu(z)}$ is the spacing of the coarsest
dyadic grid containing $z$.

\begin{theorem}[Heights]\label{th:h}
The heights of trees representing $z\in\F$ are exactly the integers in
\[
  [\,\max\{\nu(z),\lceil2z\rceil\},\,\hf(z)\,].
\]
The tree obtained by always using the split prescribed by ENX
attains the maximum.
\end{theorem}

Let $o(x)$ be the order type of $\F\cap[0,x)$ and put
$\iota(x)=1+o(x)$, with ordinal addition in this order.
The shift gives $0$ the index $1$ and leaves infinite indices
unchanged. ENX give the following recurrence for the meek numbers
\cite[Section 7.1]{ENX}.

\begin{theorem}[Initial segments]\label{th:cuts}
For every $x\in\F$ we have $\iota(x+1)=\omega^{\iota(x)}$.
In particular $o(n)=\tau_n$ for every positive integer $n$.
\end{theorem}

The binary algorithms in Theorem~\ref{th:poly} differ from the
searches of ENX. For their searches we count each recursive call,
including the initial one.

\begin{theorem}[Running times of the ENX searches]\label{th:searchintro}
On $p/2^k$ with $p,k\ge0$ integers, the weak successor search makes
at most $3^{p+1}$ calls. With memoization it takes $O((p+1)^2)$
arithmetic operations on numbers of $O(k+\log(p+2))$ bits.
The same bounds apply to the search in the membership algorithm
after its dyadic test. For every integer $j\ge0$ the unmodified search on $2^j$ makes exactly
$2^j+1$ calls.
\end{theorem}

Write $h(x)=\hf(x)$. Two refinements of the gap theorem concern
the ordinal index and the spacing of the grid.

\begin{theorem}[Adjacent ordinal indices]\label{th:adjintro}
For $n\ge4$, put $A=\tau_{n-2}$ and $k=h(n-1)$. Then
\[
            F_A(k-1)<h(n)<1/g(n)<F_{A+1}(2).
\]
In particular, at input $2$ the reciprocal gap lies strictly between
$F_A(2)$ and $F_{A+1}(2)$.
\end{theorem}

\begin{theorem}[Full grids]\label{th:gridintro}
For nonnegative integers $n,k$, every multiple of $2^{-k}$ from
$n$ onward is fusible if and only if $k\le h(n)+1$. At
$k=h(n)+2$ the only missing point on that entire grid from $n$
onward is $n+2^{-k}$.
\end{theorem}

A \emph{fusion program} starts with $0$ and stores the result of
each legal fusion. Each step may use any two stored values, possibly
the same one twice. Let $\sigma(x)$ be the least number of steps
needed to obtain $x$, with $\sigma(x)=\infty$ if none exists.

\begin{theorem}[Shared representations]\label{th:shareintro}
For $x\in\F$, put $n=\lfloor x\rfloor$ and $k=\nu(x)$. Then
\[
       2n+\lfloor k/3\rfloor\le \sigma(x)\le 2n+2+4k(k+1).
\]
For rational $x$ and an integer budget $B$ given in binary, the
problem of deciding whether $\sigma(x)\le B$ belongs to $\mathsf{NP}$.
\end{theorem}

The final result concerns a particular implementation of the binary
test. Its cost counts arithmetic on bits and passes over lists of
records, charging for the width of each address.

\begin{theorem}[Cost on bounded intervals]\label{th:costintro}
Fix an integer $B\ge2$. On rational inputs in $[0,B)$ the worst cost
of the implementation with cached carries, narrow addresses and
binary gcd reduction is $\Theta(N^2\log N)$ in this model, for
membership and for each successor. The budget $N$ counts input bits
for membership and input plus reduced output bits for either successor.
\end{theorem}

Here is the plan of the paper. Section~\ref{sec:notation} describes a single fusion, applies the
splitting rule of ENX in an example and sets up the notation for
gaps and binary digits. Section~\ref{sec:model}
defines a set $\M$ of dyadic rationals by a single rule on binary
digits, passing from each dyadic grid to the next, and determines
its structure. Section~\ref{sec:nested} derives a test that reads
the digits one at a time and proves that acceptance persists
when digits are deleted or moved to the right. Section~\ref{sec:block}
derives the splitting rule of ENX within $\M$ from the gap rule,
giving $\M\subseteq\F$.

For the reverse inclusion, Section~\ref{sec:cut} assumes a least
missing fusion. Section~\ref{sec:exchange} compares two paths in its
input trees by exchanging parts of the trees. Section~\ref{sec:projection}
rounds the inputs to a common grid and finds restrictions on the
spacing of nearby points. Section~\ref{sec:descent} doubles the grid
spacing until these restrictions give a contradiction.
Section~\ref{sec:conclusion} concludes that $\M=\F$, proves
Theorems~\ref{th:rule} and~\ref{th:main}, and identifies the meek
numbers.

Section~\ref{sec:height} determines the attainable heights and
Section~\ref{sec:cuts} computes the order types of initial segments.
Section~\ref{sec:largest} locates the largest gap and encodes the
states of the digit test by ordinals. Section~\ref{sec:hardy}
compares their descent with a Hardy computation to bound the
reciprocal gap from above. Section~\ref{sec:alg} gives the binary
algorithms and corrects the recursive successor formula in
\cite[Table 3]{ENX}. Section~\ref{sec:printed} bounds the running
times of the original searches.

Section~\ref{sec:diag} proves the lower gap estimate by constructing
long descents. Section~\ref{sec:single} sharpens the comparison to
adjacent ordinal indices and handles the small integers.
Section~\ref{sec:grid} locates the smallest outgoing gap on a finite
grid and determines where an infinite grid becomes full.

Section~\ref{sec:sharing} turns the digit test into a fusion program.
Section~\ref{sec:frontier} finds the largest output possible with
a prescribed precision and gate budget. Section~\ref{sec:ray} shows
when adding $1/2$ costs exactly one more gate. Section~\ref{sec:quadratic}
proves the quadratic bound on the excess over $2n$, and
Section~\ref{sec:certs} gives short certificates for the budget problem.

Section~\ref{sec:work} counts the work of a scan. Section~\ref{sec:depth}
relates its stopping point to the gaps and shows how to save the
result of a carry. Section~\ref{sec:quick} analyzes address widths
and fraction reduction and proves the fixed-range cost estimate.
Section~\ref{sec:open} lists remaining questions. Section~\ref{sec:lean}
describes the formal proofs and how to check them.

This work was done substantially by AI systems. Their contributions
are described under ``AI provenance'' at the end of the paper.

\section{Preliminaries}\label{sec:notation}

This section collects what the later arguments take for granted.
We begin with the geometry of a single fusion and what it implies
below $1$. We then fix the vocabulary for gaps, apply the splitting
rule of ENX by hand in one example, and set up the notation for
binary digits.

\subsection{One fusion}
A fusion is a midpoint. The number $a\fuse b$ lies halfway between
$a$ and $b+1$, and also halfway between $b$ and $a+1$. Consequently,
whenever $a\le b$ and $r=(a+b+1)/2$, we have
\begin{equation}\label{eq:legal}
 r-b=a-(r-1)=\tfrac12(1-b+a).
\end{equation}
The parent $r$ lies as far above its larger child as the smaller
child lies above $r-1$, and the fusion is legal exactly when this
common distance is positive. Thus legality is equivalent to $b<r$,
and also to $a>r-1$. In a legal fusion both children lie in the
interval $(r-1,r)$, at equal distances from its midpoint, so that
$a\le r-1/2\le b$.

Two consequences will be used without comment. First, both children
of a legal fusion are smaller than their parent, so statements
about fusible numbers can be proved by induction on trees. Second,
every positive fusible number is at least $1/2$. If such a number $r$
is below $1$, its smaller child is at most $r-1/2<1/2$ and is
therefore $0$. The positive fusible numbers below $1$ are thus
obtained from $0$ by repeatedly replacing $t$ by $0\fuse t=(1+t)/2$.
They are
\[
   \tfrac12,\ \tfrac34,\ \tfrac78,\ \ldots,\ 1-2^{-k},\ \ldots
\]
and they increase to $1=\tfrac12\fuse\tfrac12$. This is the first
unit of $\F$.

\subsection{Limits, isolated points and gaps}
The first unit already shows the two kinds of points that occur in
$\F$. For a set $S\subseteq[0,\infty)$, we call $t\in S$ a
\emph{limit} if it is approached by points of $S$ strictly below
it. All other points of $S$ are \emph{isolated}. In $\F\cap[0,1]$
the point $1$ is a limit, the first one, and every other point is
isolated.

Suppose that $S$ is closed and well ordered. Write $s(t)$ for the
successor of $t\in S$, when it exists, and $m(t)=s(t)-t$ for the
length of the gap that follows $t$. An isolated point other than
the minimum has an immediate predecessor $\pred(t)$, by closedness.
The set $\F$ is closed and well ordered by~\cite{ENX}, and in its
first unit
\[
   \pred(1-2^{-k})=1-2^{1-k},\qquad
   s(1-2^{-k})=1-2^{-k-1},\qquad m(1-2^{-k})=2^{-k-1}
\]
for $k\ge1$. Each gap is half as long as the one before it.
According to the successor formula of \cite[Corollary 2.13]{ENX},
the same happens after every fusible number $x$. For $n\ge0$,
\[
        s^{(n)}(x)=x+(2-2^{1-n})m(x).
\]
The successors of $x$ are thus spaced like the points of the first
unit, on the scale $2m(x)$ instead of $1$, and they increase
to $x+2m(x)$.

In the introduction and in this section the symbols $s$, $m$ and
$\pred$ refer to $\F$. From the next section until we prove
$\M=\F$, they refer to the set $\M$ defined there.

\subsection{The split prescribed by ENX in an example}
Figure~\ref{fig:intervals} shows the splitting rule of ENX described
in the introduction. Given $r\ge1$, one first finds the largest
fusible number $x$ at most $r-1$. Then $r$ lies in $[x+1,s(x)+1)$,
which is the gap after $x$ moved up by $1$, together with its left
endpoint. The points $\ell_n$ divide this interval into successive
halves of what remains, and on the $n$th piece the rule prescribes
the $n$th successor of $x$ as one child.

\begin{figure}[!ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(372,49)
\put(20,18){\line(1,0){332}}
\put(20,14){\line(0,1){9}}
\put(186,14){\line(0,1){9}}
\put(269,14){\line(0,1){9}}
\put(310.5,14){\line(0,1){9}}
\put(331.25,14){\line(0,1){9}}
\put(341.625,14){\line(0,1){9}}
\put(346.8125,14){\line(0,1){9}}
\put(352,14){\line(0,1){9}}
\put(20,3){\makebox(0,0){\small $x+1$}}
\put(186,3){\makebox(0,0){\small $\ell_2$}}
\put(269,3){\makebox(0,0){\small $\ell_3$}}
\put(310.5,3){\makebox(0,0){\small $\ell_4$}}
\put(352,3){\makebox(0,0){\small $s(x)+1$}}
\put(103,32){\makebox(0,0){\small $s(x)$}}
\put(227.5,32){\makebox(0,0){\small $s^{(2)}(x)$}}
\put(289.75,32){\makebox(0,0){\small $s^{(3)}(x)$}}
\put(328,32){\makebox(0,0){\small $\cdots$}}
\end{picture}
\caption{The prescribed child on each interval. A dividing point belongs to the interval on its right.}
\label{fig:intervals}
\end{figure}

Recall that a number is meek if it has a tree that follows this
rule at every node of value at least $1$. We write $X$ for the set
of meek numbers, denoted by $\F''$ in~\cite{ENX}. The \emph{tame}
numbers of \cite[Section 4]{ENX} obey a different rule and form a
proper subset of $\F$. They play no role here.

To see what this rule asks for, consider the number $65/32$. It can
be produced in two quite different ways,
\begin{equation}\label{eq:example}
        \frac{65}{32}
        =\frac32\fuse\frac{25}{16}
        =\frac98\fuse\frac{31}{16}.
\end{equation}
All four inputs are fusible. For the first pair, $3/2=1\fuse1$ and
$25/16=(3/4)\fuse(11/8)$, where $11/8=(3/4)\fuse1$. For the second,
$9/8=(1/2)\fuse(3/4)$, and starting at $3/2$ and fusing with $1$
three times gives $7/4$, $15/8$ and $31/16$.

Which pair does the rule of ENX select? Here $r-1=33/32$, and we need the
fusible numbers on either side of it. The one below is $x=1$, and
the one above is $s(1)=9/8$. Indeed, by~\eqref{eq:legal} a fusible
number strictly between $1$ and $9/8$ would have its smaller child
in $(0,5/8)$, hence equal to $1/2$. The larger child would then lie
strictly between $1/2$ and $3/4$, which is impossible. So
$m(1)=1/8$, the interval of Figure~\ref{fig:intervals} is
$[2,17/8)$, and its first piece is $I_{1,1}=[2,33/16)$. Since
$65/32$ lies in this piece, the rule prescribes $s(1)=9/8$ as one
child, and this forces $31/16$ as the other. It selects the second
pair.

The example shows three things. First, the rule of ENX cannot be
applied at $r$ without knowing the gap of $\F$ around $r-1$. The
fusible numbers in each unit interval are governed by the gaps in
the unit below. This dependence is the subject of the paper, and the
gap rule of Section~\ref{sec:model} expresses it without mentioning
fusion or trees. Second, we found $s(1)$ by an argument that does
not reach far. Already $s(2)=2+2^{-10}$, as we shall see in
Section~\ref{sec:nested}, and for the gap after $3$ only bounds can
be given (Section~\ref{sec:single}). What is needed is a description
of all gaps at once. The set $\M$ provides it. Third, a fusible
number does not determine its tree, and the rule of ENX does not
choose a short one. With the subtrees just described, the first
tree has height $5$, the least possible for a number with
denominator $32$, and the second has height $7$. By
Theorem~\ref{th:h}, following this rule at every node gives the
tallest tree. We return to this example in Section~\ref{sec:block},
at the dividing point $33/16$.

\subsection{Binary notation}
The rules of the next two sections act on distances written in
binary. They remove the leading digit of a distance, or read its
digits one at a time. We therefore need names for the place value
of the last digit of a number and for the list of its nonzero
digits.

Throughout, a \emph{power} means $2^j$ with $j\in\Z$. Each nonzero
dyadic rational $t$ has a unique representation $t=b2^{-k}$ with $b$
odd and $k\in\Z$. Write
\[
        L(t)=2^{-k},\qquad e(t)=k,\qquad
        L(0)=\infty,\qquad \lambda(t)=\min\{1,L(t)\}.
\]
Thus $L(t)$ is the place value of the last nonzero binary digit
of $t$. For instance $L(3/8)=1/8$ and $L(4)=4$. For a power $p$,
the condition $t\in p\Z$ is equivalent to $p\le L(t)$. The
truncated value $\lambda(t)$ agrees with $L(t)$ unless $t$ is an
integer, where it equals $1$. Recall that $\nu(t)$ is the least
nonnegative integer $k$ such that $2^kt$ is an integer. Thus
$\lambda(t)=2^{-\nu(t)}$ for dyadic $t\ge0$. For $k\ge0$ let
\[
     \Gamma_k=2^{-k}\Z_{\ge0}=\{t\ge0:\ t\text{ dyadic},\ \nu(t)\le k\}
\]
be the grid of spacing $2^{-k}$. Then $\lambda(t)$ is the spacing
of the coarsest of these grids containing $t$.

The \emph{bits} of a nonnegative dyadic $D$ are the distinct powers
$d_1>\cdots>d_k$ whose sum is $D$. We put $\bits(D)=k$, allowing
the empty list for $0$. For $D>0$ we call $d_1$ its \emph{leading
bit}.

In Section~\ref{sec:nested} we shall compare two distances that are
read bit by bit, and there the numerical order is of little use. For
example, $1-1/2$ is fusible and $1-3/8$ is not, although
$3/8<1/2$. What matters is how many bits a distance has and how
large each of them is. If the bits of $E$ are $e_1>\cdots>e_l$, write $D\domi E$ when
$k\le l$ and $d_i\le e_i$ for $1\le i\le k$. We then say that $D$
is \emph{dominated} by $E$. Equivalently, for each power $p$ the
number of bits at least $p$ in $D$ is at most the corresponding
number in $E$. For the reverse implication take $p=d_i$ for each
$i$. In particular one may delete bits or decrease their sizes
while preserving their strict order. For instance,
$5/16=1/4+1/16$ is dominated by $3/8=1/4+1/8$. In contrast $3/8$
is not dominated by $1/2$, since the former has two bits and the
latter only one.

We shall often use
\begin{equation}\label{eq:tail}
     D/2\domi D,\qquad 2(D-d_1)\domi D\quad(D>0).
\end{equation}
The second relation follows from $2d_{i+1}\le d_i$. It says that
removing the leading bit and doubling the rest, as the gap rule
does, gives a number dominated by the original one.

\section{A set defined by binary digits}\label{sec:model}

We define a set $\M$ of dyadic rationals without using fusion.
For earlier descriptions of binary digits in small intervals and of
gaps between meek numbers, see the notes in~\cite{OEIS}. The
definition proceeds by increasing resolution. The multiples of
$2^{-k}$ are decided after those of $2^{1-k}$, in increasing order,
and each decision refers only to numbers decided earlier. When a
new point $t>1$ is reached, the point $t-1$ has already been decided
on the same grid. If it was accepted, so is $t$. If it was rejected,
we look for its two neighbors among the points accepted on the
preceding grid, and they determine the question to be asked about
$t$. We shall prove that no later grid inserts a point of $\M$
between two such neighbors.

\begin{definition}[Gap rule]\label{def:model}
Define sets $\M_k\subseteq\Gamma_k$ by induction on $k$. Put
$\M_0=\Gamma_0$, the set of nonnegative integers. For $k\ge1$ put
$\M_k\cap\Gamma_{k-1}=\M_{k-1}$ and decide the remaining points
$t\in\Gamma_k\setminus\Gamma_{k-1}$ in increasing order as follows.
\begin{itemize}
\item[\rm(M0)] If $t<1$, then $t\in\M_k$ exactly when $t=1-2^{-k}$.
\item[\rm(M1)] If $t>1$ and $t-1\in\M_k$, then $t\in\M_k$.
\item[\rm(M2)] If $t>1$ and $t-1\notin\M_k$, let $p<t-1<a$ be the
members of $\M_{k-1}$ nearest to $t-1$ on either side. Write
\[
                a+1-t=d+S
\]
with leading bit $d$. Then $t\in\M_k$ exactly when
$p+1-2S\in\M_{k-1}$.
\end{itemize}
Finally put $\M=\bigcup_{k\ge0}\M_k$.
\end{definition}

Call $a+1$ a \emph{wall} if $a\in\M$. In (M2) the number $t$ lies
strictly between the walls $p+1$ and $a+1$, and $a+1-t$ is its
\emph{depth} below the upper wall. The rule removes the leading bit
of the depth and doubles what remains. The result $2S$ is read as
a depth below the lower wall, where it describes a number with a
smaller denominator. In binary notation one strikes the leading $1$
of the depth and shifts the remaining digits one place to the left.
We call (M2) the \emph{gap rule}, since it applies when $t-1$ falls
into a gap of the set constructed so far.

\begin{lemma}\label{lem:welldef}
Definition~\ref{def:model} is well defined. In {\rm(M2)} the points
$p$ and $a$ exist, and $p+1-2S$ is an element of $\Gamma_{k-1}$
with $p<p+1-2S<t$. Moreover $\M\cap\Gamma_k=\M_k$ for every $k$,
and $x\in\M$ implies $x+1\in\M$.
\end{lemma}
\begin{proof}
The integers on either side of $t-1$ belong to $\M_{k-1}$, so $p$
and $a$ exist and $a-p\le1$. The depth $E=a+1-t$ belongs to
$\Gamma_k$ and $0<E<a-p\le1$. Hence $2S\in\Gamma_{k-1}$, and
$S<d$ gives $2S<E<1$. Thus $p<p+1-2S\le p+1<t$. In (M1) and
(M2) the number $t-1$ belongs to $\Gamma_k\setminus\Gamma_{k-1}$
and was decided before $t$. The sets $\M_k$ are nested by
construction. Finally, let $x\in\M$. If $x$ is an integer, so is $x+1$.
Otherwise $x+1\in\M$ by (M1) at the level $k=\nu(x)$.
\end{proof}

\subsection{The first grids}
Every half-integer belongs to $\M$, the point $1/2$ by (M0)
and the others by (M1). On the next grid $1/4$ is excluded and
$3/4$ is included. For $t=5/4$ we have $t-1=1/4\notin\M$. The nearest
members of $\M_1$ are $0$ and $1/2$, and the depth of $5/4$ below
the wall $3/2$ is the single bit $1/4$. So $S=0$, and $5/4\in\M$
because $0+1\in\M$. The remaining multiples of $1/4$ follow from
(M1). Thus $\M_2$ consists of all multiples of $1/4$ except
$1/4$ itself.

For $t=9/8$ the same two walls $1$ and $3/2$ apply. The depth is
$3/8=1/4+1/8$, and
\[
        1-2\cdot\tfrac18=\tfrac34\in\M,
        \qquad\text{so}\qquad \tfrac98\in\M .
\]
For $t=17/16$ the depth is $7/16=1/4+3/16$. Now
$1-2\cdot3/16=5/8$ is not of the form $1-2^{-k}$, and
$17/16\notin\M$. In binary notation the three decisions read as
follows.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{ccccc}
\hline
$t$ & depth $\tfrac32-t$ & doubled remainder $2S$ & test $1-2S$ & decision\\
\hline
$5/4$ & $(0.01)_2$ & $0$ & $1$ & accepted\\
$9/8$ & $(0.011)_2$ & $(0.01)_2$ & $3/4$ & accepted\\
$17/16$ & $(0.0111)_2$ & $(0.011)_2$ & $5/8$ & rejected\\
\hline
\end{tabular}
\end{center}
All three questions are answered in the first unit. Passing from
$9/8$ to $17/16$ adds one binary digit to the depth, and this digit
reappears in the number tested.

\subsection{The first two units}
By (M0),
\[
       \M\cap[0,1]=\{0,\tfrac12,\tfrac34,\tfrac78,\ldots\}\cup\{1\}.
\]
For dyadic $1<t<2$, write $2-t=2^{-j}+S$ with $j\ge1$ and
$0\le S<2^{-j}$. If $S=0$, then $t-1=1-2^{-j}$ and $t$ is a wall.
Otherwise $t-1$ lies strictly between $1-2^{1-j}$ and $1-2^{-j}$,
which are the nearest members of $\M$ on every grid containing
both. The upper wall is $2-2^{-j}$, at depth $S$. If $S=d+S'$
with leading bit $d$, the rule replaces $t$ by
\[
          2-2^{1-j}-2S' .
\]
For $j\ge2$ this has the same form, with $j-1$ in place of $j$
and $2S'$ in place of $S$. For $j=1$ it equals $1-2S'$, which
belongs to $\M$ exactly when $2S'$ is zero or a single bit.
Each application removes one bit of $S$, and doubling preserves
the number of bits. Thus
\begin{equation}\label{eq:second}
 \M\cap(1,2]=\{2\}\cup
 \{2-2^{-j}-S:j\ge1,\ 0\le S<2^{-j},\ \bits(S)\le j+1\},
\end{equation}
where $S$ ranges over dyadics. For fixed $j$ the largest possible
$S$ is the sum of the first $j+1$ powers below $2^{-j}$. Hence the
first point above $2-2^{1-j}$ is $2-2^{1-j}+2^{-(2j+1)}$. For
instance $9/8$ and $3/2+1/32$ belong to $\M$, and no point of $\M$
lies strictly between $1$ and $9/8$ or strictly between $3/2$ and
$3/2+1/32$. A point $2-2^{-j}-S$ in~\eqref{eq:second} can be
approached from below within $\M$ precisely when $\bits(S)\le j$.
In that case one can append an arbitrarily small bit. If all $j+1$
bits have been used, any sufficiently small increase of $S$
retains these bits and adds at least one more. Thus $5/4$ and
$11/8$ are limits of $\M$, while $9/8$ is isolated.

\parthead{An example in the third unit}
Take $t=2+2^{-10}$. Here $t-1$ lies between $1$ and $9/8$, so the
walls are $2$ and $17/8$. The depth of $t$ below $17/8$ is
$1/8-2^{-10}$, the sum of the seven powers from $2^{-4}$ to
$2^{-10}$. Striking the first and doubling the rest gives the depth
of the new number below $2$. Continuing in the same way, we obtain
the numbers
\[
  \frac{2049}{1024}\ \longrightarrow\ \frac{961}{512}
  \ \longrightarrow\ \frac{465}{256}
  \ \longrightarrow\ \frac{217}{128}
  \ \longrightarrow\ \frac{93}{64}
  \ \longrightarrow\ \frac{31}{32}.
\]
The gaps entered are
$(1,\tfrac98)$, $(\tfrac78,\tfrac{15}{16})$,
$(\tfrac34,\tfrac78)$, $(\tfrac12,\tfrac34)$ and $(0,\tfrac12)$.
Each step halves the denominator. The last number is of the form
$1-2^{-k}$, so $2+2^{-10}\in\M$. For $2+2^{-11}$ the first step
gives $2-2^{-4}-S$, where $S$ is the sum of the six powers from
$2^{-5}$ to $2^{-10}$. By~\eqref{eq:second} with $j=4$ this
number is not in $\M$, and neither is $2+2^{-11}$.

\parthead{Two other readings of the rule}
In (M2) put $m=a-p$ and $C=a+m-2d$. A direct computation gives
\begin{equation}\label{eq:rulefusion}
     t=C\fuse(p+1-2S),\qquad (p+1-2S)-C=1-2m+2(d-S).
\end{equation}
We shall see that $m$ is a power with $2m\le1$, so that $d\le m/2$,
and that $C\in\M$. The difference in~\eqref{eq:rulefusion} then lies
in $(1-2m,1-m]$. So the rule tests one particular legal fusion
producing $t$.

The rule also has a geometric description. Put $V=p+1$ and
$W=a+1$. For each power $w\le m$, the numbers $t$ whose depth
below $W$ has leading bit $w/2$ fill the interval $(W-w,W-w/2]$.
On this interval the rule is the affine map
$t\mapsto 2t-(2W-V-w)$ onto $(V-w,V]$, of slope $2$. We shall see
that no point of $\M$ enters the gap between $p$ and $a$ at a finer
resolution. Thus the part of $\M$ in $(W-w,W-w/2]$ is a copy of the
part in $(V-w,V]$, reduced by the factor $1/2$. See
Figure~\ref{fig:copies}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.92cm]
\definecolor{ca}{RGB}{31,119,180}
\definecolor{cb}{RGB}{214,96,20}
\definecolor{cc}{RGB}{44,140,60}
\draw[line width=0.5pt] (-0.2,0) -- (13.2,0);
\draw[line width=0.70pt] (0.0000,0) -- (0.0000,0.34);
\draw[line width=0.70pt] (3.2500,0) -- (3.2500,0.26);
\draw[line width=0.70pt] (4.8750,0) -- (4.8750,0.26);
\draw[line width=0.70pt] (5.6875,0) -- (5.6875,0.20);
\draw[line width=0.70pt] (6.0938,0) -- (6.0938,0.20);
\draw[line width=0.50pt] (6.2969,0) -- (6.2969,0.14);
\draw[line width=0.50pt] (6.3984,0) -- (6.3984,0.14);

\draw[line width=0.70pt] (6.5000,0) -- (6.5000,0.34);
\draw[line width=0.70pt] (8.1250,0) -- (8.1250,0.26);
\draw[line width=0.70pt] (8.9375,0) -- (8.9375,0.20);
\draw[line width=0.70pt] (9.3438,0) -- (9.3438,0.20);
\draw[line width=0.50pt] (9.5469,0) -- (9.5469,0.14);
\draw[line width=0.50pt] (9.6484,0) -- (9.6484,0.14);
\draw[line width=0.50pt] (9.6992,0) -- (9.6992,0.14);
\draw[line width=0.70pt] (9.7500,0) -- (9.7500,0.26);
\draw[line width=0.70pt] (10.5625,0) -- (10.5625,0.20);
\draw[line width=0.70pt] (10.9688,0) -- (10.9688,0.20);
\draw[line width=0.50pt] (11.1719,0) -- (11.1719,0.14);
\draw[line width=0.50pt] (11.2734,0) -- (11.2734,0.14);
\draw[line width=0.50pt] (11.3242,0) -- (11.3242,0.14);
\draw[line width=0.70pt] (11.3750,0) -- (11.3750,0.26);
\draw[line width=0.70pt] (11.7812,0) -- (11.7812,0.20);
\draw[line width=0.50pt] (11.9844,0) -- (11.9844,0.14);
\draw[line width=0.50pt] (12.0859,0) -- (12.0859,0.14);
\draw[line width=0.50pt] (12.1367,0) -- (12.1367,0.14);
\draw[line width=0.70pt] (12.1875,0) -- (12.1875,0.20);
\draw[line width=0.50pt] (12.3906,0) -- (12.3906,0.14);
\draw[line width=0.50pt] (12.4922,0) -- (12.4922,0.14);
\draw[line width=0.50pt] (12.5430,0) -- (12.5430,0.14);
\draw[line width=0.70pt] (12.5938,0) -- (12.5938,0.20);
\draw[line width=0.50pt] (12.6953,0) -- (12.6953,0.14);
\draw[line width=0.50pt] (12.7461,0) -- (12.7461,0.14);
\draw[line width=0.50pt] (12.7969,0) -- (12.7969,0.14);
\draw[line width=0.50pt] (12.8477,0) -- (12.8477,0.14);
\draw[line width=0.50pt] (12.8984,0) -- (12.8984,0.14);
\draw[line width=0.50pt] (12.9492,0) -- (12.9492,0.14);
\draw[line width=0.70pt] (13.0000,0) -- (13.0000,0.34);
\draw[line width=1.3pt] (6.5,-0.12) -- (6.5,0.5);
\draw[line width=1.3pt] (13,-0.12) -- (13,0.5);
\draw[densely dashed,gray,line width=0.5pt] (6.5,0.5) -- (6.5,2.55);
\draw[densely dashed,gray,line width=0.5pt] (13,0.5) -- (13,1.25);
\node[below] at (0,-0.1) {\small$\frac12$};
\node[below] at (3.25,-0.1) {\small$\frac34$};
\node[below] at (4.875,-0.1) {\small$\frac78$};
\node[below] at (6.5,-0.1) {\small$V=1$};
\node[below] at (9.75,-0.1) {\small$\frac54$};
\node[below] at (11.375,-0.1) {\small$\frac{11}{8}$};
\node[below] at (13,-0.1) {\small$W=\frac32$};
\draw[ca,line width=3pt] (0.05,1.3) -- (6.42,1.3);
\draw[cb,line width=3pt] (3.30,1.75) -- (6.42,1.75);
\draw[cc,line width=3pt] (4.925,2.2) -- (6.42,2.2);
\node[ca,anchor=west,inner sep=2pt] at (6.62,1.3) {\small $w=m$};
\node[cb,anchor=west,inner sep=2pt] at (6.62,1.75) {\small $w=\frac m2$};
\node[cc,anchor=west,inner sep=2pt] at (6.62,2.2) {\small $w=\frac m4$};
\draw[ca,line width=3pt] (6.58,0.85) -- (9.75,0.85);
\draw[cb,line width=3pt] (9.80,0.85) -- (11.375,0.85);
\draw[cc,line width=3pt] (11.425,0.85) -- (12.1875,0.85);
\node at (12.6,0.85) {$\cdots$};
\draw[ca,->,line width=0.8pt] (1.6,1.42) .. controls (3.0,4.0) and (8.6,4.0) .. (9.0,0.99);
\draw[cb,->,line width=0.8pt] (4.1,1.87) .. controls (5.2,3.8) and (10.0,3.8) .. (10.6,0.99);
\draw[cc,->,line width=0.8pt] (5.7,2.32) .. controls (6.8,3.6) and (11.3,3.6) .. (11.8,0.99);
\end{tikzpicture}
\caption{The gap $(p,a)=(0,\frac12)$ and the walls $V=1$, $W=\frac32$,
with $m=\frac12$. The ticks are the points of $\M$ with denominator at
most $128$ up to $V$ and at most $256$ beyond it, so that every tick
strictly between the walls is the copy of a tick on the left. Each
arrow reduces by the factor $\frac12$. The part of
$\M$ in $(1,\frac54]$ is a copy of the part in $(\frac12,1]$, the part
in $(\frac54,\frac{11}{8}]$ of that in $(\frac34,1]$, and so on.}
\label{fig:copies}
\end{figure}

With $x=p$ and $s(x)=a$, these are the intervals of
Figure~\ref{fig:intervals}, except at their endpoints. The rule of
ENX divides $[V,W)$ at the same points $W-w$ and assigns each
dividing point to the interval on its right, whereas the gap rule
assigns it to the interval on its left.
Section~\ref{sec:block} shows that in the interior of each interval
the fusion~\eqref{eq:rulefusion} is the one prescribed by ENX. At a
dividing point $t=W-w/2$ the two differ. The depth of $t$ is the
single bit $w/2$, so~\eqref{eq:rulefusion} gives $t=C\fuse V$,
whereas ENX prescribes $t=(C+w/2)\fuse(V-w/2)$. For example,
\[
   \tfrac{11}{8}=\tfrac34\fuse1=\tfrac78\fuse\tfrac78 ,
\]
where the first fusion is~\eqref{eq:rulefusion} with $p=0$ and
$a=1/2$. Every dividing point belongs to $\M$, by
Lemma~\ref{lem:walls} below, and both rules confirm this. The two
choices matter only when a tree is built from the rule. They can
lead to trees of different heights, as the example following
Corollary~\ref{cor:max} shows.

\subsection{Structure of the set}
The descriptions above assume that the neighbors $p$ and $a$ in
(M2), which are consecutive in $\M_{k-1}$, remain consecutive in
$\M$. Not every pair of consecutive points of a grid has this
property. For instance $1/2$ and $1$ are consecutive in $\M_1$, and
$3/4$ enters between them at the next level. But this pair is never
used in (M2). The point $t=7/4$ is decided by (M1), and on finer
grids the neighbors of $t-1$ are closer. The claim concerns only
the pairs that (M2) selects, those with a rejected point $t-1$
between them. It is proved in Proposition~\ref{prop:dich} for the
points admitted by (M2), together with a description of $\M$ near
each of its points, and in general after
Theorem~\ref{th:structure}.

Recall that $\lambda(u)=2^{-\nu(u)}$ is the spacing of the coarsest
grid $\Gamma_k$ containing $u$.

\begin{lemma}[Walls]\label{lem:walls}
Let $b\in\M$. Then $b+1-q\in\M$ for every power $q<\lambda(b)$.
\end{lemma}
\begin{proof}
Write $q=2^{-j}$, so $j>\nu(b)$ and
$t=b+1-q\in\Gamma_j\setminus\Gamma_{j-1}$. If $b=0$, use (M0).
Let $b>0$. Then $b\ge\lambda(b)>q$ and $t>1$. If $t-1\in\M$,
use (M1). Otherwise (M2) applies. The point $b$ belongs to
$\M_{j-1}$ and follows $t-1$ on the grid $\Gamma_j$, so $a=b$.
The depth $a+1-t=q$ is a single bit. Hence $S=0$ and the rule asks
whether $p+1\in\M_{j-1}$, which holds by Lemma~\ref{lem:welldef}.
\end{proof}

\begin{proposition}[Dichotomy]\label{prop:dich}
Let $u\in\M$, $u>0$, and put $c=\lambda(u)$.
\begin{enumerate}
\item[\rm(a)] $u-c\in\M$.
\item[\rm(b)] Either $u-q\in\M$ for every power $q\le c$, or
$\M\cap(u-c,u)=\emptyset$.
\item[\rm(c)] In the second case of {\rm(b)}, $u+c/2\in\M$ and
$\M\cap(u,u+c/2)=\emptyset$.
\item[\rm(d)] In the second case of {\rm(b)}, put $p=u-c$. For
every dyadic $t$ with $p+1<t<u+1$, write $u+1-t=d+S$ with leading
bit $d$. Then
\[
        t\in\M\quad\Longleftrightarrow\quad p+1-2S\in\M .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Assertion (d) follows from (a) and the second alternative for the
same $u$. Indeed, $p$ and $u$ are consecutive multiples of $c$, so
every dyadic $t-1$ strictly between them has $j=\nu(t)>\nu(u)$,
and $t-1\notin\M$. Thus $p,u\in\M_{j-1}$ are the points chosen in
(M2) when $t$ is decided.

We prove (a)--(c) by induction on $k=\nu(u)$, and for fixed $k$
by induction on $u$.

\parthead{Below $1$}
Here $u=1-2^{-k}$ with $k\ge1$. Then $u-c=1-2^{1-k}$ and
$u+c/2=1-2^{-k-1}$ are consecutive points of $\M$ around $u$ by (M0).

\parthead{Walls}
Suppose $u-1\in\M$. If $u=1$, then $u-c=0$. Otherwise (a) at
$u-1$ gives $u-1-c\in\M$, hence $u-c\in\M$. With
Lemma~\ref{lem:walls} this is the first alternative of (b).

\parthead{The remaining points}
Suppose $u>1$ and $u-1\notin\M$. Then $u$ was admitted by (M2),
with $p<u-1<a$ in $\M_{k-1}$. We first show that the second
alternative of (b) holds at $a$ and that $p=a-\lambda(a)$. By
induction, (a) and (b) hold at $a$. Now $a-\lambda(a)$ is a member
of $\M_{k-1}$ below $a$, so $a-\lambda(a)\le p$. If the first
alternative held at $a$, then $a-2^{1-k}\in\M_{k-1}$, since
$2^{1-k}\le\lambda(a)$. Thus $a-2^{1-k}\le p<u-1<a$, forcing
$u-1=a-2^{-k}$. This point belongs to $\M$ by the first
alternative, a contradiction. Hence $\M\cap(a-\lambda(a),a)$ is
empty and $p=a-\lambda(a)$.

Put $m=\lambda(a)$, $V=p+1$ and $W=a+1$. Thus $m\le1/2$, since the
first alternative holds at every positive integer. Both $a$ and $p$
are multiples of $m$, with $a/m$ odd, so $\lambda(p)\ge2m$. By (d)
at $a$, every dyadic $t\in(V,W)$ satisfies
\begin{equation}\label{eq:blockrule}
   t\in\M\quad\Longleftrightarrow\quad V-2(W-t-d)\in\M,
\end{equation}
where $d$ is the leading bit of $W-t$. Write $W-u=d+S$. Since
$\nu(W)=\nu(a)<k$, the smallest bit of $W-u$ is $c=2^{-k}$,
and $m\ge2c$.

\parthead{The case $S=0$}
Then $d=c$ and $u=W-c$. For a power $q<c$ the depth of $u-q$ is
$c+q$, with leading bit $c$, and~\eqref{eq:blockrule} asks whether
$V-2q\in\M$. This holds by Lemma~\ref{lem:walls}, since
$2q\le c<\lambda(p)$. The depth of $u-c$ is $2c\le m$. If $2c=m$,
then $u-c=V$. Otherwise~\eqref{eq:blockrule} asks whether $V\in\M$.
Thus (a) and the first alternative of (b) hold.

\parthead{The case $S\ne0$}
Then $c\le S\le d-c$. For dyadic $h$ with $|h|<c$ the depth of
$u+h$ is $d+(S-h)$, with $0<S-h<d$. Its leading bit is $d$,
and~\eqref{eq:blockrule} gives
\begin{equation}\label{eq:local}
 u+h\in\M\quad\Longleftrightarrow\quad u'+2h\in\M,
 \qquad u'=V-2S .
\end{equation}
In particular $u'\in\M$. Since $V$ is a multiple of $2m\ge4c$ and
the smallest bit of $2S$ is $2c$, we have $\nu(u')=k-1$ and
$\lambda(u')=2c$.
By induction (a)--(c) hold at $u'$.

If the first alternative holds at $u'$, then~\eqref{eq:local} gives
$u-q\in\M$ for every power $q<c$. If the second holds,
then~\eqref{eq:local} gives $\M\cap(u-c,u)=\emptyset$. In that
case (c) at $u'$ shows that $u'+c\in\M$ and
$\M\cap(u',u'+c)=\emptyset$, and~\eqref{eq:local} transfers both
statements to $u+c/2$ and $(u,u+c/2)$.

It remains to prove (a). If $S+c<d$, the depth of $u-c$ has leading
bit $d$, and~\eqref{eq:blockrule} asks whether
$u'-2c=u'-\lambda(u')$ belongs to $\M$. This is (a) at $u'$. If
$S+c=d$, the depth of $u-c$ is $2d\le m$, and we conclude as in
the case $S=0$.
\end{proof}

\begin{theorem}[Structure]\label{th:structure}
The set $\M$ has the following properties.
\begin{enumerate}
\item[\rm(S1)] $\M$ is closed and well ordered. Its first unit is as
above, and every positive integer is a limit.
\item[\rm(S2)] At each positive isolated point $b$,
\[
 L(b)\le\tfrac12,\quad \pred(b)=b-L(b),\quad s(b)=b+L(b)/2.
\]
\item[\rm(S3)] If $a$ is a limit and $p\le\lambda(a)$ is a power,
then $a-p\in\M$.
\item[\rm(S4)] Every wall belongs to $\M$ and is a limit. If $b$ is
a positive isolated point and $p=\pred(b)$, then for every dyadic $t$
with $p+1<t<b+1$,
\[
   t\in\M\quad\Longleftrightarrow\quad p+1-2S\in\M,
\]
where $b+1-t=d+S$ with leading bit $d$.
\end{enumerate}
\end{theorem}

\begin{proof}
A point $u>0$ at which the first alternative of
Proposition~\ref{prop:dich}(b) holds is approached from below by the
points $u-q$. In the second alternative it is not. So these are
the limits and the isolated points of $\M$, in the sense of
Section~\ref{sec:notation}. By Lemma~\ref{lem:welldef}, (M0) and
Lemma~\ref{lem:walls}, every wall, and in particular every positive
integer, belongs to $\M$ and is a limit. An isolated point
$b>0$ is therefore not an integer, so $\lambda(b)=L(b)\le1/2$.
Now (S3) and the remaining assertions of (S2) and (S4) are parts
(a)--(d) of the proposition. In (S2), the point $b-L(b)$ is the
predecessor of $b$ by parts (a) and (b), and $b+L(b)/2$ is its
successor by part (c). It remains to prove (S1).

\parthead{Well-ordering}
Suppose $\M$ contains an infinite strictly decreasing sequence.
Choose the least integer $N$ such that $[0,N+1]$ contains one.
Then $N\ge1$ by (M0), the set $\M\cap[0,N]$ is well ordered,
and every such sequence in $[0,N+1]$ lies entirely above $N$.
For $y\in\M\cap(N,N+1]$ let $\gamma(y)$ be the least element of
$\M\cap[y-1,N]$. Along a decreasing sequence $\gamma$ does not
increase, so it is eventually constant. Choose a sequence
$y_1>y_2>\cdots$ in $\M\cap(N,N+1]$ for which this constant value
$b$ is least. Discarding finitely many terms, we may assume
$\gamma(y_n)=b$ and $y_n-1<b$ for all $n$. Then
$\M\cap[y_n-1,b)$ is empty for every $n$. So $b$ is isolated, and
$p=b-\lambda(b)<y_n-1$ by Proposition~\ref{prop:dich}.

The leading bit of $b+1-y_n$ does not decrease with $n$ and is
at most $1$, so it is eventually a constant $d$. By
Proposition~\ref{prop:dich}(d) the numbers
\[
              z_n=p+1-2(b+1-y_n-d)
\]
then belong to $\M$. They decrease strictly and
$p<z_n\le p+1\le N+1$. As noted above, a decreasing sequence in
$\M\cap[0,N+1]$ lies entirely above $N$, so $\gamma(z_n)$ is
defined. Since $p\in\M$ and $z_n-1\le p\le N$, we have
$\gamma(z_n)\le p<b$. Thus $\gamma$ is eventually smaller than $b$
along this sequence, contrary to the choice of $b$.

\parthead{Closedness}
Let $x\ge0$ be a real number outside $\M$, and let $a$ be the least
element of $\M$ above $x$. If $a$ were a limit, some point $a-q$
would lie in $(x,a)$. So $a$ is isolated, and
$\M\cap(a-\lambda(a),a)=\emptyset$ with $a-\lambda(a)\in\M$.
Thus $a-\lambda(a)<x<a$ is an open interval around $x$ disjoint
from $\M$.
\end{proof}

By (S1) every nonnegative real outside $\M$ lies between two
consecutive points of $\M$. We call the open interval between two
consecutive points a \emph{gap}. By (S2) and (S4) the grids of
Definition~\ref{def:model} can now be forgotten:
\begin{quote}
\emph{Let $t>1$ be dyadic with $t-1\notin\M$, and let $(p,a)$ be
the gap of $\M$ containing $t-1$. Write the depth of $t$ below the
wall $a+1$ as $d+S$ with leading bit $d$. Then $t\in\M$ if and only if
$p+1-2S\in\M$.}
\end{quote}
With the first unit and the implication $x\in\M\Rightarrow x+1\in\M$,
this determines $\M$. By (S2) the points $p$ and $a$ are consecutive
multiples of $L(a)$, so they lie on the grid preceding that of $t$.
They are therefore the neighbors used in (M2) when $t$ is decided,
and no finer grid has placed a point between them.

We record two consequences of (S1) and (S2).

\begin{corollary}[Gaps]\label{cor:gap}
Let $t\in\M$ and $m=m(t)$.
Then $m=L(s(t))$, $2m\le\lambda(t)$ and
\[
 s^{(j)}(t)=t+2m-2^{1-j}m\qquad(j\ge0).
\]
The points of $\M$ strictly between $t$ and $t+2m$ are exactly these
successors for $j\ge1$. The least limit above $t$ is $t+2m$.
\end{corollary}
\begin{proof}
The successor is positive and isolated. By (S2) it is an odd multiple
of $m=L(s(t))\le1/2$, so $t\in2m\Z$ and $m(s(t))=m/2$.
The resulting sequence of consecutive points exhausts the interval
up to its supremum, which belongs to $\M$ by closedness.
\end{proof}

\begin{corollary}[Rounding]\label{cor:round}
Rounding a point of $\M$ either up or down to a multiple of a power
$p\le1$ gives a point of $\M$. If rounding up changes the point,
the result is a limit.
\end{corollary}
\begin{proof}
A missing grid point $g$ lies
between consecutive points $a<s(a)$ of $\M$ by (S1). Both are
multiples of $m=m(a)$, separated by $m$, so $p<m$. They are therefore
multiples of $p$ as well. Neither open interval of length $p$ adjacent
to $g$ contains a point of $\M$. Thus $g$ cannot be a rounding.
If a strict upward rounding $b$ were isolated, its predecessor
$b-L(b)\le b-p$ would be below the point rounded up.
\end{proof}

In particular, a dyadic $t>0$ that is not an integer belongs to $\M$
if and only if $t+L(t)$ is a limit of $\M$. One direction is
Corollary~\ref{cor:round} on the grid of spacing $2L(t)$, and the
other is (S3). Thus $\M$ consists of the nonnegative integers and
the points $u-q$, where $u$ is a limit and $q\le\lambda(u)$ is a
power.

Rounding also removes the distinction between (M1) and (M2).

\begin{corollary}[One rule for the new points]\label{cor:onerule}
Let $k\ge1$ and let $t>1$ belong to $\Gamma_k\setminus\Gamma_{k-1}$.
Let $p<t-1<a$ be the members of $\M_{k-1}$ nearest to $t-1$ on
either side, and write $a+1-t=d+S$ with leading bit $d$. Then
\[
     t\in\M\quad\Longleftrightarrow\quad p+1-2S\in\M ,
\]
whether or not $t-1$ belongs to $\M$.
\end{corollary}
\begin{proof}
If $t-1\notin\M$ this is (M2). Suppose $t-1\in\M$, so that $t\in\M$
by (M1). The two roundings of $t-1$ to multiples of $2^{1-k}$ are
$t-1\pm2^{-k}$. They belong to $\M$ by Corollary~\ref{cor:round},
hence to $\M_{k-1}$, and so they are $p$ and $a$. Thus
$a+1-t=2^{-k}$ is a single bit and $S=0$. Finally $p+1\in\M$ by
Lemma~\ref{lem:welldef}.
\end{proof}

Every new point above $1$ is thus decided from the preceding grid
alone, by one rule. In this form $p$ and $a$ need not be
consecutive in $\M$, since $t-1$ may lie between them. The first
unit can be included as well. For $0<t<1$ let $-1$ and $0$ serve as
the neighbors of $t-1$. The rule then asks whether $-2S\in\M$. This
holds exactly when $S=0$, that is, when $t=1-2^{-k}$, in agreement
with (M0). We keep the three cases of Definition~\ref{def:model},
which are the ones used in the proofs.

\section{The digit test and its monotonicity}\label{sec:nested}

A number in $(N,N+1]$ can be examined by reading the bits of its
depth below $N+1$ one at a time. This is the form in which the gap
rule is used in the proofs below, and it is the basis of the
algorithms in Section~\ref{sec:alg}.

Call $(a,D)$ \emph{admissible} if $a\in\M$ and $D$ is dyadic with
$0\le D\le\lambda(a)$. The pair \emph{stands for} the number
$a+1-D$, seen from the wall $a+1$. We call $a$ the \emph{state}
and $D$ the \emph{deficit}, and we say that $D$ is
\emph{accepted at $a$} if $a+1-D\in\M$, and \emph{rejected}
otherwise.

\begin{proposition}[Digit test]\label{prop:moves}
Let $(a,D)$ be admissible.
\begin{enumerate}
\item[\rm(T0)] The deficit $0$ is accepted at every state. A deficit
$D>0$ is accepted at $0$ exactly when $\bits(D)=1$.
\end{enumerate}
Now let $a,D>0$ and write $D=d+S$ with leading bit $d$.
\begin{enumerate}
\item[\rm(T1)] If $a$ is a limit, then $(a-d,S)$ is admissible and
stands for the same number as $(a,D)$.
\item[\rm(T2)] If $a$ is isolated, then $(\pred(a),2S)$ is
admissible, and $D$ is accepted at $a$ if and only if $2S$ is
accepted at $\pred(a)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Walls belong to $\M$, and the first unit gives the assertion at $0$.
In (T1), $a-d\in\M$ by (S3). Moreover $a\in d\Z$ since
$d\le\lambda(a)$, so $S<d\le\lambda(a-d)$. In (T2) put
$p=\pred(a)=a-L(a)$. Then $p\in2L(a)\Z$ and
$2S<2D\le2L(a)\le\lambda(p)$ by (S2). If $D=L(a)$, then $S=0$
and both pairs stand for $p+1$. Otherwise $D<L(a)$ and
$a+1-D$ lies strictly between the walls $p+1$ and $a+1$.
The equivalence is then (S4).
\end{proof}

Membership of $a+1-D$ can thus be decided by repeating (T1) and
(T2) until (T0) applies. We call this procedure the \emph{digit
test}. Think of a pointer that moves left through $\M$. At a limit
it moves left by the bit just read. The number under examination
does not change, only the wall from which it is seen. At a positive
isolated point $a$ the pointer moves to the predecessor, regardless
of the bit, and the unread remainder is doubled. For $D<L(a)$ this
is an application of the gap rule, and it replaces the number by one
with a smaller denominator. For $D=L(a)$ both pairs stand for the
lower wall $\pred(a)+1$. The latter case does not arise in a test
started at an integer, since each move leaves a deficit strictly
smaller than $\lambda$ of the new state. At $0$ at most one further
bit may be read. Each move
consumes one bit, so the test ends. Starting from $(N,N+1-t)$, it
decides any dyadic $t$ in $[N,N+1]$.

For example, the test for $9/8$ is
\[
  \underbrace{(1,\tfrac78)}_{9/8}
  \ \xrightarrow{\ \text{change the wall}\ }\
  \underbrace{(\tfrac12,\tfrac38)}_{9/8}
  \ \xrightarrow{\ \text{apply the gap rule}\ }\
  \underbrace{(0,\tfrac14)}_{3/4}.
\]
Below each pair is the number it stands for. The first move, at the
limit $1$, reads the bit $1/2$ and leaves the number alone. The
second, at the isolated point $1/2$, is the reduction of $9/8$ to
$3/4$ made in Section~\ref{sec:model}. The last pair is accepted by
(T0). For $17/16$ the same two moves lead from $(1,\tfrac{15}{16})$
through $(\tfrac12,\tfrac{7}{16})$ to $(0,\tfrac38)$. This pair
stands for $5/8$ and is rejected, since $3/8$ has two bits. The two
kinds of move thus have different tasks, and whenever the gap rule
is needed the pointer already stands at the upper end of the gap in
question. This is what makes the test efficient.

In the third unit,
starting at $2$ and reading consecutive bits $1/2,1/4,1/8,\ldots$,
the successive states, until we reach $0$, are
\[
  2,\ \tfrac32,\ \tfrac54,\ \tfrac98,\ 1,\ \tfrac{15}{16},\
          \tfrac78,\ \tfrac34,\ \tfrac12,\ 0.
\]
Indeed, the isolated transition at $9/8$ doubles the unread part,
so the next bit read at $1$ is $1/16$. We can read one more bit
at $0$, ten in all. The largest accepted deficit strictly below $1$
is therefore $1-2^{-10}$, since a larger deficit would start with
the same ten bits and have a nonempty remainder. Thus
$s(2)=2+2^{-10}$. The five isolated transitions are the five steps
of the example in Section~\ref{sec:model}.

Acceptance becomes easier if we move the starting state to the right
and replace the deficit by one with fewer or smaller bits. The
qualification about bits is essential. For example, at $0$ the
deficit $1/2$ is accepted and the smaller deficit $3/8$ is rejected.

\begin{lemma}[Nested rows]\label{lem:nest}
Let $(x,E)$ and $(y,D)$ be admissible, with $x\le y$ and $D\domi E$.
If $E$ is accepted at $x$, then $D$ is accepted at $y$. In other
words, $x+1-E\in\M$ implies $y+1-D\in\M$.
\end{lemma}
\begin{proof}
Induct on $\bits(D)+\bits(E)$. If $\bits(D)\le1$, the number
$y+1-D$ belongs to $\M$ by (S3) at the wall $y+1$. Otherwise
$x>0$, since at $0$ we could not have accepted $E$. Write $D=d+T$,
$E=e+S$ with leading bits $d\le e$. Then $T\domi S$. All pairs
reached by a transition are admissible by
Proposition~\ref{prop:moves}.

If both states are limits, apply induction at $x-e\le y-d$ to
$S,T$. If both are isolated, apply it at $\pred(x)\le\pred(y)$ to
$2S,2T$. If $x$ is isolated and $y$ is a limit, then $x<y$ and
both states lie in $d\Z$. Thus $\pred(x)<x\le y-d$, and we may
compare $2S$ with $T\domi S\domi2S$.

Finally, if $x$ is a limit and $y$ is isolated, advance only the
second test. We have $x\le\pred(y)$ and $2T\domi D\domi E$ by
\eqref{eq:tail}. The induction hypothesis shows that $2T$ is
accepted at $\pred(y)$, as required.
\end{proof}

\section{The gap rule as a prescribed fusion}\label{sec:block}

Given a real $r\ge1$, put
\[
 x=x(r)=\max(\M\cap[0,r-1]),\qquad U=x+1,\qquad m=m(x).
\]
We call $U$ the \emph{cap} of $r$. Caps are nondecreasing in $r$.
Since $U\le r<U+m$, exactly one power $w\le m$ satisfies
\[
                 r\in[U+m-w,U+m-w/2).
\]
We call this interval the \emph{block} of $r$, with base $x$ and
parameter $w$. If $w=2^{1-n}m$, define
\[
 C(r)=x+2m-w=s^{(n)}(x),\qquad A(r)=2r-1-C(r).
\]
The equality uses Corollary~\ref{cor:gap}. As $r=U+m-w+\delta$
runs through the block, $0\le\delta<w/2$ and $A(r)=U-w+2\delta$.
In particular,
\begin{equation}\label{eq:range}
 C(r)\le U-w\le A(r)<U\le r,\qquad A(r)-C(r)<1-m,
\end{equation}
since $2m\le1$ and $w\le m$. Thus $r=C(r)\fuse A(r)$ is legal.
For $t\in\M$ with $0<t<1$ put $C(t)=0$, $A(t)=2t-1$.
Set $C(0)=A(0)=0$.

For dyadic $r$ in the interior of a block these are the numbers of
the gap rule. Indeed, $r$ lies strictly between the walls $U$ and $s(x)+1$, at
depth $w-\delta$ below the latter. The leading bit of this depth is
$w/2$, so the rule replaces $r$ by $U-2(w/2-\delta)=A(r)$, and
the number $C$ of~\eqref{eq:rulefusion} is $C(r)$.

\parthead{At a dividing point}
Take $x=1$. In the first block we have $C(65/32)=9/8$ and
$A(65/32)=31/16$, as in~\eqref{eq:example}. At the right endpoint
$33/16$ the rule changes. We now have $w=1/16$,
$C(33/16)=19/16$ and $A(33/16)=31/16$.
Extending the first affine formula to the endpoint would instead
give $A=2$. This is the fusion $33/16=(9/8)\fuse2$
of~\eqref{eq:rulefusion}, since the gap rule assigns a dividing
point to the interval on its left. It is legal, but the partner $2$
lies outside the half-open range required by Theorem~\ref{th:main}.
This is why the choice of endpoint matters.

\begin{lemma}[Block lemma]\label{lem:block}
For a block $[l,l+w/2)$ of base $x$ and cap $U$, the following hold.
\begin{enumerate}
\item[\rm(a)] $l$ is a limit of $\M$.
\item[\rm(b)] For every $t$ in the block, $t\in\M$ if and only if $A(t)\in\M$.
\item[\rm(c)] On the open block, $A$ carries points of $\M$ bijectively
onto $\M\cap(U-w,U)$, preserves limit status and doubles gaps.
\item[\rm(d)] If $t$ in the block is isolated in $\M$, then both
$C(t)$ and $A(t)$ are positive isolated points of $\M$, and
$L(A(t))=2L(t)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The wall $s(x)+1$ is a limit and $w\le m=\lambda(s(x))$, so
$l=s(x)+1-w\in\M$ by (S3). For $w=m$ it is a wall. For $w<m$ and
each power $\epsilon<w$, the point $l-\epsilon$ lies strictly
between the walls $U$ and $s(x)+1$, at depth $w+\epsilon$ below the
latter. By (S4) it belongs to $\M$, since $U-2\epsilon\in\M$ by (S3).
Hence $l$ is a limit, proving (a).

At $l$, the point $A(l)=U-w$ is in $\M$ by (S3). In the interior
it suffices to consider dyadic $t=l+\delta$, since the affine map
and its inverse preserve dyadicity. The depth of $t$ below $s(x)+1$
is $w-\delta$, with leading bit $w/2$. The point $s(x)$ is isolated
with predecessor $x$, so (S4) gives
\[
 t\in\M\ \Longleftrightarrow\ U-(w-2\delta)\in\M
 \ \Longleftrightarrow\ A(t)\in\M .
\]
This proves (b). The affine bijection preserves limits in the
interior. Since $U$ is a limit, the successor of any point of $\M$
in $(U-w,U)$ still lies there. This proves (c).

An isolated $t$ is interior by (a), so $A(t)$ is isolated, and
$A(t)\ge U-w\ge1/2$. The other child is a successor.
Both endpoints lie in $(w/2)\Z$ and are consecutive on that grid.
Thus $L(t)\le w/4$. Since $1+C(t)\in w\Z$, subtracting it from
$2t$ leaves $L(2t)$ unchanged.
\end{proof}

\begin{corollary}\label{cor:paths}
We have $\M\subseteq\F$. For each positive isolated $t\in\M$,
the sequence $t,A(t),A^2(t),\ldots$ first reaches $0$ after $e(t)$
steps. All its positive terms are isolated.
\end{corollary}
\begin{proof}
Each positive point of $\M$ is the legal fusion of two smaller points
of $\M$ by Lemma~\ref{lem:block} and the first-unit description.
Well-founded induction proves the inclusion. Above $1$ each step
along the right child decreases $e$ by $1$. Below $1$,
$A(1-2^{-k})=1-2^{1-k}$, proving the assertion.
\end{proof}

\Needspace{8\baselineskip}
\section{A least missing fusion}\label{sec:cut}

\begin{theorem}\label{th:closure}
The set $\M$ is closed under legal fusion.
\end{theorem}

We prove this theorem in Sections~\ref{sec:cut}--\ref{sec:descent}.
Suppose it fails and choose the least $r\notin\M$ obtainable by
legally fusing two members of $\M$. Such a least value exists.
Otherwise, from a strictly decreasing sequence of missing outputs
we could extract a subsequence with the first inputs nondecreasing
and then one with the second inputs also nondecreasing, a contradiction.
Here we use that any sequence in a well-order has a nondecreasing
subsequence, obtained by repeatedly selecting a minimum of the
remaining tail. Minimality gives the following implication for any new fusion.
\begin{equation}\label{eq:early}
    a,b\in\M,\quad |a-b|<1,\quad a\fuse b<r
             \quad\Longrightarrow\quad a\fuse b\in\M .
\end{equation}

Call $u\le v$ a \emph{split of $r$} if $u,v\in\M$, $v-u<1$ and
$u\fuse v=r$. Necessarily $r>1$, by the first-unit description and
$1\in\M$. Both inputs in every split are isolated. Indeed, replacing
a limit input by points of $\M$ approaching it from below preserves
legality eventually. By~\eqref{eq:early} the resulting outputs are
in $\M$, contradicting closedness at $r$.

Fix the block data $x,U,m,w$ of $r$. Lemma~\ref{lem:block} places
$r$ in the interior and gives $A(r)\notin\M$. Write $A(r)=U-f$.
Then
\begin{equation}\label{eq:fail}
                0<f<w,\qquad U-f\notin\M .
\end{equation}
In the language of Section~\ref{sec:nested}, the deficit $f$ is
rejected at $x$. For any split we have
\begin{equation}\label{eq:sum}
 u+v=2x+1+2m-w-f,\qquad r=U+m-\frac{w+f}{2}.
\end{equation}
Every dyadic deficit at most $2m$ is admissible at $x$, since
$2m\le\lambda(x)$.

\begin{lemma}[Cutoff]\label{lem:cut}
In every split of $r$ we have $u>x+2m$.
\end{lemma}
\begin{proof}
By~\eqref{eq:legal}, $u>r-1\ge x$. Equality with $x+2m$ is impossible
since this point is a limit. If $u<x+2m$, Corollary~\ref{cor:gap}
gives a power $b\le m$ with
\[
              u=x+2m-b,\qquad v=U+b-w-f .
\]
If $b=w$, then $v=A(r)\notin\M$.

If $b>w$, then $b\ge2w$ and $U\le U+b-2w<v<U+b-w$.
For $b=m$, the block of $v$ has parameter $2w$ and $A(v)=U-2f$.
For $b\le m/2$, the point $v$ lies in the first block and
$A(v)=U-K-2f$, where $K=m-2b+2w$ is a positive multiple of $2w$.
Here $K+2f<m$ since $b\ge2w$ and $f<w$. In either case
$A(v)\in\M$. Thus $2f$ or $K+2f$ is accepted at $x$. Adding $K$
leaves the bits of $2f<2w$ intact, so $2f\domi K+2f$ and $2f$ is
accepted at $x$ by Lemma~\ref{lem:nest}.
Another application with $f\domi2f$ contradicts~\eqref{eq:fail}.

If $b<w$, put $D=w-b+f$, so $v=U-D$ and $D$ is accepted at $x$.
We claim $f\domi D$. For $f<b$ the bits of $f$ are unchanged in
$D$, since $w-b$ is a multiple of $b$. Otherwise write $f=b+g$,
so $D=w+g$. Adding $b$ to $g$ erases a possibly empty run of
consecutive bits starting at $b$ and creates just one bit.
This bit is below $w$ since $f<w$. At every threshold, therefore,
the number of bits of $f$ at or above the threshold is at most the
corresponding count for $w+g$. This proves the claim, again
contradicting~\eqref{eq:fail} by Lemma~\ref{lem:nest}.
\end{proof}

\section{Exchanging parts of two trees}\label{sec:exchange}

Among the splits of $r$ choose one with $u$ least. Since the first
positive limit is $1$, Lemma~\ref{lem:cut} and~\eqref{eq:sum} give
\[
      1\le x+2m<u\le v=A(r)-(u-C(r))<U .
\]
Write
\[
 a=A(u),\qquad \beta=C(v),\qquad b=A(v),\qquad z=x(v).
\]
Thus $u=C(u)\fuse a$ and $v=\beta\fuse b$. Let $\omega$ be the
parameter of the block of $v$. Then $\beta=z+2m(z)-\omega$ and
$L(\beta)=\omega$ since $z\in2m(z)\Z$.

\parthead{How an exchange preserves the output}
To see the arithmetic in an ordinary fusion, take
$u=v=3/2=(3/4)\fuse(5/4)$. Decrease the second child of $u$ by
$1/4$ and increase the first child of $v$ by the same amount.
The new values are
\[
       u'=(3/4)\fuse1=11/8,\qquad v'=1\fuse(5/4)=13/8 .
\]
Both pairs fuse to $2$, but the smaller input has decreased by
$1/8$. The example illustrates the exchange alone. For the
hypothetical missing output $r$, the minimal choice of $u$ rules
out precisely such a change.

\Needspace{7\baselineskip}
\begin{lemma}[Exchange]\label{lem:exchange}
We have $\beta+\omega\le x+2m<u$ and
\[
         A^{i+1}(u)\le A^i(\beta)\quad(i\ge0),\qquad L(u)\ge\omega .
\]
\end{lemma}
\begin{proof}
Since $z\le v-1<x$, the least limit above $z$ is at most the least
limit above $x$. These limits are $\beta+\omega$ and $x+2m$.

\parthead{A forbidden shift}
There is no $0<h<1$ such that
\begin{equation}\label{eq:shift}
           a-h\in\M,\qquad \beta+h\in\M,\qquad \beta+h<u .
\end{equation}
Otherwise form
\[
 u'=C(u)\fuse(a-h)=u-h/2,\qquad
 v'=(\beta+h)\fuse b=v+h/2.
\]
Both fusions are legal because $C(u)\le a$, $\beta\le b$, the
original fusions are legal and $h<1$. Moreover $u'+v'=2r-1$ and
$0<v'-u'=v-u+h<v-\beta<1$. Thus $u'<v'<r$ by~\eqref{eq:legal}.
By~\eqref{eq:early}, $u',v'\in\M$, contrary to minimality of $u$.

\parthead{Comparison of the paths}
Put $p_i=A^i(a)$, $q_i=A^i(\beta)$. Suppose $j$ is the first index
with $p_j>q_j$. Write $\Delta=p_j-q_j$, $h=2^{-j}\Delta$.
For $j=0$ we have $0<a-\beta<1$ since $a<u\le v<\beta+1$,
and exchanging $a$ and $\beta$ gives~\eqref{eq:shift}. Assume $j>0$.

We have $q_{j-1}\ge1$, since $A$ is nondecreasing below $1$.
Hence $q_i\ge1$ for all $i<j$. Also
$p_j<p_{j-1}\le q_{j-1}\le q_j+1/2$, so $0<\Delta<1$.
Define
\[
                  J_i=[q_i,q_i+2^{i-j}\Delta],\qquad 0\le i\le j .
\]
We claim that for $i<j$ the interval $J_i$ lies in the block of
$q_i$ and $A$ maps it onto $J_{i+1}$. Denote that block by $B_i$,
its cap by $U_i$ and its parameter by $w_i$. Working backwards, we
need only show that $J_{i+1}\subseteq[U_i-w_i,U_i)$. Its left
endpoint is $A(q_i)$. For $i=j-1$ the right endpoint is $p_j$.
If $p_{j-1}<1$ then $p_j<1\le U_i$. Otherwise $p_j$ is strictly
below the cap of $p_{j-1}$, which is at most $U_i$. At all preceding
steps $J_{i+1}\subseteq B_{i+1}$ by induction. The latter block
contains $q_{i+1}<U_i$ and cannot cross the wall $U_i$. Its open
right endpoint therefore gives the required strict inequality.

Starting with $p_j\in\M$ and applying Lemma~\ref{lem:block} backwards
now gives $\beta+h\in\M$. If $u\in J_0$, then
$A^j(u)\le p_j=A^{j+1}(u)$, impossible since $p_j>0$ and $A$
strictly decreases every positive point of $\M$. Thus $\beta+h<u$.

On the other path replace $p_j$ by $p'_j=q_j$ and, for $i<j$ in
decreasing order, put $p'_i=C(p_i)\fuse p'_{i+1}$. Indeed $p_i>0$
for all $i\le j$, and the original right child $p_{i+1}$ is at least
$C(p_i)$. Decreasing it by $2^{i+1-j}\Delta<1$ preserves legality.
The new output is $p'_i=p_i-2^{i-j}\Delta<p_i<r$, so~\eqref{eq:early}
gives $p'_i\in\M$ inductively. Hence $a-h=p'_0\in\M$, completing
the forbidden shift.

\parthead{The last bits}
The path from $a$ reaches $0$ no later than the path from $\beta$.
By Corollary~\ref{cor:paths}, $e(a)\le e(\beta)$, so
$2L(u)=L(a)\ge\omega$. Equality would give~\eqref{eq:shift} with
$h=\omega$, since $a-\omega=\pred(a)$ and $\beta+\omega$ is a
limit below $u$. As these lengths are powers, $L(u)\ge\omega$.
\end{proof}

\section{Rounding the inputs}\label{sec:projection}

The exchange compares the precision of $u$ with the block parameter
of $v$. We now round both inputs to the grid $w\Z$ of the missing
output. Our aim is to understand which other grid points can support
the same deficit as the rounding of $u$.

\subsection{The block immediately below a point}
For a limit $b$ that is not a wall, we have $b>1$. Put $c=x(b)$,
$V=c+1$. Since $V<b<V+m(c)$, there is a unique power $W\le m(c)$
for which
\[
      l<b\le R,\qquad l=V+m(c)-W,\qquad R=l+W/2.
\]
We call $[l,R]$ the \emph{cell} of $b$. At a shared endpoint we
have deliberately chosen the block on the left. Extend the affine
map of that block to the closed cell by setting
\begin{equation}\label{eq:psi}
 \psi(t)=V-W+2(t-l)=2t+\kappa,\qquad
 \kappa=W-V-2m(c)\in W\Z .
\end{equation}
Then $\psi=A$ on $[l,R)$, whereas $\psi(R)=V$. Both $R$ and $V$
are limits, the former being the start of the next block.
Consequently Lemma~\ref{lem:block} gives
\begin{align}
 t\in\M &\ \Longleftrightarrow\ \psi(t)\in\M
                       &&(l\le t\le R),\label{eq:closed}\\
 t\text{ is a limit}&\ \Longleftrightarrow\ \psi(t)\text{ is a limit}
                       &&(l<t\le R).\label{eq:limits}
\end{align}
Note that $\psi(t)\le t$ throughout the cell.

For instance, at $b=33/16$ we take the cell $[2,33/16]$ on its
left. Here $c=1$, $V=2$, $W=1/8$ and $\psi(t)=2t-17/8$.
Thus $\psi(33/16)=2$, whereas the prescribed partner at $33/16$
is $31/16$. The two maps agree at every point to the left of the
endpoint in this cell.

\begin{lemma}[Left endpoints]\label{lem:edge}
Let $c\in\M$, let $W\le m(c)$ be a power and put
$l=c+1+m(c)-W$. If $0\le H\le W$ and $c+1-2H\in\M$, then
$l-H\in\M$. Moreover, if $c>0$, then $c+1-W$ is a limit.
\end{lemma}
\begin{proof}
For $H=0$ use Lemma~\ref{lem:block}. If $W=m(c)$, then $l=c+1$.
The deficit $2H$ is accepted at $c$, hence so is $H\domi2H$ by
Lemma~\ref{lem:nest}.
Otherwise $l$ is the right endpoint of the block with parameter
$2W$. For $0<H\le W$, its map takes $l-H$ to $c+1-2H\in\M$.

If $c$ is a limit then $c-W\in\M$ by (S3), so $c+1-W$ is a wall.
If $c>0$ is isolated, put $p=\pred(c)$. Then $m(p)=2m(c)$ and
$c+1-W=p+1+m(p)-W$ is a block start.
\end{proof}

\begin{lemma}[Support]\label{lem:support}
Let $d\le1$ be a power, $b\in d\Z$ a limit and $0<G<d$ such
that $b-G\in\M$.
\begin{enumerate}
\item[\rm(a)] If $b=T+1$ is a wall, then $(T,G)$ is admissible, and
$G$ is accepted at $T$.
\item[\rm(b)] Otherwise, in the notation of~\eqref{eq:psi},
$W\ge2d$, $l\in2d\Z$, and $\psi(b)\in2d\Z$ is a limit.
Moreover, $l<b-G<R$, $\psi(b)-2G\in\M$ and $2G$ is accepted at $c$.
If $b<R$, then $W\ge4d$ and $2d+2G$ also is accepted at $c$.
\end{enumerate}
\end{lemma}
\begin{proof}
In part (a), $T\in d\Z$ gives $G<d\le\lambda(T)$, and
$T+1-G=b-G\in\M$.
For (b), $l\in W\Z$ and $R$ is an odd multiple of $W/2$.
If $b=R$ then $d\le W/2$. Otherwise $b$ lies strictly between
consecutive multiples of $W/2$, so $d\le W/4$. Thus $l\in2d\Z$
and $b-G>b-d\ge l$. The assertions about the images follow
from~\eqref{eq:psi}--\eqref{eq:limits}.

Put $K=V-\psi(b)=W-2(b-l)$. Then $K\in2d\Z$ and
$0\le K\le W-2d$. Since $V-K-2G\in\M$, the deficit $K+2G$ is accepted at $c$. Now $2G<2d$, so all its bits survive the addition
of $K$. If $K>0$, the leading bit of $K$ is at least $2d$.
Thus $2G\domi K+2G$ and, in the latter case,
$2d+2G\domi K+2G$. Apply Lemma~\ref{lem:nest}.
\end{proof}

\subsection{Projection}
Return to the minimizing split $(u,v)$ of $r$. Put
\[
 Q=w\lceil u/w\rceil,\qquad y=w\lceil(v-1)/w\rceil,\qquad
 B=Q-u,\qquad J=y+1-v.
\]
Since $1\in w\Z$, the upward rounding of $v$ is $y+1$.
Both $B$ and $J$ lie in $[0,w)$.

\begin{lemma}[Projection]\label{lem:proj}
We have $B,J>0$, $Q$ is a limit, $y\in\M$ and
\begin{equation}\label{eq:proj}
 y\le x,\qquad x+2m+w\le Q\le U,\qquad 3w\le Q-y\le1.
\end{equation}
For some $\iota\in\{0,1\}$,
\begin{equation}\label{eq:carry}
 B+J=f+\iota w,\qquad Q+y=2x+2m-(1-\iota)w.
\end{equation}
If $\iota=1$, then $y$ is a limit and $B$ has at least two bits.
If $y$ is isolated, then $y\le\beta$ and $(y,\beta]$ contains no limit.
\end{lemma}
\begin{proof}
First, both $B$ and $J$ are accepted at $x$. Indeed, write $t=u$
or $v$ and let $H$ be its upward rounding, $G=H-t$. For $G>0$,
$H$ is a limit by Corollary~\ref{cor:round}. If it is a wall,
Lemma~\ref{lem:support} shows that $G$ is accepted at $H-1\le x$.
Otherwise $2G$ is accepted at a base $c<H-1\le x$.
In either case use Lemma~\ref{lem:nest}. The case $G=0$ is immediate.

Equation~\eqref{eq:sum} gives $B+J\equiv f\pmod w$, proving
\eqref{eq:carry} by the bounds on the three deficits. If either
$B$ or $J$ vanished, the other would be $f$, contradicting
\eqref{eq:fail}. Thus $Q$ is a limit and $L(u)\le w/2$.
Rounding $x+2m<u\le v<U$ gives~\eqref{eq:proj}, since
$x+2m,U\in w\Z$, $2m\ge2w$ and $Q\le y+1$.

Recall $z=x(v)$. The point $v$ is interior to its block. Hence
\[
        \omega/2<s(z)-(v-1)<\omega\le L(u)\le w/2
\]
by Lemma~\ref{lem:exchange}. As $y-w<v-1<y$, we have
$y-w<s(z)<y+w/2$. Thus $y$ is a rounding of $s(z)$ and belongs
to $\M$. Since $z\le v-1<y$, we obtain $s(z)\le y$. If $y$ is
isolated, $s(z)<y$ is impossible since it would make $y$ a strict
upward rounding. Hence $s(z)=y$ and
\[
    \beta=z+2m(z)-\omega=y+L(y)-\omega\in[y,y+L(y)).
\]
The right endpoint is the first limit above $y$.

Finally, suppose $\iota=1$. If $y$ were isolated, then
$J=s(z)+1-v<\omega\le L(u)$. But $J=f+(w-B)$ and $w-B$ is a
positive multiple of $L(u)$, a contradiction. If $B$ were a single
bit, then $f<B$ because $J<w$. As $w-B$ is a multiple of $B$,
$f\domi J$, and the acceptance of $J$ at $x$ would imply that of $f$.
\end{proof}

\subsection{Transfer to intermediate grid points}
Call $\xi$ a \emph{support} for $B$ if $\xi-B\in\M$.
In particular $Q$ is a support. The following lemma imposes
restrictions on the supports strictly between $y$ and $Q$.

\begin{lemma}[Transfer]\label{lem:transfer}
Let $\xi\in w\Z$ support $B$, with $y<\xi<Q$, and put
$\rho=Q-\xi$. Then
\[
       T=x+m-\frac{w+\rho}{2}\in\M,\qquad T\le x,
       \qquad (T,x]\text{ contains no limit}.
\]
Consequently
\begin{equation}\label{eq:transfer}
    T\in2w\Z,\qquad \rho/w\text{ is odd},\qquad \xi+y=2T+\iota w .
\end{equation}
\end{lemma}
\begin{proof}
The grid bounds give $w\le y+1-\xi\le1-w$. Since $|B-J|<w$,
we have $0<v-(\xi-B)<1$. Thus~\eqref{eq:early} gives
\[
     (\xi-B)\fuse v=r-\rho/2=T+1-f/2\in\M .
\]
Here $P=T+1\in(w/2)\Z$ and $0<f/2<w/2$, so $P$ is a limit
by Corollary~\ref{cor:round}. We have $T<s(x)$, and
$\xi+y=2T+\iota w$ follows from~\eqref{eq:carry}.
If $P$ is not a wall, Lemma~\ref{lem:support} at spacing $w/2$
shows that $f$ is accepted at a base $c<T<s(x)$. Then $c\le x$ and
Lemma~\ref{lem:nest} contradicts~\eqref{eq:fail}. Hence $P$ is a
wall, $T\in\M$, $T\le x$, and $f/2$ is accepted at $T$.

Suppose there is a limit in $(T,x]$. Round it up to $w\Z$.
The result $\zeta$ is still a limit and $T<\zeta\le x$ since
$x\in w\Z$. Write $f=d_1+S$ with leading bit $d_1\le w/2$.
Then $\zeta-d_1\in\M$ by (S3), and $\zeta-d_1\ge T$ since both
$\zeta,T$ lie in $(w/2)\Z$. We have $S\domi f/2$ by~\eqref{eq:tail}.
Thus $S$ is accepted at $\zeta-d_1$ by Lemma~\ref{lem:nest}, as
$S<d_1\le\lambda(\zeta-d_1)$. The pair $(\zeta,f)$ stands for the
same number, so $f$ is accepted at $\zeta$. Another use of the lemma
shows that $f$ is accepted at $x$, a contradiction.

It follows from Corollary~\ref{cor:gap} that $x=s^{(k)}(T)$ for some
$k\ge0$. Hence $m(T)=2^k m$ and $T,x\in2m\Z\subseteq2w\Z$.
Now $\rho=2(x-T)+2m-w$ is an odd multiple of $w$.
\end{proof}

\begin{corollary}[Spacing]\label{cor:spacing}
If $\xi$ is as in Lemma~\ref{lem:transfer}, then $Q-\xi\notin2w\Z$.
If also $\xi\in2w\Z$, then $\xi-y\ge3w$. Any two distinct
supports in $w\Z\cap(y,Q)$ differ by at least $4w$.
\end{corollary}
\begin{proof}
For $\xi\in2w\Z$, $\xi-y=2(\xi-T)-\iota w>0$ and
$\xi-T\in2w\Z$, giving $\xi-y\ge(4-\iota)w$.
For two supports subtract the two identities in~\eqref{eq:transfer}
to obtain $\xi-\xi'=2(T-T')\in4w\Z$, without the extra alignment
assumption.
\end{proof}

\section{Descent}\label{sec:descent}

We now discard most of the data of the original split. The spacing
restrictions in Corollary~\ref{cor:spacing} and two observations about
the midpoint suffice to locate the last step of the descent.

\subsection{The conditions to be preserved}
At each stage we have two points $a<q$, a grid spacing $d$ which
is a power, and a deficit $G$. Initially they are
\[
                     (a,q,d,G)=(y,Q,w,B).
\]
The letters $a$ and $b$ used for the children in
Section~\ref{sec:exchange} are now free. We maintain
\begin{equation}\label{eq:state}
 \begin{gathered}
 a,q\in d\Z,\qquad a\in\M,\qquad q<r\text{ is a limit},\\
 3d\le q-a\le1,\qquad 0<G<d,\qquad q-G\in\M.
 \end{gathered}
\end{equation}
For a given stage put $Z=(q+a)/2$ and
\[
                 S=\{t\in d\Z:a<t<q,\ t-G\in\M\}.
\]
We require three further conditions.

\parthead{Spacing}
For all $t\in S$ and distinct $t,t'\in S$,
\begin{equation}\label{eq:spacing}
 q-t\notin2d\Z,\qquad t\in2d\Z\ \Longrightarrow\ t-a\ge3d,
 \qquad |t-t'|\ge4d .
\end{equation}

\parthead{Midpoint}
One of the following alternatives holds.
\begin{enumerate}
\item[\rm(i)] $Z\notin\M$.
\item[\rm(ii)] $a$ is a limit, $Z$ is not a limit,
$Z-d/2\notin\M$, and $G$ is not a power.
\end{enumerate}

\parthead{Paths}
If $a$ is isolated, there exists $b\in\M$ with $a\le b$ such that
\begin{equation}\label{eq:paths}
       (a,b]\text{ contains no limit},\qquad
       A^{i+1}(q-G)\le A^i(b)\quad(i\ge0).
\end{equation}

Initially~\eqref{eq:state} follows from Lemma~\ref{lem:proj} and
$Q\le U<r$. The spacing condition is Corollary~\ref{cor:spacing}.
Without a carry $Z=x+m-w/2$ lies strictly between $x$ and $s(x)$.
With a carry $Z=s(x)$ is isolated and $Z-w/2$ lies in that same
gap. Lemma~\ref{lem:proj} gives the remaining assertions in (ii).
For~\eqref{eq:paths} take $b=\beta$ and use
Lemmas~\ref{lem:exchange} and~\ref{lem:proj}.

\begin{lemma}\label{lem:nowall}
The upper point $q$ cannot be a wall.
\end{lemma}
\begin{proof}
If $q=t+1$ with $t\in\M$, then $t\le a<t+1$ and
$t\fuse a=Z<q<r$. By~\eqref{eq:early}, $Z\in\M$.
In case (ii) we can approximate $a$ strictly from below by points
of $\M$. The corresponding fusions with $t$ are eventually legal
and below $r$, making $Z$ a limit by~\eqref{eq:early}.
\end{proof}

\subsection{The doubling step}
Let $[l,R]$ be the cell of $q$, with base $c$, cap $V$, parameter
$W$ and map $\psi$ as in~\eqref{eq:psi}.

The effect on the grid can be seen in the cell $[2,33/16]$
above. The two points $2$ and $65/32$ become $15/8$ and $31/16$.
Their distance doubles from $1/32$ to $1/16$. A displacement of
$1/128$ to the left of $65/32$ likewise becomes $1/64$. The next lemma
shows that when the whole interval $[a,q]$ fits in a cell, the
additional spacing, midpoint and path conditions survive this change
of scale.

\begin{lemma}\label{lem:step}
If $l\le a$, then all the conditions above hold with
\[
       (a',q',d',G')=(\psi(a),\psi(q),2d,2G).
\]
\end{lemma}
\begin{proof}
Since $W/2\ge q-a\ge3d$ and $W,d$ are powers, $W\ge8d$.
Thus $\kappa\in8d\Z$. The grid conditions follow from
\eqref{eq:psi}. Lemma~\ref{lem:support} gives the limit $q'$ and
$q'-G'\in\M$. Also $a'\in\M$ by~\eqref{eq:closed},
$q'\le q<r$, and $q'-a'=2(q-a)\le W\le1/2$.
This proves~\eqref{eq:state} at the next stage.

\parthead{Pulling back the supports}
If $t'$ belongs to the new set of supports, put $t=\psi^{-1}(t')$.
Since $t'\in2d\Z$, we have $t\in d\Z$ and $a<t<q$.
In particular $t-a\ge d>G$, so $t-G$ lies in the open cell and
$\psi(t-G)=t'-2G\in\M$. Thus $t\in S$. If $t'\in4d\Z$, then
$t\in2d\Z$ by the stronger alignment of $\kappa$. Applying
\eqref{eq:spacing} to the preimages and doubling all differences
gives the three new spacing assertions.

\parthead{Transporting the missing point}
The new midpoint is $Z'=\psi(Z)$. Both $Z$ and $Z-d/2$ are in the
open cell since $q-a\ge3d$. By~\eqref{eq:closed} and
\eqref{eq:limits}, absence and limit status pass to the images,
and $\psi(Z-d/2)=Z'-d'/2$. In case (ii), $2G$ is not a power.
Moreover $c>0$ in this case, since $2G$ is accepted at $c$ by
Lemma~\ref{lem:support}, which is impossible at $0$. If $a>l$, its limit status passes
to $a'$ by~\eqref{eq:limits}. If $a=l$, use instead
Lemma~\ref{lem:edge} at $c>0$ to see that $a'=V-W$ is a limit.
This proves the midpoint condition.

\parthead{Transporting the paths}
In fact $c>0$ in both cases. Otherwise $q'\le V=1$, so the positive
limit $q'$ would equal $1$, a wall, contrary to
Lemma~\ref{lem:nowall} at the new stage. This use of the lemma is
legitimate since it needs only~\eqref{eq:state} and the midpoint
condition. Thus any limit $a$ maps to a limit by the preceding argument.

Suppose $a'$ is isolated. Then $a$ is isolated, so take $b$ as
in~\eqref{eq:paths}. We have $b<R$ since $R$ is a limit above $a$.
Put $b'=\psi(b)=A(b)$. The interval $(a',b']$ contains no limit
by~\eqref{eq:limits}. Since $q-G$ is in the open cell by
Lemma~\ref{lem:support}, $q'-G'=A(q-G)$. The comparison at index
$i+1$ in~\eqref{eq:paths} is exactly the new comparison at $i$.
\end{proof}

\subsection{The last cell}
Each step doubles the positive separation $q-a$, which stays at most
$1$. Thus after finitely many steps we must have $a<l$.
The next lemma determines the cell at that stage.

\begin{lemma}\label{lem:end}
If $a<l$, then
\[
       q=R,\qquad W=m(c)=2d,\qquad l=V,\qquad
       c+d\le a\le V-3d,\qquad c>0 .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:support}, $l\in2d\Z$, $W\ge2d$ and
$c+1-2G\in\M$. Lemma~\ref{lem:edge} gives $l-G\in\M$.
Thus $l\in S$ and $l-a\ge3d$.

If $q<R$, then $W\ge4d$ and $c+1-2d-2G\in\M$ by
Lemma~\ref{lem:support}. Apply Lemma~\ref{lem:edge} with $H=d+G$
to obtain $l-d-G\in\M$. Thus $l-d\in S$, contradicting the
separation of $4d$ in~\eqref{eq:spacing}. Hence $q=R$.
The power $q-l=W/2$ is an odd multiple of $d$, so $W=2d$.

If $W<m(c)$, the preceding block at the same base has parameter
$4d$ and starts at $l-2d$. By Lemma~\ref{lem:edge}, $l-2d-G\in\M$.
Since $l-a\ge3d$, this gives $l-2d\in S$, again impossible.
Therefore $m(c)=W$, $l=V$ and $q=V+d$. Now $q-a\le1$ and
$l-a\ge3d$ give the claimed bounds on $a$. If $c=0$, then
$2d=m(0)=1/2$, forcing $a=1/4\notin\M$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:closure}]
Apply Lemma~\ref{lem:end}. In case (ii) the fusion
\[
               c\fuse a=(V+a)/2=Z-d/2
\]
is legal since $d\le a-c\le 1-3d$. Its output is below $q<r$,
contradicting~\eqref{eq:early} and the midpoint condition.
In case (i), if $a$ were a limit, then $a-d\in\M$ by (S3) and
\[
              s(c)\fuse(a-d)=(c+2d)\fuse(a-d)=Z .
\]
Indeed $-2d\le(a-d)-(c+2d)\le1-6d$, and $2d=m(c)\le1/2$.
This legal fusion again contradicts~\eqref{eq:early}.

Thus $a$ is isolated. Choose $b$ as in~\eqref{eq:paths}.
By Lemma~\ref{lem:edge}, $V-2d$ is a limit since $c>0$.
It lies above $a$, so $b<V-2d$. On the other hand,
$q-G=V+d-G\in(V,V+d)$ lies in the first block at $c$.
Consequently
\[
                 A(q-G)=V-2G>V-2d>b ,
\]
contrary to~\eqref{eq:paths} at $i=0$. This proves closure.
\end{proof}

\section{The set \texorpdfstring{$\M$}{M} is the set of fusible numbers}\label{sec:conclusion}

\begin{theorem}\label{th:equal}
The set $\M$ of Definition~\ref{def:model} is the set $\F$ of
fusible numbers.
\end{theorem}
\begin{proof}
Corollary~\ref{cor:paths} gives $\M\subseteq\F$. By
Theorem~\ref{th:closure}, $\M$ contains $0$ and is closed under
every legal fusion. Hence $\F\subseteq\M$.
\end{proof}

The gap rule is therefore a definition of $\F$, and everything
proved about $\M$ in Sections~\ref{sec:model}--\ref{sec:block} holds
for $\F$. Those sections and the proof of
Theorem~\ref{th:closure} used no property of $\F$ beyond its
definition. In particular Theorem~\ref{th:structure} shows again
that $\F$ is closed and well ordered. The symbols $s$, $m$ and
$\pred$ now have the same meaning in both sets.

\begin{proof}[Proof of Theorem~\ref{th:rule}]
Since $\M=\F$, the points $p<a$ are consecutive in $\M$. Thus $a$ is
isolated and $p=\pred(a)=a-L(a)$ by (S2), and (S4) gives the
equivalence. Here $a$ is an odd multiple of $L(a)$ and $p$ is an
even one, so $\nu(p)<\nu(a)$. Also $\nu(a)<\nu(t)$, since $t-1$ lies
strictly between two consecutive multiples of $L(a)$. Put
$c=2^{-\nu(t)}$. The smallest bit of $a+1-t$ is $c$, and $p+1$ is a
multiple of $2L(a)\ge4c$. If $S\ne0$, the smallest bit of $2S$ is
$2c$, so $\nu(p+1-2S)=\nu(t)-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The block based at $x$ with parameter $w_n$ is $I_{x,n}$, and its
prescribed child $C(r)$ is $s^{(n)}(x)$. By Lemma~\ref{lem:block},
$z=A(r)$ belongs to $\M=\F$. Its range and the legality of the
fusion follow from \eqref{eq:range}.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:meek}
Let $X$ denote the set of meek numbers. Then $\M=\F=X$.
\end{corollary}
\begin{proof}
Every meek tree is legal, so $X\subseteq\F$. If $r$ is the least
member of $\F\setminus X$, then $r\ge1$ by the initial chain.
Theorem~\ref{th:main} supplies a prescribed split of $r$ into two
strictly smaller members of $\F$. Both already have meek trees.
Joining the trees gives a meek tree for $r$, a contradiction.

One can also read the recursion using successors internal to the set
being generated. In fact let $X\subseteq\F$ contain the initial chain
and be closed under the prescribed rule computed with its own
successors whenever they exist. At a least omission $r$, take
$x=x(r)$ and $m=m(x)$ in $\F$. The base and all the finite successors
needed by the rule satisfy
\[
             x\le s^{(j)}(x)=x+2m-2^{1-j}m<x+1\le r .
\]
Here we used $2m\le1$ and $j\ge0$. Thus they all belong to $X$.
No point of $X$ can lie between two consecutive ones, since
$X\subseteq\F$. The gap, the interval and the prescribed child are
therefore identical in both sets at this step. The partner is also
below $r$, so the internal rule forces $r\in X$.
\end{proof}

\section{Heights of representations}\label{sec:height}

We now work in $\F=\M$. We start with the maximum height, to
explain why the prescribed split is useful even when one already
has a tree. We then turn to the opposite end of the interval.

\begin{lemma}[{\cite[Lemmas 2.8--2.12]{ENX}}]\label{lem:gap}
Every $z\in\F$ has a maximum height $H=\hf(z)$, and
$m(z)=2^{-H-1}$.
\end{lemma}
\begin{proof}
A tree of height $h$ has value on the $2^{-h}$-grid, by induction.
It gives a tree of height $h+1$ for $z+2^{-h-1}$. At $0$ use
self-fusion. Otherwise increase a deepest child by $2^{-h}$
inductively. The old difference is at most $1-2^{1-h}$ by the grid
bound, so legality persists. Unbounded heights at $z$ would give an
infinite decreasing sequence. Thus $H$ exists.

Conversely, a tree of height $h>0$ gives one of height at least
$h-1$ for $z-2^{-h}$. The case $h=1$ is immediate. Lower a deepest
child by $2^{1-h}$ inductively. The only possible violation is
equality of the difference with $1$, with the lowered child smaller.
Twice self-fusing that child gives the unchanged sibling's value,
exactly the desired result, at height at least $h$.

Now $v=z+2^{-H-1}$ is fusible. If a least $w$ strictly between $z$
and $v$ existed in $\F$, any tree for it would have height
$k\ge H+2$. Since $w-z$ is a positive multiple of $2^{-k}$,
decrementing gives a fusible in $[z,w)$ with height at least
$k-1>H$. This contradicts either the choice of $w$ or that of $H$.
\end{proof}

\begin{corollary}\label{cor:max}
In the prescribed tree of $r$, the path following $A$ at every
step has length $\hf(r)$.
\end{corollary}
\begin{proof}
For $r\ge1$, Lemma~\ref{lem:block}(b) maps the fusibles in the
whole half-open block bijectively onto those in $[U-w,U)$ by $A$.
Since $U$ is a limit, the successor of $A(r)$ is still below $U$.
Thus $m(A(r))=2m(r)$, including at the left endpoint.
Lemma~\ref{lem:gap} gives $\hf(r)=1+\hf(A(r))$.
Below $1$ the same identity holds at positive points by the
explicit chain. The path ends at $0$, whose height is $0$.
\end{proof}

For example, $11/8=(3/4)\fuse1$ has a tree of height $3$.
The prescription instead gives $(7/8)\fuse(7/8)$, a tree of
height $4$, which is maximal.

\subsection{Interpolation}
Put $h_0(z)=\max\{\nu(z),\lceil2z\rceil\}$. Induction on a tree
of height $h$ gives $\nu(z)\le h$ and $z\le h/2$, since fusion
increases the larger input by at most $1/2$. Recall that $\nu(z)$
uses the reduced denominator, so it is $0$ at every integer,
even when the signed exponent $e(z)$ of Section~\ref{sec:notation}
is negative.

We already know by Corollary~\ref{cor:round} that we can round
fusibles to coarser grids. To see that interpolation is independent
of meekness and well-ordering, we give a finite proof of the
rounding fact as well.

\begin{lemma}[Grid rounding]\label{lem:round}
Both roundings of $z\in\F$ to mesh $2^{-j}$ belong to $\F$ for every $j\ge0$.
\end{lemma}
\begin{proof}
For $j=0$ all nonnegative integers are obtained by repeated self-fusion. For $j>0$ write $z=a\fuse b$, $a\le b$, omitting the trivial case $z=0$. Let $D=2^{1-j}$ and denote lower and upper $D$-roundings by subscripts $-$ and $+$. By induction on $j$ the entries of
\[
 (a_-,b_-),\qquad (a_+,b_-),\qquad(a_+,b_+)
\]
are fusible. The outer pairs differ by at most $1$ since translation by $1$ preserves the grid. In the middle pair $b_--a_+<1$ and $a_+-b_-\le D$. At equality of the absolute difference with $1$, the numerical midpoint formula returns the larger entry itself, so no illegal fusion is needed. The three sums bracket $a+b$ in steps of $0$ or $D$. They include both $D$-roundings of $a+b$. Adding $1$ and halving proves the claim.
\end{proof}

\begin{lemma}\label{lem:top}
Every point of mesh $2^{-h}$ in $((h-1)/2,h/2]$ has a tree of height $h$ for $h\ge1$.
\end{lemma}
\begin{proof}
For $h=1$ use $0\fuse0$. Otherwise take the two roundings of $z-1/2$ to mesh $2^{1-h}$. Their average is $z-1/2$ and their difference is at most $1/2$. The upper rounding lies in the preceding interval. The lower is there too or equals $(h-2)/2$, which has a self-fusion tree of height $h-2$. Now use induction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:h}]
Given a witness of height $H$ and $h_0(z)\le h\le H$, induct on $h$. At a previously established height $k$ we may also use the consequence that $h_0(v)\le k$ implies a tree of height at most $k$ for any $v\in\F$. Indeed, take any witness and shorten it if necessary.

The cases $h=0,1$ are immediate. For $h\ge2$ use Lemma~\ref{lem:top} if $z>(h-1)/2$. Otherwise the root of the given tree has children $a\le b$ strictly below $z$. Put $\Delta=2^{1-h}$. Since $a+b=2z-1$ lies on the $\Delta$-grid, either both children are aligned or neither is. If both are aligned, one has a witness of height at least $h-1$. Give that child height $h-1$ and the other height at most $h-1$ by induction.

In the unaligned case let $A$ be the lower rounding of $a$ and $B$ the upper rounding of $b$. The two fractional grid parts sum to $1$. Thus
\[
 (A,B),\qquad (A+\Delta,B-\Delta)
\]
have the required sum, and their entries are fusible by Lemma~\ref{lem:round}. All entries are at most the aligned endpoint $(h-1)/2$. The difference $B-A$ is a positive multiple of $\Delta$
strictly less than $1+2\Delta$. Hence $\Delta\le B-A\le1+\Delta$.
The inward difference $B-A-2\Delta$ lies in $[-\Delta,1-\Delta]$,
so the inward pair is legal even if the order reverses. If a legal pair has an odd grid index, that entry has denominator exponent $h-1$, supplying the needed height by induction.

If the inward indices are both even, both outward indices are
odd. Thus only the case of even inward indices and an illegal
outward pair remains. Then $B-A$ is an even multiple of $\Delta$ in $[1,1+\Delta]$, hence equals $1$. Set $t_0=A$ and $t_{i+1}=A\fuse t_i$. These fusions are legal and $t_i=A+1-2^{-i}$. Thus $B-\Delta=t_{h-1}$ has a witness of height at least $h-1$. Use induction on this child and the weaker consequence on $A+\Delta$.
\end{proof}

\begin{example}
At $h=5$ the children $31/32$ and $61/32$ give $31/16$. Rounding outwards gives the forbidden pair $(15/16,31/16)$. Rounding inwards gives $(1,15/8)$ with both indices even on the sixteenth grid. The last paragraph of the proof supplies the missing height witness at $15/8$.
\end{example}

\section{The order type below a wall}\label{sec:cuts}

For a well-ordered set $S$ write $\ot(S)$ for its order type.
We use the elementary fact that every nonempty final segment of
a well-order of type $\omega^\alpha$ has the same type. Indeed
the sum of two ordinals smaller than $\omega^\alpha$ is smaller
than $\omega^\alpha$, by Cantor normal form.

For $x=1/2$, the only fusible number strictly below $x$ is $0$,
so $\iota(x)=2$. The interval below $1$ has order type $\omega$.
Each block $I_{0,j}$ between $1$ and $3/2$ contains another copy
of a tail of this chain. In the first block the partner ranges
over $\F\cap[1/2,1)$, and in the next it ranges over
$\F\cap[3/4,1)$. Hence $o(3/2)=\omega+\omega\cdot\omega=\omega^2$.

\begin{proof}[Proof of Theorem~\ref{th:cuts}]
Induct on $x$ in $\F$. At $0$ the assertion is the description
of the chain below $1$. Suppose $x=s(u)$ and put $\alpha=\iota(u)$.
The part below $u+1$ has type $\omega^\alpha$ by induction.
Each successive interval $I_{u,j}$ carries a copy of a nonempty
final segment of this part by Lemma~\ref{lem:block}(b).
Indeed the preimage is $\F\cap[u+1-w_j,u+1)$, and $u+1$ is a limit.
These copies exhaust the interval from $u+1$ up to, but excluding,
$x+1$. Consequently
\[
  o(x+1)=\omega^\alpha+\omega^\alpha\cdot\omega
        =\omega^{\alpha+1}=\omega^{\iota(x)} .
\]
If $x$ is a limit, let $u$ tend to $x$ from below in $\F$.
The intervals $[0,u+1)$ exhaust $[0,x+1)$, so the result follows
by continuity of $1+\beta$ and $\omega^\beta$ in $\beta$.
Iteration gives the integer cuts and hence $\ot(\F)=\eps$.
\end{proof}

\section{The largest gap}\label{sec:largest}

The order type of a unit interval gives little indication of
the lengths of its gaps. For this we return to the digits.
Write
\[
 d_n=-\log_2 m(n),\qquad E_j=1-2^{-j}=\sum_{i=1}^j2^{-i}.
\]
By Corollary~\ref{cor:gap}, $d_n$ is a positive integer.
The first point after $n$ has deficit $E_{d_n}$ from $n+1$.
Thus $d_n$ is exactly the largest $j$ for which $E_j$ is accepted at $n$.

\begin{lemma}\label{lem:mesh}
Every point of $[n,n+1]$ on the grid of mesh $2^{-d_n-1}$
is fusible except $n+2^{-d_n-1}$. Moreover $d_{n+1}\ge d_n+1$.
\end{lemma}
\begin{proof}
Put $d=d_n$. A nonnegative dyadic deficit strictly below $1$ with at most $d$ bits
is dominated by $E_d$ since its $i$th bit is at most $2^{-i}$.
Lemma~\ref{lem:nest} accepts it at $n$. Among the deficits in
$[0,1)$ on the finer grid, only $E_{d+1}$ has more than $d$ bits.
This one is rejected by the choice of $d$. The endpoint $n$ itself
is fusible.

At $n+1$ the leading half of $E_{d+1}$ moves the state to
$n+1/2$, leaving $E_d/2$. This is admissible there and is dominated
by $E_d$ at the smaller state $n$. Apply Lemma~\ref{lem:nest}
once more.
\end{proof}

It follows that the first gap has length $m(n)$, while every
subsequent gap in the same unit has length at most $m(n)/2$.
The same bound holds in all later units, since the integers are
fusible and $d_j$ increases strictly. This proves the assertion
about the maximum in Theorem~\ref{th:g}. For example, the test at
$2$ in Section~\ref{sec:nested} gives $g(2)=2^{-10}$. Thus the
first gap beyond $2$ has length $1/1024$, and every subsequent
gap has length at most $1/2048$. Lemma~\ref{lem:mesh} singles out
$2+1/2048$ as the only missing point of that finer grid in $[2,3]$.
Since $d_3\ge11$, there are no further exceptions on the half-line.

\subsection{A decreasing sequence of states}
Read $E_{d_n}$ at $n$ and write $a_0=n$. As long as the state is
positive, denote the state after the $i$th bit by $a_i$.
The final bit must be read at $0$. Otherwise we could append a
smaller bit, since every state accepts a single admissible bit.
More explicitly, the next bit after doubling or leaving the
remainder unchanged still fits at the new state, since the pairs
produced by Proposition~\ref{prop:moves} are admissible.
Thus, writing $d=d_n$, we have
\begin{equation}\label{eq:states}
          n=a_0>a_1>\cdots>a_{d-1}=0,\qquad
                  a_i\in2^{-i}\Z .
\end{equation}
For the alignment, the $i$th bit actually read is $2^{-i}$ times
a nonnegative integral power of $2$. At a limit we subtract this
bit. At an isolated point we subtract $L(a_{i-1})$, which is at
least as large and therefore on the same grid.
For $n>0$ the first move gives $a_1=n-1/2$.

We need an upper bound on the length of~\eqref{eq:states}.
Merely replacing $a_i$ by its ordinal index would leave us with
the problem of estimating the coefficients of that index.
We instead leave room between successive codes.
For instance the code for $3/2$ will be $\omega^2\cdot2$,
although its index is $\omega^2$. Indeed $3/2=s(0)+1$,
so the latter assertion follows from Theorem~\ref{th:cuts}.

\subsection{Ordinal codes with small coefficients}\label{sec:codes}
Recall that the Cantor normal form of a nonzero ordinal below
$\eps$ is a finite sum $\omega^{\alpha_1}c_1+\cdots+
\omega^{\alpha_l}c_l$, with strictly decreasing exponents and
positive integer coefficients. Two such sums are compared at
the first differing exponent or coefficient, with a proper prefix
smaller than the longer sum.
For an ordinal $\alpha<\eps$ let $N(\alpha)$ be the largest
coefficient in its Cantor normal form, including recursively all
coefficients in the exponents. Set $N(0)=0$. For example,
$N(\omega^{\omega^3\cdot2}+\omega\cdot5)=5$.

\begin{lemma}\label{lem:code}
There is a strictly increasing map $R:\F\to(0,\eps)$ with
\[
 R(n)=\tau_n,\qquad
 N(R(z))\le k+1\quad\text{if }z\in2^{-k}\Z,\quad k\ge0 .
\]
For $n\ge2$ we have
$R(n-1/2)=\omega^{R(n-3/2)}\cdot2$.
\end{lemma}
\begin{proof}
Set $R(0)=1$, $R(1)=\omega$ and
$R(1-2^{-j})=j+1$ for $j\ge1$. Suppose we have defined $R$
through the integer $n\ge1$. We assign a code $B(a,D)$ to each
accepted test with $a\le n$ and $0\le D<\lambda(a)$.
Set
\[
 B(a,0)=\omega^{R(a)},\qquad B(0,2^{-j})=j .
\]
For $a,D>0$ let $2^{-j}$ be the leading bit and $(b,T)$ the
pair left by the first transition. Define
\begin{equation}\label{eq:code}
 B(a,D)=\omega^{R(b)}\cdot j+B(b,T).
\end{equation}
Here $j\ge1$ refers to the bit as read, including any earlier
doublings. The new pair again satisfies $T<\lambda(b)$.
Complete the unit by putting
\[
 R(n+1-D)=B(n,D)\qquad(0\le D<1,\ n+1-D\in\M).
\]

For example, the test of $9/8$ in Section~\ref{sec:nested} gives
\[
 R(9/8)=B(1,7/8)=\omega^2+B(1/2,3/8)
            =\omega^2+\omega\cdot 2+2 .
\]
The final $2$ comes from $B(0,1/4)$ after the isolated transition
doubles the last unread bit.

We check the order. At fixed $a$, the codes are positive, at most
$\omega^{R(a)}$, and strictly decreasing with $D$. This follows
by induction on $a$. The assertion at $0$ is immediate.
For a given first bit at $a>0$, the codes lie in
\[
  \big(\omega^{R(b)}\cdot j,\ \omega^{R(b)}\cdot(j+1)\big]
\]
and are strictly below $\omega^{R(a)}$ since $b<a$.
As $j$ increases, $b$ increases at a limit and stays fixed at an
isolated state. In either case these intervals are disjoint and
ordered. For equal first bits, use the induction hypothesis on the
tails, which are either both doubled or both unchanged.
At the integer $n$ the first state $b=n-2^{-j}$ exceeds $n-1$.
Thus every new code exceeds $\omega^{R(n-1)}=\tau_n$, and the last
one is $\tau_{n+1}$. A sole initial half gives the stated formula.

Finally, if $a,D$ are on mesh $2^{-k}$, each transition stays on
that mesh. The state codes already constructed have norm at most
$k+1$ by induction on the unit. In~\eqref{eq:code} the next
nonempty test has leading exponent strictly below $R(b)$, since
its next state is smaller than $b$ (at $0$ its code is finite).
Only the empty tail adds $1$ to the coefficient $j$. Since
$j\le k$, all coefficients, including those in the exponents,
are at most $k+1$.
\end{proof}

\section{Hardy descent and the inverse gap}\label{sec:hardy}
The next argument compares two descents. One is the finite run
in~\eqref{eq:states}. The other evaluates a Hardy function.
We shall arrange that the second descent passes through one
specified ordinal for each state of the first, increasing the
numerical argument along the way.

For $t\ge1$ use the fundamental sequences of \cite[Section 3]{ENX}. Removing one copy of the last term of a nonzero limit gives $\alpha=\gamma+\omega^\eta$, $\eta>0$, and
\[
 [\alpha]_t=
 \begin{cases}
 \gamma+\omega^\xi t&\eta=\xi+1,\\
 \gamma+\omega^{[\eta]_t}&\eta\text{ a limit}.
 \end{cases}
\]
Set $H_0(t)=t$, $H_{\alpha+1}(t)=H_\alpha(t+1)$ and $H_\alpha(t)=H_{[\alpha]_t}(t)$ at limits. Equivalently, evaluate by descending the ordinal and increasing $t$ by $1$ at each successor. The recursion terminates by well-ordering.

The fast-growing convention is $F_0(t)=t+1$, $F_{\alpha+1}(t)=F_\alpha^{(t)}(t)$ with $t$ iterations, and $F_\alpha(t)=F_{[\alpha]_t}(t)$ at limits below $\eps$. Finally $F_{\eps}(t)=F_{\tau_t}(t)$. If the Cantor normal forms of $\mu,\nu$ concatenate without absorption, then
\[
 H_{\mu+\nu}(t)=H_\mu(H_\nu(t)),
\]
since the descent exhausts the suffix before touching the prefix. Thus $H_{\omega^\alpha}=F_\alpha$ by induction, using $[\omega^{\alpha+1}]_t=\omega^\alpha t$ and the limit rule. In particular $H_{\tau_n}=F_{\tau_{n-1}}$ for $n\ge1$, and $F_2(t)=t2^t$.

For example, the descent from $(\omega,3)$ first goes to $(3,3)$
and then to $(2,4),(1,5),(0,6)$. It visits the target $2$.
From $(\omega,1)$ the first step goes to $(1,1)$ and skips $2$.
Thus choosing the initial numerical argument matters when we wish
to visit a specified target.

\begin{lemma}[Visiting a target]\label{lem:visit}
If $\beta<\alpha<\eps$ and $N(\beta)<t$, the Hardy descent from $(\alpha,t)$ visits $\beta$ with numerical argument at least $t$.
\end{lemma}
\begin{proof}
At a limit $\alpha=\gamma+\omega^\eta$ we prove $[\alpha]_t>\beta$ by induction on $\alpha$. This holds immediately if $\beta\le\gamma$. Otherwise its suffix after $\gamma$ has leading exponent $\xi<\eta$. If $\eta$ is a successor, the new exponent is at least $\xi$, and in case of equality the coefficient $t$ strictly beats the leading coefficient of the suffix. If $\eta$ is a limit, induction gives $[\eta]_t>\xi$ since $N(\xi)\le N(\beta)$. This proves the strict comparison. A successor step cannot skip $\beta$, and the numerical argument never decreases.
\end{proof}

\begin{proof}[First upper bound for Theorem~\ref{th:g}]
We show more generally that $2^{d_n}\le H_{\tau_n}(t)$ for
$n\ge3$ and every $t\ge3$. Put $d=d_n$ and let $r_i=R(a_i)$
in~\eqref{eq:states}. We use the strictly increasing function
\[
              D(\rho)=\omega^2(\rho+1).
\]
Its purpose is to reserve a final term $\omega^2$ at each step.
We have $N(D(\rho))\le N(\rho)+3$, since adding $1$ increases
the norm by at most $1$ and left multiplication by $\omega^2$
adds $2$ on the left of each exponent.

Start the Hardy descent at $(\tau_n,t)$. The first target
$D(r_1)$ is below $\tau_n$ and has norm at most $2$. Indeed
$r_1=\omega^{R(n-3/2)}\cdot2$, with infinite exponent for $n\ge3$,
so $D(r_1)=r_1+\omega^2$. Use Lemma~\ref{lem:code} at mesh $1/2$
and then Lemma~\ref{lem:visit} to reach this target.

Suppose the descent reaches $D(r_i)$ with argument $u\ge i+2$.
Exhausting the final term $\omega^2$ reaches $\omega^2r_i$ with
argument $u'=F_2(u)=u2^u$. If $i<d-1$, then
\[
   D(r_{i+1})\le\omega^2r_i,\qquad
   N(D(r_{i+1}))\le i+5<u'.
\]
The next target is therefore either the present ordinal or one
we visit by Lemma~\ref{lem:visit}. Its argument is at least $i+3$.
At $i=d-1$ the final term alone raises the argument to at least
$2^d$. This proves the upper bound with $t=3$.
The comparison $F_{\tau_{n-1}}(3)\le F_{\eps}(n-1)$ for $n\ge8$
uses monotonicity in the numerical argument~\cite[Lemma 3.4]{ENX}.
The lower bound and the remaining cases follow in Sections~\ref{sec:diag} and~\ref{sec:single}.
\end{proof}

\section{Computing with binary prefixes}\label{sec:alg}

We prove Theorem~\ref{th:poly}. The input is an ordinary fraction
in binary. In particular the denominator $2^k$ occupies $k+1$
bits. The result does not concern a compressed encoding in which
one writes only the exponent $k$.

Definition~\ref{def:model} decides a number once the gap around a
smaller number is known. The digit test of
Proposition~\ref{prop:moves} finds these gaps while reading the
digits. The difficulty in implementing it is
to tell whether the current state is a limit. A direct recursive
implementation could repeat the entire test in a lower unit each
time it reads a bit. We describe how to save the computations on
all earlier prefixes. Appending one bit to a deficit then requires at most one
recursive append in each lower unit.

\subsection{When a prefix cannot be extended}
Write a positive fusible $z$ uniquely as $h-D$, where $h=\lceil z\rceil$
and $0\le D<1$. Run the test at $h-1$ on the bits of $D$ in
decreasing order. If we read a bit at state $0$, say that the
test is \emph{exhausted}. This bit is accepted but no further bit
can be read. Merely arriving at $0$ does not exhaust the test.

\begin{lemma}\label{lem:status}
An accepted prefix represents an isolated positive point if and only
if its test is exhausted.
\end{lemma}
\begin{proof}
The empty prefix represents the positive integer $h$, a limit.
Otherwise, adding a sufficiently small positive dyadic to the
deficit leaves its initial bits unchanged. If the test is exhausted
no such extension is accepted. If it is not exhausted, any sufficiently
small single bit can be appended, even after the doublings made by
the test. These extensions approach the point from below.
\end{proof}

\subsection{Saving the states}
A record for $z=h-D>0$ contains $h$, the position of the last
bit of $D$ ($0$ for the empty prefix), and a pointer to the
record obtained by deleting that bit, if any. It also contains
the number $c$ of doublings so far and either an exhaustion mark
or a pointer to the record for the current state $a$. $0$ has
a special record of its own. An integer $h\ge1$ needs just an
empty prefix with $c=0$ and a pointer to $h-1$.

The operation $\operatorname{Append}(z,j)$ reads a new bit $2^{-j}$
strictly smaller than every bit already read, with $j\ge1$.
It returns a record for $z-2^{-j}$ or reports rejection.
Records are never overwritten. In particular an old prefix
retains its old state, including all the information needed
in lower units.

\begin{enumerate}
\item If the record is exhausted, reject. If $a=0$, make an
exhausted record for the new prefix.
\item If $a$ is a positive limit, set $b=2^{c-j}$.
Use $\operatorname{Append}(a,j-c)$ to obtain the new state
$a-b$. Leave $c$ unchanged.
\item If $a$ is positive and isolated, the new state is
$a-L(a)$. Obtain its record by the carry operation below,
and increase $c$ by $1$.
\end{enumerate}
In every successful case the parent pointer of the new prefix
points to the record of $z$. The status needed in steps 2 and 3
is read directly from the record of $a$ by Lemma~\ref{lem:status}.

\parthead{Carry operation}
Write $a=h'-E$. As $a$ is isolated, $E>0$ and its last bit is
$L(a)$. To add this bit to $E$, remove the final run of consecutive
$1$s by following parent pointers. If the run began at position
$i>1$, append the single bit $2^{1-i}$ to what remains, using
$\operatorname{Append}$ at that prefix. Position $i-1$ was $0$.
If the run began at position $1$, the result is the integer $h'-1$,
already available. For example, at $a=9/8$ the deficit from $2$
is $.111$ in binary. The carry returns the record for $1$.
At $a=7/8$ the deficit from $1$ is $.001$, so the replacement
deficit is $.01$ and the returned state is $3/4$.

\begin{lemma}\label{lem:cost}
The operation is correct and makes at most one recursive call
per lower unit. On a grid of mesh $2^{-k}$, appending one bit
to a record with upper endpoint $h$ creates at most $h$ records
and uses $O(h(k+1))$ elementary operations on indices and pointers.
\end{lemma}
\begin{proof}
At the beginning of a test the first bit is strictly below $1$.
At any positive state $a$ the bit $b$ being read satisfies
$b<\lambda(a)$. Indeed at a limit the next bit is smaller than
$b=L(a-b)$, and after an isolated move it is at most $b$,
strictly below $\lambda(a-L(a))\ge2L(a)$. This proves the
invariant by induction. Thus in step 2 the new bit really can be
appended to the existing deficit of $a$ without a carry, and
(S3) guarantees acceptance. In step 3 the carry constructs exactly
the predecessor given by (S2). Its prefix before the replacement
bit already has a record, and the new prefix is accepted since
the predecessor is fusible. In both cases the only recursive call
has upper endpoint at most $h-1$, as $a\le h-1$.
Induction on $h$ now proves correctness.

No position exceeds $k$. Scaling a bit by a doubling or carrying
it to the left can only decrease its position. A carry visits at
most $k$ parent pointers, and one new record suffices at each
level. All pointers into earlier computations are shared.
\end{proof}

\subsection{Membership and the two successors}
For membership, first reduce the fraction and discard negatives
and nondyadics. Integers are immediate. Given $r=n+1-D$ with
$0<D<1$ on mesh $2^{-k}$, it suffices to process at most $k$
bits. If $n\ge k$, membership follows already from $d_n\ge n+1$
and Lemma~\ref{lem:mesh}. Otherwise construct the integer records
through $n+1$ and append the bits of $D$. The test uses $O(k^2)$
records and $O(k^3)$ operations on indices and pointers.
The integers in a record have $O(\log(k+2))$ bits. The algorithm needs no tests on ordinals. These bounds give a
polynomial bit bound even if a pointer lookup is implemented by a
linear scan.

For the weak successor on this same input, stop as soon as the
test is exhausted and return the value of the prefix then read.
If the test finishes without exhaustion, return $r$. Indeed, if
the exhausted prefix has deficit $P$ and last bit $b$, then
\[
                       P\le D<P+b .
\]
Every dyadic deficit strictly between $P$ and $P+b$ extends that
prefix and is rejected. Hence $n+1-P$ is the required ceiling.
For instance the deficit of $17/16$ from $2$ is $.1111$ in binary.
The prefix $.111$ exhausts the test, giving $9/8$.

Finally let $r\ge0$ be rational and seek its strict successor.
Set $n=\lfloor r\rfloor$ and expand $n+1-r$ in binary using
the \emph{nonterminating} expansion, including $.111\ldots$ for
$1$. Run the same procedure until exhaustion. This must happen,
since infinitely many bits would otherwise give an infinite
decreasing sequence of states. At exhaustion we have
\[
                        P<n+1-r\le P+b .
\]
The same excluded open interval proves strict minimality, even
when equality holds on the right. For a nondyadic query the weak
and strict answers coincide. Negative queries give $0$.

At $r=9/8$ the terminating deficit $.111$ gives $9/8$ as the
weak successor. For the strict successor we read $.110111\ldots$
instead. The third set bit is now at position $4$, so the test
exhausts at $.1101$, returning $2-13/16=19/16$.

If the last bit of $P$ has position $k$, the reduced denominator
of the answer is exactly $2^k$. The first $k$ places have been
generated by binary long division. Also $n\le k$, since each
positive transition decreases the state by at most $1$, and
exhaustion requires reaching $0$. Thus even initializing the
integer records costs only polynomial time in the output length.
Lemma~\ref{lem:cost} finishes the proof of Theorem~\ref{th:poly}.

\subsection{A correction to the recursive successor formula}
The same strict successor $S(r)$ can be computed by the block rule.
We record the formula because the rule printed in \cite[Table 3]{ENX} returns
$1/2$ on input $1/2$. Use $S(r)=0$ for $r<0$ and the chain
below $1$ for $0\le r<1$. For $r\ge1$ put
\[
 y=S(r-1),\quad m=1/\operatorname{den}(y),\quad
 w=2^{\lceil\log_2(y+1-r)\rceil},\quad c=y+m-w .
\]
Here $\operatorname{den}$ means the reduced denominator. Then
\[
                   S(r)=c\fuse S(2r-c-1).
\]
Indeed $y=s(x(r))$, so $m=L(y)$, $w$ is the parameter of the
block and $c=C(r)$. The successor of $A(r)$ stays below the
cap, proving the formula by Lemma~\ref{lem:block}. In particular
the final fusion of the recursion uses $c$. For $r=5/4$ it gives
$(3/4)\fuse(7/8)=21/16$. The output may have other splits, here
$(1/2)\fuse(9/8)$. Both recursive calls have strictly
smaller answers than $S(r)$, so well-ordering proves termination.

\section{Running times of the ENX searches}\label{sec:printed}

The preceding algorithm stores prefixes of one binary expansion.
The searches of ENX~\cite[Algorithms 1--3]{ENX} examine pairs of inputs.
We prove Theorem~\ref{th:searchintro} and give a uniform bound for
rational queries. We use the correctness and termination of the
searches proved in~\cite[Lemma 2.18]{ENX}. We count recursive calls,
including the initial call, and assume ordinary exact arithmetic.

\subsection{The dyadic case}
\begin{theorem}\label{th:weak}
On input $r=p/2^k\ge0$, \textnormal{\scshape WeakSucc}~\cite[Algorithm 3]{ENX} makes at most $3^{p+1}$ calls.
With memoization it takes $O((p+1)^2)$ arithmetic operations
on numbers of $O(k+\log(p+2))$ bits. The same bounds apply to
the search in \textnormal{\scshape IsFusible}~\cite[Algorithm 2]{ENX} after its dyadic test.
Neither printed recursion runs in polynomial time in binary input length.
\end{theorem}
\begin{proof}
Fix the grid of mesh $2^{-k}$. The weak successor of a grid point
is on the grid, by rounding the answer down using
Corollary~\ref{cor:round}. If it strictly exceeds the query and is
positive, it is isolated by minimality and closedness, so its
predecessor also lies on the grid by (S2).

Recall the loop at a positive query $r$. Initially $y=r$.
While $y\ge r-1/2$, the two successive queries are
\[
                  u=2r-y-1,\qquad v=2r-x-1,
\]
where $x$ is the answer to the first. An exact answer to either
query ends the search. Otherwise let $b$ be the second answer.
The algorithm considers $x\fuse b$ and resets
$y=b-1/\operatorname{den}(b)$, the predecessor of $b$ when
$b>0$. At $b=0$ the reset gives $-1$ and the loop ends.

At loop entry $y\le r$. Indeed $u\le r-1/2$, so $x\le r$ by the
half-integer grid, and in the absence of an exact first answer
$x>u\ge r-1$. Thus $v<r$. To see $b\le r$, put
$\delta=x+1-r\in(0,1]$ and take a power $p'$ with
$\delta\le p'<2\delta$, $p'\le1$. The number $x+1-p'$ is fusible, by induction on $j$ from
the legal fusion $x+1-2^{-j}=x\fuse(x+1-2^{1-j})$ for $j\ge1$, and
it lies in $(v,r]$. This also establishes the invariant for the
next iteration.

After a reset we have $y<v$ for the previous $v$, by the strict
second answer and the predecessor rule (also at $b=0$, since
$v\ge r-1>-1$). The next first query therefore exceeds the
previous $x$. Thus first queries strictly increase and second
queries strictly decrease. A negative first query returns $0$,
so there is at most one. A negative second query ends the loop.
Every nonnegative child query is on the grid strictly below $r$
and occurs at most twice. For the call count this gives
\[
       C(p)\le3+2\sum_{j=0}^{p-1}C(j)\le 3^{p+1}
\]
by induction, with $C(0)=1$. There are at most $p+1$ nonnegative
states, each requiring $O(p+1)$ operations apart from its children.
A temporary fusion may introduce one extra denominator bit.

At a positive integer $r$ the first call is on $r-1$ and returns
exactly that integer. Hence there are $r+1$ calls, exponential in
the input length for $r=2^j$. The same example applies to
\textnormal{\scshape IsFusible}.
\end{proof}

\subsection{A uniform bound for rational queries}
For completeness we bound the other branch of \textnormal{\scshape WeakSucc}.
On a nondyadic rational its execution coincides with that of
\textnormal{\scshape Succ}~\cite[Algorithm 1]{ENX}. Indeed, the very first query is
$r-1$, and all subsequent queries at that level subtract dyadics
from $2r-1$. An odd factor in the reduced denominator survives.
Thus the equality exits never apply, and a dyadic loop variable
cannot equal $r-1/2$. The following coarse bound uses the same
ordinal codes as the gap estimate.

\begin{theorem}\label{th:stack}
Let $r\ge0$ have binary input length $L$, and let
$h=\max\{2,\lceil r\rceil\}$. The number of calls of \textnormal{\scshape Succ}
is at most $H_{\tau_{h+3}}(L+20)$. The same bound holds for
\textnormal{\scshape WeakSucc} on nondyadic inputs.
\end{theorem}
\begin{proof}
We measure the stack in a depth-first execution. At a frame
with query $v\ge0$ the loop has $v-1/2<y\le v$ at entry and
uses the same formulas as above, now with strict answers. For
each call from $v$ to $u$ choose a witness $z\in\F\cap(u,v]$.
For the first call take $\lfloor2v\rfloor/2$, since $u<v-1/2$.
For the second use $x+1-p'$ as in the preceding proof, with
$\delta=x+1-v$. In particular every second answer is at most $v$.
Successive second answers in one frame decrease strictly, since
the next query for a second answer is strictly below the reset
value of $y$, which is fusible whenever the loop continues.
Witnesses decrease strictly down a stack, since the next witness
is at most the new query.

Put $T=\tau_h\cdot2$ and $\Lambda=\tau_{h+1}$. Give each frame
two ordinal parameters $a,b$. Initially both are $T$ at the root.
A child starts with $a=R(z)$ for the witness on its incoming call
and $b=T$. A frame retains its $a$ throughout. At each loop restart
replace $b$ by the code of the second answer just obtained.
Thus $a$ decreases on a call and $b$ decreases on a restart, since
all coded values are at most $h$.

Give the frame exponent
\[
                 E=\Lambda a+\omega b+i ,
\]
where the phase $i$ starts at $2$, falls to $1$ on calling the
first child and to $0$ on calling the second, and returns to $2$
on restarting. A negative query simply returns. Form the ordinal
$\rho$ by summing $\omega^E$ from the bottom of the stack to the
top. The exponents decrease strictly in this order, since
$\omega T+2<\Lambda$. Each push lowers the waiting frame's
exponent before appending a smaller one. A restart lowers that
frame's exponent, and a return deletes the top term.
Thus every such transition strictly decreases $\rho$. Initially
$E<\Lambda^2<\tau_{h+2}$ and $\rho<\tau_{h+3}$.

Here are details controlling the norms. If the original denominator
is $q$, after $j$ transitions every query has denominator dividing
$q2^j$ and each returned dyadic has denominator dividing $2^j$.
Indeed a return is either $0$ or a fusion of two earlier
answers. If the return is the $j$th transition, both were
already on the $2^{1-j}$-grid. Predecessor steps introduce no
extra place, and the query formulas preserve the stated common
denominator. A witness chosen after $j$ transitions needs at most $L+j+1$
binary places, since $\delta\ge1/(q2^j)$ in the second case.
By Lemma~\ref{lem:code}, $N(a),N(b)\le L+j+2$.
Left multiplication by $\Lambda$ or $\omega$ adds respectively
$\tau_h$ or $1$ on the left of each exponent. The resulting two
groups of exponents are disjoint, as $\omega b<\Lambda$, and
the phase is finite. Thus $N(\rho)\le L+j+5$, using also the
strict decrease of the stack exponents.

As in Section~\ref{sec:hardy}, use the targets
$D(\rho)=\omega^2(\rho+1)$. The initial target is below
$\tau_{h+3}$ with norm less than $L+20$. After $j$ transitions
the argument at the target is at least $L+20+j$. Exhausting its
last $\omega^2$ increases the argument by at least $1$, more than
enough to visit the next target, whose norm is at most $L+j+9$.
This uses Lemma~\ref{lem:visit} whenever the target is strictly
below the ordinal reached. There is one return per call, so the
final numerical argument bounds the call count.
\end{proof}

\subsection{Sharper bounds in the formal search model}
The evaluation relations in the Lean development also give more
precise estimates. For $q\ge1$ write $\ell(q)=\lfloor\log_2 q\rfloor$. For $r=p/2^k\ge0$ the memoized weak search uses
at most $1+2(p+1)^2$ calls including cache hits and
$8+64(p+1)^2$ arithmetic, comparison and indexed table operations.
For strict search at a rational $r$ with reduced denominator $q$, put
$b=\max(1,\lceil r\rceil)$ and $t=\ell(q)+6$. If $c$ counts calls,
then $t+c\le H_{\tau_{b+3}}(t)$. The same bound holds for weak
search on nondyadics. These refinements are given by
\decl{lean/Results/MemoCost.lean}{163}{ENX.Search.memo\_arithmetic}, \decl{lean/Results/Temporaries.lean}{146}{memo\_words},
\decl{lean/Results/Uniform.lean}{99}{strict\_calls} and \decl{lean/Results/Rational.lean}{133}{nondyadic\_runs}. The formal proof also
establishes existence of the strict evaluation.

\section{The diagonal cut and dyadic grid bounds}\label{sec:diag}
We now prove the lower bound in Theorem~\ref{th:g} for $n\ge4$.
The case $n=3$ follows in Section~\ref{sec:single}.
For a fusible $x$ write $g(x)=m(x)$ for the outgoing gap and
$h(x)=\hf(x)$ for maximum height. By Section~\ref{sec:largest}
this notation for $g$ agrees at integers with the tail maximum.
Write $b_i=2^{-i}$ and
\[
                    u_{N,i}=N+1-b_i .
\]
This is the last point of the grid $b_i\mathbb Z$ strictly below $N+1$.
It is fusible since $u_{N,0}=N$ and $u_{N,i+1}=N\fu u_{N,i}$.
In particular $h(u_{N,i})\ge h(N)+i$.
\begin{theorem}\label{main}
For every integer $n\ge4$,
\[
\boxed{\displaystyle
 F_{\eps}(n-2)<h(n)<\frac1{g(n)}
 <F_{\tau_{n-1}}(3)\le F_{\eps}(n-1).}
\]
For integers $N\ge3$ and $i\ge3$ we also have
\[
 F_{\tau_{N-1}}(i-2)\le h(u_{N,i})<\frac1{g(u_{N,i})}
                 \le F_{\tau_{N-1}}(i+3).
\]
\end{theorem}

The first line locates the reciprocal gap strictly between consecutive
values of the diagonal. In the
second line the hierarchy level is fixed while the grid is refined.
Only five units separate the two arguments, independently of both
parameters.

The idea is to interpret iteration as passage through adjacent
intervals. A label $\alpha$ at a point will certify the existence of
enough downward moves to simulate a computation in the hierarchy.
Translating a point one unit to the right will replace its label
by $\omega^\alpha$.
\subsection{Gaps and runs of \texorpdfstring{$1$}{1}s}
We use the digit characterization and height theorem of Sections~\ref{sec:model}--\ref{sec:height}. In particular $g(x)=b_{h(x)+1}$ and both roundings of a fusible
number to a binary grid are fusible. Say that $x$ is on mesh $k$ if
$x\in b_k\mathbb Z$. A tree of height $k$ has its value on mesh $k$.

For later use we record the identity
\begin{equation}\label{wall}
                 h(N+1)=1+h(u_{N,h(N)+1}).
\end{equation}
At the left endpoint $N+1$ of the first prescribed interval over $N$,
the left input is $N+g(N)$ and the right input is $N+1-g(N)$.
The height theorem adds $1$ to the maximum height of this right input.

\begin{lemma}\label{double}
For every $x\in\F$, $h(x+1)\ge2(h(x)+1)$.
\end{lemma}
\begin{proof}
At $0$ use $(0\fu0)\fu(0\fu0)$. Otherwise take a tree attaining the maximum and write $x=a\fu b$ with the longer branch on the right, so $h(x)=1+h(b)$. We have
\[
                 x+1=(a\fu x)\fu\bigl(x\fu(b+1)\bigr).
\]
Indeed $x-a,x-b\in(0,1)$, and the right input at the outer fusion exceeds the left by $(b+1-a)/2\in(0,1)$. Thus the right branch gives $h(x+1)\ge h(b+1)+2$. Induction on height proves the lemma.
\end{proof}

\head{Digit facts used below.}
A finite set of positive positions $E$ represents the deficit
$v(E)=\sum_{d\in E} b_d$. Starting at $N$, the digit test accepts $E$
exactly when $N+1-v(E)$ is fusible. Read in increasing order, starting
with shift $p=0$. At a positive limit state $a$, digit $j$ takes the
state to $a-b_{j-p}$, leaving $p$ unchanged. At a positive isolated
state, move to its immediate predecessor and increase $p$ by $1$.
At $0$ only one further digit is allowed. The empty word is accepted.
For consecutive positions
$i+1,\ldots,i+d$ the tested point is
\begin{equation}\label{ones}
 N+1-(b_i-b_{i+d})=u_{N,i}+b_{i+d}.
\end{equation}
Write $P(x,i,L)$ if the digit test starting at $x$ with initial
shift $0$ accepts every such string with $d\ge0$ and $i+d\le L+1$.

We use the nesting lemma for states on mesh $i$. At fixed $i$, $P$
passes from a smaller fusible state to a larger one on this mesh.
At an integer $N$, $P(N,i,L)$ implies $L\le h(u_{N,i})$. Indeed if
$L>h(u_{N,i})$, choose $i+d=h(u_{N,i})+2$ in \eqref{ones}. This
would give a point strictly inside the outgoing gap.

A limit means a point approached by smaller fusible numbers. If $x$ is a
limit on mesh $i$, reading position $i+1$ moves to $x-b_{i+1}$ with
unchanged shift. That state is fusible by rounding. Thus for any fusible
$y<x$ on mesh $i+1$,
\begin{equation}\label{one}
                  P(y,i+1,L)\ \Longrightarrow\ P(x,i,L).
\end{equation}
Indeed $y\le x-b_{i+1}$, and nesting applies to the suffix. This includes
a one-digit word, whose suffix is empty.

\subsection{Ordinal conventions}
We work below $\eps$ in Cantor normal form, with positive integer parameters. Let $[\alpha]_t$ denote the predecessor at a successor. At a limit remove one last summand $\omega^\beta$ and replace it by $\omega^\gamma t$ if $\beta=\gamma+1$, or by $\omega^{[\beta]_t}$ if $\beta$ is a limit. Let $N(\alpha)$ be the largest coefficient anywhere in the hereditary normal form, with $N(0)=0$. Write $T_\alpha(t)=t+1$ at successors and $T_\alpha(t)=t$ at limits. Then
\[
 H_0(t)=t,\qquad H_\alpha(t)=H_{[\alpha]_t}(T_\alpha(t))\quad(\alpha>0).
\]
For instance $[\omega^2+\omega]_3=\omega^2+3$, so $H_{\omega^2+\omega}(3)=H_{\omega^2}(6)$. The choice of $3$ at the limit creates three successor steps, each increasing the numerical argument by $1$.

We use $F_\alpha(t)=H_{\omega^\alpha}(t)$ for $t>0$ and the comparison
\[
             N(\alpha)\le t\le u \ \Longrightarrow\ H_\alpha(t)\le H_\alpha(u).
\]
Here $F_0(t)=t+1$, $F_{\alpha+1}(t)$ is the result of applying $F_\alpha$
exactly $t$ times to $t$, and $F_\lambda(t)=F_{[\lambda]_t}(t)$ for a
limit $\lambda$. The identity with $H$ and the comparison are proved
in the hierarchy development, independently of the lower bound. For the comparison, at a limit the shorter first target has norm at most $t$. If $u>t$, the descent from the longer first target must visit the shorter one by the visiting lemma of Section~\ref{sec:hardy}. Apply induction there. The successor case uses the common predecessor. The norm estimate $N([\alpha]_t)\le t$ when $N(\alpha)\le t$ follows directly from the replacement rule.

\subsection{Certificates for descent}
Call $(x,k)$ a site if $x\in\F$ lies on mesh $k$ and $k\le h(x)$. The relation $\R(x,k,\alpha)$ is generated by the following rules. Each conclusion requires a site and a normal ordinal. A subscript on $b$ is a binary position.
\begin{enumerate}
\item The label $0$ is always available.
\item A label $\alpha$ may be carried unchanged from $(x-b_j,q)$ if $k\le j\le k+1$, $j>0$ and $q\le j$. We call this a skip.
\item For a successor $\alpha$, require $\R(x-b_k,q,\alpha-1)$ for some $q\le k$.
\item For a limit $\alpha$, for every $n\ge1$ require
\[
          \R(x-b_{k+n},k+n,[\alpha]_{f(n)}),
            \qquad n\le f(n)\le k+n .
\]
The function $f$ may depend on the certificate.
\end{enumerate}

\head{A first example.}
The points $1-b_j$ carry the labels $j$ at precision $j$, by the
successor rule starting at $0$. The limit rule with $f(n)=n$ then
assigns $\omega$ to $1$ at precision $0$. We next recall how to
repeat this construction one unit higher. The construction only
supplies the labels. The quantitative estimate comes afterwards.

\subsection{Raising the label to a power of omega}
A copy with parameters $(x,r,s,X)$ consists of a site $(X,r+s)$ and the implication
\[
       0\le d\le b_r,\quad x+1-d\in\F
                    \ \Longrightarrow\ X-2^{-s}d\in\F .
\]
A base of label $\gamma$ at $(X,K)$ means $\R(X-b_K,q,\gamma)$ for some $q\le K$. In what follows $K=r+s$, $x$ lies on mesh $k\le r$ and $x\in\F$.

\head{Two geometric observations.}
Every point $X-b_{K+n}$, $n\ge0$, is fusible. Indeed $x+1$ is a limit, by repeatedly fusing $x$ with values approaching $x+1$ starting at $x$ itself. Round down a sufficiently close point on mesh $r+n$ and apply the copy implication. For $n>0$ this gives a site at precision $K+n$ by oddness. A base at $K$ therefore gives a base of the same label at $K+n$ by successive skips, since $b_{i+1}+b_{i+1}=b_i$.

Next, suppose $k\le l\le i$, $i>r$, and $y=x-b_l$ is fusible. There is a copy
\begin{equation}\label{child}
             (y,l,i-l+s,X-b_{i+s}).
\end{equation}
The site was just established. For $0\le d\le b_l$ take $y+1-d=x+1-(b_l+d)\in\F$. Halve the deficit $i-l$ times by fusing with $x$. A deficit of $0$ stays $0$, and a deficit of $2$ gives $x$ after halving, so neither endpoint requires an illegal fusion. The new deficit is at most $2b_i\le b_r$. Applying the original copy gives precisely $X-b_{i+s}-2^{-(i-l+s)}d$.

\begin{lemma}\label{lift}
Suppose $\R(x,k,\alpha)$ and $(x,r,s,X)$ is a copy with $k\le r$. Let $\gamma$ be $0$ or have last exponent at least $\alpha$. If there is a base of label $\gamma$ at $(X,K)$, then
\[
                    \R(X,K,\gamma+\omega^\alpha).
\]
\end{lemma}
\begin{proof}
Induct on the certificate, allowing all copies and prefixes. Ordinal addition here concatenates normal forms, merging equal adjacent exponents. For $0<\nu\le\omega^\alpha$ the last term of $\gamma+\nu$ determines the step, so $[\gamma+\nu]_n=\gamma+[\nu]_n$. This also holds when a final coefficient drops to $0$.

If $\alpha=0$, apply the successor rule to the given base. For a skip from $(x-b_l,q)$, take $i=r+1$ in \eqref{child}. Its base point is $X-2b_{K+1}=X-b_K$. Apply induction there and use the precision-increasing skip.

Suppose $\alpha=\beta+1$. The premise is at $y=x-b_k$ with some precision $q\le k$. For each $n\ge1$ take $l=k$, $i=r+n$ in \eqref{child}. The copy has upper endpoint $X-b_{K+n}$ and lower endpoint $X-b_{K+n-1}$. Applying induction on these successive intervals gives
\[
       \R(X-b_{K+n},K+n,\gamma+\omega^\beta n).
\]
Indeed the first lower endpoint has the given base label, and at each later one we have the preceding conclusion. These are exactly the premises of the limit rule with $f(n)=n$.

Finally suppose $\alpha$ is a limit with choice function $f$. For $n\ge1$ take $l=i=r+n$ and $p=r+n-k$. The premise at $y=x-b_i$ has precision $i$ and label $[\alpha]_{f(p)}$. The lower endpoint in \eqref{child} has the original base label available by the first geometric observation. Induction gives
\[
       \R(X-b_{K+n},K+n,\gamma+\omega^{[\alpha]_{f(p)}}).
\]
Since $n\le p\le f(p)\le r+n\le K+n$, these are valid limit premises.
\end{proof}

\head{The integer case.}
For each $n\ge0$, $\R(1-b_n,n,n)$ follows by the successor rule, starting at $0$. The limit rule gives $\R(1,0,\omega)$. Given $\R(x,0,\alpha)$, take the identity copy $(x,0,0,x+1)$ and base $0$ at $x$. Lemma~\ref{lift} gives $\R(x+1,0,\omega^\alpha)$. Thus $\R(m+1,0,\tau_{m+1})$ for every $m\ge0$.

\head{Limit points below a translate.}
If $x>0$ is fusible on mesh $d$, then $x+1-b_d$ is a limit.
For limit $x$, rounding gives $x-b_d\in\F$, and adding $1$ to
any fusible number gives a limit. Otherwise let $y$ be the immediate
predecessor of $x$. Then $x=y+g(y)$ and $g(y)$ is the weight of the final nonzero digit in the terminating binary expansion of $x$, by the isolated-point formula. Thus $b_d\le g(y)$,
and $x+1-b_d$ is the included left endpoint of a prescribed interval
over $y$. Such endpoints are limits by Lemma~\ref{lem:block}(a)
(\decl{lean/Pilot/Precision.lean}{22}{Pilot.Digit.Cell.left\_limit}).

\subsection{Passing through adjacent intervals}
For fusible states $x,y$ write
\[
 (x,i)\longrightarrow(y,j)
 \quad\text{if for every $L$,}\quad P(y,j,L)\Longrightarrow P(x,i,L).
\]
The arrow records the order in which we reduce the problem. These
implications compose. Nesting allows us to move down on the same mesh
without changing $i$. From a limit we can increase $i$ by $1$, as in
\eqref{one}. Such a move uses the order of the states. It need not be
the actual transition of the digit test.

Fix a copy $(x,r,s,X)$, set $K=r+s$ and write $X_d=X-b_{K+d}$
for $d\ge0$. Suppose $(x,k)$ is a site with $k\le r$. The top $X$
is a limit since $x+1$ is a limit. If $x>0$, then every $X_d$ with
$d>0$ is a limit too. Indeed $x+1-b_{r+d}$ is a limit by the preceding
paragraph. In both cases the source deficit is strictly below $b_r$,
so sufficiently close approximants from below stay in the copy.
We make no such assertion at $X_0$.

If $x>0$ and $i\ge K+2m$, nesting takes us to $X_{2m}$ at precision
$i$. Applying \eqref{one} at $X_{2m},\ldots,X_{m+1}$ gives
\begin{equation}\label{enter}
                   (X,i)\longrightarrow(X_m,i+m).
\end{equation}
For example, with $m=2$, the two steps are from $X_4$ to $X_3$ and
then to $X_2$. All these points already lie on mesh $i$. Starting
instead at $X_2$ by nesting and going down to $X_0$ gives
$(X,i)\longrightarrow(X_0,i+2)$ whenever $i\ge K+2$.

\begin{lemma}\label{amp}
Suppose $\R(x,k,\alpha)$, $k\le r$ and $(x,r,s,X)$ is a copy.
For any $\beta<\alpha$ and $t\ge1$ with $\norm{\beta}\le t$, if
$i\ge K+2t+2$, there is a $j$ such that
\[
        (X,i)\longrightarrow(X_0,j),\qquad
        j-i\ge 2\bigl(F_\beta(t)-t\bigr).
\]
\end{lemma}
\begin{proof}
Induct on the certificate, varying all other data. The label $0$
leaves no target. In every other case the certificate gives a
nonnegative point strictly below $x$, so $x>0$.

For a skip from $x-b_l$, enter $X_1$ by \eqref{enter}. Use
\eqref{child} with $i$ there replaced by $r+1$. Its mesh index is
$K+1$, its lower endpoint is $X_0$, and the available precision has
risen to $i+1$. Thus induction applies with the same target.

Suppose $\alpha=\delta+1$. When $\beta=0$ we need just two steps,
already supplied above. Otherwise put $\eta=[\beta]_t$. Then
$\eta<\beta\le\delta$ and $\norm{\eta}\le t$. Choose $m=t$ for
successor $\beta$ and $m=1$ for limit $\beta$. In either case
\[
                        F_\beta(t)=F_\eta^{\,m}(t),
\]
where the superscript means iteration. Use \eqref{enter}, then pass
through the $m$ intervals
\[
                    [X_{d-1},X_d],\quad d=m,m-1,\ldots,1.
\]
Each is the copy in \eqref{child} with $l=k$ and index $r+d$, so
its source $x-b_k$ has the required label $\delta$.

Start with $u=t$. At the upper endpoint of interval $d$ we have
precision $v\ge K+d+2u+2$. For the first interval this follows from
$v=i+m$. Apply induction with target $\eta$ at argument $u$. It
increases precision by at least $2(F_\eta(u)-u)$. Replace $u$ by
$F_\eta(u)$, which is at least $u$, so the norm still fits. The next
mesh index decreases by $1$, and the same inequality holds for the
updated argument. Summing the gains proves the claim.

Finally let $\alpha$ be a limit. Choose $m=t+1$ and $p=r+m-k$.
Then $f(p)\ge p\ge t+1>\norm{\beta}$, so
\[
                         \beta<[\alpha]_{f(p)}.
\]
Here we used the strict form of the visiting lemma for a single
limit step. The strict norm inequality matters. Enter $X_m$ by
\eqref{enter}, which is possible even when $i=K+2t+2$. Take
$l=r+m$ and index $r+m$ in \eqref{child}. The premise at $x-b_l$
has the displayed larger label, and the available precision $i+m$
meets the hypothesis for this copy. Induction ends at $X_{m-1}$.
Nesting takes us the rest of the way to $X_0$ at the same precision.
\end{proof}

\head{Application at an integer.}
For $N\ge2$ take the identity copy with $x=N-1$, $X=N$, $K=0$.
Its source has label $\alpha=\tau_{N-1}$, a limit. Choose
$\beta=[\alpha]_t$. Then $\beta<\alpha$, $\norm{\beta}\le t$ and
$F_\beta(t)=F_\alpha(t)$. If $i\ge2t+2$, Lemma~\ref{amp} gives
$j\ge2F_\alpha(t)+2$. With $L=F_\alpha(t)$ the terminal condition
$P(X_0,j,L)$ is vacuous. Hence $P(N,i,L)$ holds and the run criterion gives
\begin{equation}\label{half}
                 F_{\tau_{N-1}}(t)\le h(u_{N,i}).
\end{equation}

\subsection{The exact diagonal threshold}
Set $N=n-1$ and $t=n-2$. By Lemma~\ref{double} and $h(n-3)\ge n-3$
we have $h(n-1)+1\ge2t+2$. The elementary estimate $h(k)\ge k$ for
integers follows by induction from the same lemma. Taking
$i=h(n-1)+1$ in \eqref{half} and using \eqref{wall} gives
\[
                     F_{\eps}(n-2)\le h(n)-1.
\]
In particular the comparison already holds before converting height
to reciprocal gap.

For $n\ge4$ the Hardy upper bound of Section~\ref{sec:hardy},
followed by the Hardy comparison above with $3\le n-1$, gives
\[
           2^{h(n)+1}\le F_{\tau_{n-1}}(3)\le F_{\eps}(n-1).
\]
Section~\ref{sec:hardy} states the diagonal comparison for $n\ge8$. The same proof works here since $\norm{\tau_n}=1$. The first inequality is strict for an arithmetic reason.

\begin{lemma}
For every nonzero $\alpha$ and every positive integer $t$,
$t$ divides $F_\alpha(t)$.
\end{lemma}
\begin{proof}
Induct on $\alpha$. At $1$ the result is $F_1(t)=2t$. At a successor
of a nonzero ordinal, each value in the iteration divides its
successor by induction. At a limit $[\alpha]_t>0$ by the strict
visiting property applied to $0$, so induction applies there too.
\end{proof}

Thus $F_{\tau_{n-1}}(3)$ is divisible by $3$, whereas $2^{h(n)+1}$
is not. This proves the first chain in Theorem~\ref{main}.

\head{Why the cut is exact.}
The diagonal is nondecreasing on positive integers. Indeed
$F_{\eps}(j)=H_{\tau_{j+1}}(j)$, and descent from $\tau_{j+2}$ at
$j+1$ visits $\tau_{j+1}$ since its norm is $1<j+1$. The argument
there is at least $j+1$. Apply the comparison for Hardy functions above. It follows
for all $j\ge1$ that
\[
\begin{aligned}
 F_{\eps}(j)<1/g(n)&\quad\Longleftrightarrow\quad j\le n-2,\\
 1/g(n)<F_{\eps}(j)&\quad\Longleftrightarrow\quad j\ge n-1.
\end{aligned}
\]
These two ranges cover every positive integer. In particular equality
never occurs. We have used no general monotonicity in the ordinal
index at a fixed numerical argument.

\subsection{A constant shift on each grid}
To improve $2t+2$ in \eqref{half} to $t+2$, we first prove a simpler
estimate that works even when the initial precision equals the mesh
index. Recall that $\norm{\alpha}$ is the largest hereditary coefficient.

\begin{lemma}\label{linear}
For $\R(x,k,\alpha)$ and a copy as in Lemma~\ref{amp}, if $i\ge K$
there is a $j$ with $(X,i)\longrightarrow(X_0,j)$ and
$j\ge i+\norm{\alpha}$.
\end{lemma}
\begin{proof}
Every descent satisfies $\norm{\alpha}\le1+\norm{[\alpha]_v}$ for
$v>0$. Indeed the last coefficient drops by at most $1$. When its
last copy is replaced, its exponent either disappears at $0$ or
undergoes one descent, for which the same assertion holds by induction.

Induct on the certificate. For $0$ use nesting. In all other cases
go directly from $X$ to $X_1$ at precision $i+1$ by \eqref{one}.
This uses only that the top is a limit. For a skip take its given
$l$, for a successor take $l=k$, and for a limit take $l=k+1$ using
the premise at $1$. In all cases \eqref{child} with index $r+1$ ends
at $X_0$. The mesh index has risen by $1$ and the label has lost at
most one unit of norm. Induction finishes the proof.
\end{proof}

Fix $N\ge2$ and put $\alpha=\tau_{N-1}$ and $Y_d=N-b_d$.
For $d>0$ the point $N-1-b_d$ has label $[\alpha]_d$ at precision
$d$. For $N=2$ this is the finite label $d$ at $1-b_d$.
For the next integer apply Lemma~\ref{lift} at that point with the
identity copy of index $d$ and base $0$. The lower endpoint
$N-b_{d-1}$ is fusible on mesh $d-1$, and admits the label $0$ at
that precision since $h(N-b_{d-1})\ge d-1$. Exponentiation gives
the required fundamental-sequence label for the next tower. Also
$\norm{[\alpha]_d}=d$, by induction starting with $[\omega]_d=d$.

Suppose $i\ge t+2$ with $t\ge1$. From $N$ move to $Y_{t+3}$ at
precision $i+1$ by \eqref{one}. Apply Lemma~\ref{linear} on the
two intervals ending first at $Y_{t+2}$ and then at $Y_{t+1}$.
For the interval $[Y_{d-1},Y_d]$ use the identity copy of index $d$
with source $N-1-b_d$. The precision is now at least
\[
              i+1+(t+3)+(t+2)\ge (t+1)+2t+2.
\]
At $Y_{t+1}$ apply Lemma~\ref{amp} with target $[\alpha]_t$, strictly
below $[\alpha]_{t+1}$ by the norm criterion. The final precision
exceeds $F_\alpha(t)+1$, as before. This proves the lower grid bound
by taking $t=i-2$.

\head{Grid upper bound.}
Take $N\ge3$ and $i\ge3$.
The accepted word \eqref{ones}
with $i+d=h(u_{N,i})+1$ gives $d-1$ transitions from $N$.
The next longer word fails. The first transition is to $N-b_{i+1}$.
Its ordinal code is $\omega^\beta(i+2)$ where $\beta$ is the code of
$N-1-b_{i+1}$. We have $\omega<\beta<\tau_{N-1}$ and
$N(\beta)\le i+2$. The reserve operation in the upper bound therefore
adds only a final $\omega^2$, giving norm at most $i+2$ and code
strictly below $\tau_N$. Starting the Hardy comparison at $i+3$
is sufficient. The remaining argument is the chain estimate of
Section~\ref{sec:hardy}, starting at position $i+1$.

Since $H_{\tau_N}(i+3)=F_{\tau_{N-1}}(i+3)$, this proves the
upper grid comparison of Theorem~\ref{main}. For the details of the
ordinal code, reserve and chain estimate see Sections~\ref{sec:largest}--\ref{sec:hardy}.

\section{A single ordinal successor and the small cases}\label{sec:single}
We sharpen Theorem~\ref{th:adjintro} to include the small cases. Put $Q(x)=1/g(x)=2^{h(x)+1}$. We now hold the numerical
argument fixed at $2$ and vary the ordinal index.
\begin{theorem}\label{adjacent}
Let $n\ge4$ be an integer, $A=\tau_{n-2}$ and $k=h(n-1)$. Then
\[
\boxed{\displaystyle F_A(k-1)<h(n)<Q(n)<F_{A+1}(2).}
\]
In particular $F_A(2)<Q(n)<F_{A+1}(2)$. At $n=3$ we have instead
\[
 F_{\omega+1}(2)<h(3)<Q(3)<F_{\omega+2}(2).
\]
For every $n\ge3$, the least positive $t$ with
$F_{\tau_{n-1}}(t)>Q(n)$ is $2$. At $n=2$ it is $3$.
\end{theorem}

The central observation is a comparison between consecutive integers.
For $n\ge3$ it gives $Q(n)<F_{\tau_{n-2}}(Q(n-1))$. For $n\ge4$ apply the bound
at argument $2$ to $n-1$ and the result follows from two iterations
of the same function. The earlier diagonal inequalities now hold from
$n=3$ onward, since $n-1\ge2$ and $n-2\le h(n-1)-1$ in this range.
For the second comparison use $h(m)\ge2m$ by induction for integers
$m\ge0$.

\head{A qualification.}
Consecutive indices alone do not imply a cut in the ordinal order.
Even finite indices can give arbitrarily large values at $2$.
The last subsection gives the precise comparison for indices
with bounded coefficients.
\subsection{Growth under a change of input}
Hardy descent from $(\alpha,t)$ replaces $\alpha$ by $[\alpha]_t$,
increasing $t$ by $1$ at successors only. At $0$ the final argument is
$H_\alpha(t)$. We recall the identities
\[
 F_\alpha(t)=H_{\omega^\alpha}(t),\qquad
 H_{\omega^\beta c}(t)=F_\beta^{\,c}(t).
\]
They follow by exhausting the last copy before the earlier ones.
The visiting lemma of Section~\ref{sec:hardy} says that
$\rho<\alpha$ with $\norm{\rho}<t$ must be visited. At a limit,
$[\alpha]_t>\rho$ under these hypotheses. We also use monotonicity
in the numerical argument, proved in the monotonicity subsection below.

\begin{lemma}\label{growth}
Let $A=\tau_j$ with $j\ge1$ and $G=F_A$. Then
$G(2)\ge8$, and $G(t+1)\ge2G(t)$ for $t\ge2$.
\end{lemma}
\begin{proof}
We have $F_\omega(2)=F_2(2)=8$, since $F_1(x)=2x$ and $F_2(x)=x2^x$.
For larger towers visit $\omega^\omega$ of norm $1$. More generally
$F_\beta(x)\ge2x$ for nonzero $\beta$ and $x\ge2$, by equality at
$\beta=1$ and visitation of $\omega$ otherwise.

Put $b=[A]_t$. Then $0<b<A$ and $\norm b\le t$. The descent from
$(\omega^A,t+1)$ visits $\omega^b\cdot2$ since its norm is at most
$t$. Thus
\[
 G(t+1)\ge F_b(F_b(t))\ge2F_b(t)=2G(t).
\]
In fact the same argument works for any nonzero limit $A$ with
$\norm A\le t$.
\end{proof}

\subsection{Passing from one integer to the next}
Write $N=n-1\ge2$, $A=\tau_{N-1}$, $G=F_A$, $k=h(N)$, and
$u_i=N+1-2^{-i}$. The exact height identity and the grid lower
bound just proved are
\[
 h(N+1)=1+h(u_{k+1}),\qquad G(t)\le h(u_i)\quad(i\ge t+2,\ t\ge1).
\]
The lower estimate holds already for $N=2$, as the construction
of $Y_d$ in Section~\ref{sec:diag} shows.
Since $h(x+1)\ge2(h(x)+1)$, we have $k\ge6$ and hence
\begin{equation}\label{lower}
                    G(k-1)<h(N+1).
\end{equation}

\head{A uniform grid upper bound.}
We need a slightly less precise estimate that includes $N=2$,
\begin{equation}\label{upper}
                      2^{h(u_i)+1}\le G(i+5)\qquad(i\ge0).
\end{equation}
Here are the changes to the proof in Section~\ref{sec:hardy}.
The longest accepted run of consecutive positions beginning at $i+1$
ends at $h(u_i)+1$. Indeed a word of length $d$ represents the point
$u_i+2^{-i-d}$, and the next word would enter the open gap. The run
therefore makes $h(u_i)-i$ transitions. The first state after $N$
has code $r_1<\tau_N$ with $\norm{r_1}\le i+2$. The remaining codes
strictly decrease, with $\norm{r_j}\le i+j+1$.

Use $D(r)=\omega^2(r+1)$. The first target $D(r_1)$ is at most
$\omega^2\tau_N=\tau_N$, since $N\ge2$. Its norm is at most $i+4$.
Indeed left multiplication adds $2$ on the left of each finite exponent
and fixes each infinite exponent. A finite final coefficient increases
by at most $1$. Thus the first target is either the initial ordinal or
is visited from input $i+5$. This argument also works for finite leading
exponents, which is why it covers $N=2$.

At target $j$ an argument $v\ge i+j+2$ increases to $v2^v$ on exhausting
the final $\omega^2$. The next target is at most the remaining ordinal
and has norm at most $i+j+4<v2^v$. Thus the comparison continues. At
the last transition it yields at least $2^{h(u_i)+1}$, proving
\eqref{upper} since $H_{\tau_N}=G$.

\subsection{Two iterations suffice}
Applying \eqref{upper} with $i=0$ and $i=k+1$ gives
\[
 Q(N)\le G(5),\qquad Q(N+1)\le 2G(k+6).
\]
By Lemma~\ref{growth} and $k+8\le2^{k+1}=Q(N)$ we obtain
\begin{equation}\label{carry}
          Q(N+1)\le G(k+7)<G(Q(N))\le G(G(8)).
\end{equation}

\begin{lemma}
For $A=\tau_{N-1}$ and $N\ge2$,
\[
                   G(G(8))\le F_{A+2}(2)\le F_{\tau_N}(2).
\]
\end{lemma}
\begin{proof}
Put $v=F_{A+1}(2)=G(G(2))\ge8$. Then $F_{A+2}(2)=G^v(v)$,
which dominates $G(G(8))$ by monotonicity and $G(x)\ge x$.

For $N=2$ the successive limit steps of the fast hierarchy at $2$ are
\[
              \omega^\omega,\quad \omega^2,\quad \omega\cdot2,
              \quad\omega+2 .
\]
For $N\ge3$ we have $A>\omega$. The target $\omega^{A+\omega}$
is strictly below $\omega^{\tau_N}$ and has norm $1$. Hence
$F_{\tau_N}(2)\ge F_{A+\omega}(2)=F_{A+2}(2)$ by visitation and one
limit step. Directly visiting $\omega^{A+2}$ would fail the strict
norm test.
\end{proof}

It follows that $Q(n)<F_{\tau_{n-1}}(2)$ for all $n\ge3$. Every
$F_\beta(1)$ equals $2$ by induction, so this input is optimal. For
$N\ge3$ we can now apply the same inequality at $N$ to get $Q(N)<G(2)$.
Substitution into \eqref{carry} gives
\[
                  Q(N+1)<G(G(2))=F_{A+1}(2).
\]
Together with \eqref{lower} this proves the main estimate.

\head{Small integers.}
The digit test in the second unit accepts a nonempty deficit precisely
when the number of set bits after the leading position $d$ is at most
$d+1$. For $u_i=2-2^{-i}$ a run starting at $i+1$ thus has maximum
length $i+3$. Hence $h(u_i)=2i+2$, so $h(1)=2$ and $h(2)=1+h(2-2^{-3})=9$.
Thus $F_\omega(2)=8<Q(2)=1024<F_\omega(3)=F_2^3(3)$. At $N=2$,
\eqref{lower} gives $F_\omega(8)=F_{\omega+1}(2)<h(3)$, proving
that the previous upper index really must change at $3$.

This completes Theorem~\ref{th:g}. Indeed for $n\ge3$ we have
$n-2\le h(n-1)-1$, so \eqref{lower} bounds $F_{\eps}(n-2)$
strictly below $h(n)$. The upper bound at input $2$ is at most
$F_{\eps}(n-1)$. The monotonicity argument of Section~\ref{sec:diag}
now gives the exact diagonal cut also at $3$.

\begin{corollary}[Intermediate lower estimates]
For $m\ge0$ and $i\ge2t\ge2$ we have
$F_{\tau_m}(t)\le h(u_{m+2,i})$.
Consequently $F_{\tau_m}(t)<h(m+3)$ when $2t\le h(m+2)+1$,
and $F_{\tau_m}(t)\le h(m+4)$ for $1\le t\le h(m+2)+2$.
\end{corollary}
\begin{proof}
For $t\ge2$, apply the grid lower estimate at $N=m+2$
and use $i\ge t+2$. At $t=1$ the left side is $2$.
For the first consequence use \eqref{wall}. For the second, $t=1$ is immediate. For $t\ge2$, $h(m+3)+1\ge 2h(m+2)+3\ge t+2$,
so the grid lower estimate gives the result directly at $N=m+3$
with the larger index $\tau_{m+2}$. Lemma~\ref{lem:visit}
applies to $\omega^{\tau_m}$ since its norm is $1$.
\end{proof}
\subsection{Comparing inputs below the coefficient norm}
For use with arbitrary indices we give a proof of strict monotonicity
in the numerical argument. In the earlier visiting argument the entire
target had to have small coefficients. Here equal initial terms of the
two normal forms can have arbitrarily large coefficients.

Write $b\prec_s a$ for the following recursive comparison. $0$ precedes
every positive ordinal, and nothing precedes $0$. For positive ordinals
$b=\omega^\beta c+w$ and $a=\omega^\alpha d+v$, with their leading
terms separated, require one of the following.
\begin{enumerate}
\item $\beta\prec_s\alpha$, $c\le s$ and $\norm w\le s$.
\item $\beta=\alpha$, $c<d$ and $\norm w\le s$.
\item $\beta=\alpha$, $c=d$ and $w\prec_s v$.
\end{enumerate}
This implies $b<a$, and follows from $b<a$ when $\norm b\le s$.

\begin{lemma}
If $b\prec_s a$ and $s<t$, then $b\prec_s[a]_t$ unless $a$ is a
successor with $b=[a]_t$.
\end{lemma}
\begin{proof}
Induct on the normal form of $a$. A nonempty tail leaves the leading
term intact, so only case 3 needs induction, on that tail. Otherwise
remove a last copy of $\omega^\alpha$. When $\alpha=0$ the step is an
ordinary predecessor. For $\alpha>0$ the replacement is a single term
with exponent $[\alpha]_t$. A smaller leading exponent $\beta$
satisfying case 1 stays smaller in the recursive comparison by induction,
or equals $[\alpha]_t$ when $\alpha$ is a successor. In that event the
new coefficient $t$ exceeds $c$. If copies of $\omega^\alpha$ remain,
the only new comparison needed is when $c=d-1$ and the leading exponents
agree. Then compare $w$ to the replacement by the same argument, since
$\norm w\le s$ and $w<\omega^\alpha$.
\end{proof}

Consequently Hardy descent from $(a,t)$ visits $b$. For a limit $a$
and $0<t<j$, $[a]_t\prec_t[a]_j$ by induction on the final exponent.
A successor exponent gives coefficients $t<j$, and a limit exponent
uses case 1 with coefficient $1$. Common prefixes use case 3.
It follows by induction on $a$ that $H_a(t)<H_a(j)$. At a successor
apply induction to the common predecessor. At a limit descend first
from $[a]_j$ to $[a]_t$ with argument at least $j$, then apply induction
at $[a]_t$. The base case is $H_0(t)=t$.

\subsection{Which indices lie above the gap?}
For $n\ge4$ keep $A=\tau_{n-2}$ and $k=h(n-1)$.
Take any $\alpha<\eps$ and integer $t$ satisfying
\[
                \norm{\alpha}<k-1,\qquad 2\le t\le k-1.
\]
Then the following two equivalences hold.
\[
\begin{aligned}
 F_\alpha(t)<h(n)&\quad\Longleftrightarrow\quad \alpha\le A,\\
 Q(n)<F_\alpha(t)&\quad\Longleftrightarrow\quad A<\alpha .
\end{aligned}
\]

Indeed, for $\alpha<A$, the descent evaluating $F_A(k-1)$ visits
$\omega^\alpha$ since its norm is less than $k-1$. Monotonicity then
gives $F_\alpha(t)\le F_A(k-1)$, which also holds for $\alpha=A$.
For $\alpha>A$, the target $\omega^{A+1}$ has norm $1$. It is either
$\omega^\alpha$ itself or is visited from argument $t$. Hence
$F_\alpha(t)\ge F_{A+1}(2)>Q(n)$. The latter argument needs only
$t\ge2$, with no upper bound on $t$ or on the coefficients of $\alpha$.

\head{Why restrict coefficients?}
At input $2$, $F_m(2)\ge m+3$ for each finite $m$. Indeed
$F_{m+1}(2)=F_m(F_m(2))>F_m(2)$ by strict monotonicity. Taking
$m=Q(n)$ therefore gives a finite index below $A$ for which
$F_m(2)>Q(n)$. The bounded comparison cannot be promoted to an
unrestricted equivalence.

\section{Extremal gaps and the first full grid}\label{sec:grid}
We first restrict the possible left endpoints of gaps to a finite
grid. We then turn to the threshold question of~\cite{grid}, where
the grid continues indefinitely to the right.

\begin{theorem}
Fix $N,i\ge0$. Among fusible points on mesh $i$ below $N+1$,
the unique smallest outgoing gap occurs at $u_{N,i}$. For $i>0$
the next smallest gap is attained at $u_{N,i-1}$.
If $N\ge1$ and the upper endpoint is included, the unique minimizer is
\[
\begin{cases}
 N+1 & \text{if } b_i\ge g(N),\\
 u_{N,i}&\text{if } b_i<g(N).
\end{cases}
\]
All gaps here are measured in the full fusible set.
\end{theorem}
\begin{proof}
First let $N\le x<u_{N,i}$ be on mesh $i\ge1$ and write $h=h(x)$.
We prove $h\le h(u_{N,i-1})$. This holds if $h<i$, so assume $h\ge i$.
The successor of $x$ has deficit in the unit ending at $N+1$ equal to
\[
        (u_{N,i}-x)+(b_i-b_{h+1}).
\]
The first part is positive and on mesh $i$. The second has $1$s in all
positions $i+1,\ldots,h+1$. Erase all but one of the first part's
digits and place that digit at $i$. The nesting lemma permits the
change, since in order each retained position can only increase.
The resulting word represents $u_{N,i-1}+b_{h+1}$, proving the claim.

For the earlier units, $u_{N+1,i}=u_{N,i}+1$ strictly increases height
by Lemma~\ref{double}. Thus each unit has a strict maximum at its last
grid point, and these maxima strictly increase. To locate the second
value, we also have $h(u_{N,i+1})<h(u_{N+1,i})$. Indeed, set
$d=b_{i+1}$. Fuse $u_{N,i+1}$ with $N+2-3d$. The latter is the
first input itself if $i=0$, and otherwise is
$u_{N,i}\fu u_{N+1,i-1}$. Both differences are $|1-2d|<1$.
Thus the preceding unit cannot beat the coarser maximum.

For $N>0$, put $u=u_{N,i}$ and $\delta=g(u)$. We have
$2\delta<b_i$ since $h(u)\ge h(N)+i>i$. The inputs $N-\delta$
and $u+\delta$ are fusible and differ by $1-b_i+2\delta\in(0,1)$.
Their fusion is $u_{N,i+1}$. The second input has height $h(u)+1$
by the gap-halving law, so heights increase by at least $2$.
Equation \eqref{wall} now gives the switch, including equality.
\end{proof}

\head{Example.}
At $N=1$ we have $g(1)=1/8$. On the closed interval $[0,2]$ the
minimum stays at $2$ through mesh $3$ and moves to $31/16$ at
mesh $4$. The qualification $N>0$ matters. On $[0,1]$ at mesh $2$
there is a tie between $3/4$ and $1$.

\head{Strict successors.}
The fractional length of a dyadic is the exponent of its reduced
denominator, with integers having length $0$. For a fusible query $x$
the answer has length exactly $h(x)+1$ since $x$ is on mesh $h(x)$
and its successor adds a single finer bit. If a query on mesh $i$
is absent, its strict successor equals its weak successor and hence
is on mesh $i$ by rounding. It follows that among all nonnegative
queries on mesh $i$ below $N+1$, exactly one still requires another
digit after $h(u_{N,i})$ positions in the strict scan. This is
$u_{N,i}$, and it stops at the next position. This concerns the
number of positions read, without a claim about total running time.
\subsection{The first missing point}
We restate Theorem~\ref{th:gridintro} in a form that gives a test
for the threshold.
\begin{theorem}\label{start}
Put $G_k=2^{-k}\mathbb Z$ for $k\ge0$. There is a least nonnegative
integer $R(k)$ such that every point of $G_k$ at or above $R(k)$
belongs to $\F$. For every integer $n\ge0$,
\[
\boxed{R(k)\le n\quad\Longleftrightarrow\quad n+2^{-k}\in\F
\quad\Longleftrightarrow\quad k\le h(n)+1,}
\]
where $h(n)$ is the maximum height of a legal fusion tree for $n$.
At the first failing precision $k=h(n)+2$, the entire grid above $n$
has precisely one missing point, $n+2^{-k}$.
\end{theorem}

In particular $R(0)=0$ and $R(k)\le\lfloor\log_2 k\rfloor$ for
$k\ge1$. Here $R$ denotes a grid threshold, distinct from the
ordinal code of Section~\ref{sec:largest}.
We recall the facts about fusible numbers used in the argument.
The height theorem gives the first successor of $n$ as
$n+2^{-h(n)-1}$. The digit description gives the following consequence.
Write $n+1-x$ as a terminating sum of distinct negative powers of $2$,
where $n<x\le n+1$. If the sum has at most $h(n)+1$ terms, then
$x$ is fusible. Indeed, the deficit of the successor of $n$ has $1$s
in the first $h(n)+1$ positions, and the digit comparison theorem
allows one to delete final positions and move the retained positions
to the right. Recall also Lemma~\ref{double}.
\begin{proof}[Proof of Theorem~\ref{start}]
If $k>h(n)+1$, the first step of the grid falls strictly inside the
first gap. Conversely, for $k\le h(n)+1$ each point of $G_k$ in
$(n,n+1]$ has a deficit with at most $k$ $1$s. Heights increase at
successive integers, so the same argument covers every later unit.
The left endpoint $n$ is fusible by self-fusion. Since
$h(n)+2\ge 2^{n+1}$ by induction, the desired threshold exists and
satisfies the logarithmic bound.

For $k=h(n)+2$ the only possible failure in the first unit has
a deficit containing all $k$ $1$s. This is precisely the excluded first
step. Every later unit is full, so $R(k)=n+1$.
\end{proof}

\head{Sharpness of the translation rule.}
Even under the promise that the original input is fusible, no smaller
integer works for all fractional parts on $G_k$. Given $a<R(k)$,
take $r=2^{-k}$ and start at $R(k)+r$. Moving to $a+r$ fails.
Here $k>0$ since $R(0)=0$. For example, $h(0)=0$, $h(1)=2$ and
$h(2)=9$ give
\[
\begin{array}{c|rrrr}
k &0,1&2,3&4,\dots,10&11\\\hline
R(k)&0&1&2&3
\end{array}
\]
At precision $11$, $2+1/2048$ is the sole missing point above $2$.
\subsection{The size of the threshold}
Put $D(j)=F_{\eps}(j)$.
\begin{theorem}\label{inverse}
For $j\ge2$ and $D(j)\le k<D(j+1)$,
\[
 R(k)\in\{j+2,j+3\},\qquad
 R(D(j))=j+2,\qquad R(D(j+1)-1)=j+3.
\]
\end{theorem}
\begin{proof}
Use the two independently established estimates for $m\ge3$,
\[
 D(m-2)<h(m),\qquad
 2^{h(m)+1}<F_{\tau_{m-1}}(2)\le D(m-1).
\]
The last comparison uses monotonicity in the numerical argument at a
fixed index. Applying these bounds at $j+1$,
$j+2$ and $j+3$ yields
\[
 h(j+1)+1<D(j)<h(j+2)+1<D(j+1)-1<h(j+3)+1.
\]
The strict margin before $D(j+1)-1$ follows from
$h(j+2)+1<2^{h(j+2)+1}<D(j+1)$. Apply Theorem~\ref{start}.
\end{proof}

\head{Computation.}
The executable algorithm does not evaluate an ordinal hierarchy or
construct a tallest tree. Test $i+2^{-k}$ for membership starting at
$i=0$, stopping at the first success. At the logarithmic cap one
can return the cap without testing again. The equivalence in
Theorem~\ref{start} proves this algorithm correct. It also explains
why the bound improves sharply for ordinary input sizes. For instance
$R(32)=3$.

\section{Constructing shared fusion programs}\label{sec:sharing}
Start with $0$. A fusion gate takes two previously available values $u,v$, possibly the same, and stores
\[
                 u\fu v=(u+v+1)/2,\qquad |u-v|<1.
\]
All previous values remain available. The output can be any stored value. This is a straight-line program, or equivalently a representation with shared subtrees. Its size is the number of gates. Write $\F$ for the resulting set of values and $\sigma(x)$ for the least size producing $x$.

\begin{theorem}\label{program}
Let $x\in\F$, let $n=\lfloor x\rfloor$, and write the reduced denominator of $x$ as $2^k$. Then
\[
 \boxed{\max\{\lceil 2x\rceil,k\}\ \le\ \sigma(x)\
 \le\ 2n+2k(k+1)^2+2.}
\]
\end{theorem}
Thus for fixed precision the excess over the elementary lower bound is bounded independently of the integer part. On a bounded interval the number of gates is polynomial in the binary input length. In contrast $\sigma(2^j)=2^{j+1}$, since each gate raises the largest available value by at most $1/2$, and self-fusion attains this rate. No algorithm listing the gates explicitly can have polynomial running time in the binary input length on all inputs.

\head{Example.}
The number $49/32$ can be made in five gates, the minimum allowed by its denominator. Compute
\[
  a=0\fu0,\qquad b=0\fu a,\qquad c=0\fu b,\qquad
  d=b\fu c,\qquad x=b\fu d .
\]
Here $b=3/4$, $c=7/8$ and $d=21/16$. The same gate for $b$ is used three times. No input on the half-unit grid works at the last gate. The inputs $1$ and $3/2$ would require partners $17/16$ and $9/16$ respectively, both nonfusible by the digit test.

To obtain the upper bound we reverse the digit scanner, retaining
the gates already constructed. We first count the cost of a single
change in a tree. Section~\ref{sec:quadratic} improves the resulting
cubic estimate to a quadratic one.
\subsection{Changing a single leaf}

Write $b_i=2^{-i}$. A value on mesh $i$ is an integral multiple of $b_i$. Unfold a gate into a tree by recursively substituting its inputs, and count height in edges. A tree of height $h$ has value on mesh $h$, by induction. In a program of size $s$ no path traverses more than $s$ gates. This gives the denominator part of the lower bound.

\begin{lemma}\label{raise}
Let $a$ be available at unfolded height $h$. For every $i\ge h$, at most $i$ additional gates suffice to produce
\[
                          a+b_h-b_i .
\]
\end{lemma}
\begin{proof}
Select a deepest leaf in the unfolding. Replace that one occurrence of $0$ by $1-b_{i-h}$, constructed in $i-h$ gates by successively fusing with $0$. Copy just the $h$ gates on the path back to the root, reusing each unchanged sibling. The increase is halved at every step, giving the required increment $2^{-h}(1-b_{i-h})$.

To check legality, consider a copied gate $u\fu v$ where $u$ is the changed input before replacement and has height $r$. Then $v$ has height at most $r$. Both old inputs are on mesh $r$, so $v+1-u\ge b_r$. The increase in $u$ is $b_r(1-b_{i-h})<b_r$. This preserves the strict inequality even if the old margin was exactly $b_r$. The other inequality is immediate. If $i=h$ we may simply keep $a$.
\end{proof}

For instance, take $a=3/4=0\fuse(0\fuse0)$, $h=2$ and $i=4$.
Replace a deepest leaf of value $0$ by $3/4$. The two recomputed ancestors are
$0\fuse(3/4)=7/8$ and $0\fuse(7/8)=15/16$. This gives exactly
$3/4+2^{-2}-2^{-4}$, and the other two leaves are unchanged.

A positive point of $\F$ is \emph{isolated} if it has an immediate predecessor. Otherwise it is a limit. At an isolated point $a$ of reduced denominator $2^h$, the predecessor is $a-b_h$ and the maximum height is $h$ by the structural and height results above. Thus \emph{every} representation of $a$ has height $h$.

\begin{lemma}\label{back}
Suppose $a>0$ is isolated and available, $L=b_h$ as above, and $d=b_{i+1}$ with $i\ge h$. In at most $i$ gates we can prepare a single value $C$ such that for every $0\le S\le d$,
\[
 y=a-L+1-2S\quad\Longrightarrow\quad C\fu y=a+1-d-S.
\]
\end{lemma}
\begin{proof}
Take $C=a+L-2d$ by Lemma~\ref{raise}. The same $C$ works for all suffixes $S$.
Now $C\fu y=a+1-d-S$. Indeed
\[
             y-C=1-2L+2d-2S\in[1-2L,1-L]\subset(-1,1)
\]
since $0<L\le1/2$. This includes both endpoints of the suffix interval.
\end{proof}

\subsection{Reversing the digit test}

We recall the facts about the scanner used here. In the unit ending at the integer $N+1$, read the set bits of the deficit from this endpoint in decreasing order of weight. An empty prefix starts at state $a=N$. A stored prefix has value $z$, last position $\ell$ ($0$ initially), and doubling count $c$ ($0$ initially). Unless exhausted, it points to a state $a$ on mesh $\ell-c$, where $c\le\ell$. When the next position is $j>\ell$, its weight at the state is $d=b_{j-c}$. We use a fixed maximum position $k$ throughout.

The scanner keeps all earlier records. Each state is itself represented by a record in a lower unit or by $0$. At a positive limit the transition appends the scaled bit to the state. At an isolated point it obtains the predecessor by following parent pointers through a carry and possibly appending one replacement bit. In either case there is at most one recursive append, in a lower unit. All requested positions are at most $k$. These are the append and carry properties proved in Section~\ref{sec:alg}.

\head{Invariant.}
Keep a program producing the values of the stored records. For a live record also keep the following rule, usable after any extension of the program. Given an available $a+1-D$ with $0\le D\le b_{\ell-c}$, we can produce
\[
                        z-2^{-c}D
\]
in at most $\ell$ further gates. The rule for an empty prefix is the identity since $z=a+1$.

\head{Limit.}
The new state is $a-d$, the new prefix $z-b_j$, and $c$ stays fixed. Given $(a-d)+1-D$ use the old rule with $d+D$. This fits since $D\le d$ and $2d\le b_{\ell-c}$. The old rule returns $(z-b_j)-2^{-c}D$ as required.

\head{Isolated.}
The new state is $a-L$ and the shift becomes $c+1$. Given $(a-L)+1-D$, we have $0\le D\le 2d$. Use Lemma~\ref{back} with $S=D/2$ and $i=j-c-1$. Indeed $h\le\ell-c\le i$ by alignment. Feed the result to the old rule with suffix $d+D/2$. It returns
\[
                (z-b_j)-2^{-(c+1)}D .
\]
Prepare $C$ once when creating the record, using at most $i\le k$ gates. The old state $a$ remains available after the carry. Each use of the new rule costs just $1+\ell\le j$ gates at most, since $C$ is already stored.

\head{State $0$.}
One final bit exhausts the record. Construct $1-d$ in $j-c$ gates by repeatedly fusing with $0$. The old rule with suffix $d$ now gives $z-b_j$. No further rule is needed for this exhausted record.

\subsection{Counting the gates}
A new live record can be realized immediately. Self-fuse its new state twice and apply its rule with suffix $0$. This costs at most $2+j$ gates in addition to the at most $k$ gates for preparing $C$. The case of state $0$ above costs at most $k+\ell$. Thus a common bound per new record is
\[
                         B=2+2k .
\]
The rule and all earlier representations remain valid when gates are appended. This is why following an old parent pointer in a carry does not require rebuilding the corresponding program.

For $x$ strictly between $n$ and $n+1$, initialize the integers through $n+1$ in $2(n+1)$ self-fusions. Run the weak scanner on mesh $k$. It returns $x$ since $x$ is fusible. Each of the $k$ positions creates at most $n+1$ records, by induction on the upper endpoint of the current unit. A rejected append creates no required output. Consequently
\[
                     \sigma(x)\le 2(n+1)+k(n+1)B .
\]
For integers self-fusion alone suffices.

\head{Removing the factor $n+1$ from the overhead.}
Put $a=\min(n,k)$ and $r=n-a$. We may build $x-r$ first. If $r>0$, this point lies in $[k,k+1)$ on mesh $k$, so it is fusible by Theorem~\ref{start}. The left endpoint is an integer. This argument does not assume that fusibility is preserved by arbitrary subtraction. Use the preceding bound with $a$ in place of $n$, then append $2r$ self-fusions. This proves
\[
     \sigma(x)\le 2n+2+2k(k+1)^2,
\]
as claimed.

\head{Generating the program.}
In addition to its value pointer, give each live record a linked list of prepared operands. A limit transition retains the old list. An isolated transition puts $C$ at its head. Applying the rule means fusing successively with this list. Store each gate's height and a pointer to a deepest input so Lemma~\ref{raise} requires only a walk down one path and back. No tree needs to be unfolded.

There are at most $k(k+1)$ noninteger records after the initial translation. Each uses $O(k+1)$ pointer operations, including the carry and its own newly emitted gates. Thus the construction uses $O(n+(k+1)^3)$ such operations, apart from input processing, on indices of $O(\log(n+k+2))$ bits. Even sequential access gives a polynomial in the input and explicit output lengths, since every output has at least $2n$ gates. This running-time argument is informal.

\section{The largest output at a prescribed precision}\label{sec:frontier}
Every gate increases the maximum by at most $1/2$. Achieving this increase requires fusing the current maximum with itself. But self-fusion merely adds $1/2$ and cannot increase the denominator beyond $2$ if we start at $0$. How much distance must we sacrifice to attain a prescribed precision?

\begin{theorem}\label{extreme}
Let $2\le k\le m$. Define $z_0=0$, $z_1=1/2$ and $z_{j+2}=z_{j+1}\fu z_j$. Then
\[
\boxed{\displaystyle \max_{\sigma(x)\le m,\ \nu(x)\ge k} x
 = z_k+\frac{m-k}{2},\qquad
 z_k=\frac{k}{3}+\frac{1-(-1/2)^k}{9}.}
\]
The maximizing value has precision exactly $k$ and costs exactly $m$ gates.
\end{theorem}

Thus the optimal construction for this extremum is particularly simple. Always fuse the two latest values until reaching $z_k$, then self-fuse $m-k$ times. For instance, at $m=5$ and $k=4$ the construction gives
\[
0,\quad \tfrac12,\quad \tfrac34,\quad \tfrac98,\quad
\tfrac{23}{16},\quad \tfrac{31}{16}.
\]
The answer for $k=0$ is $m/2$. For $k=1$ the same upper bound holds but may fail to be attained when $m$ is even.

\head{Consequences.}
Every program producing $x$ requires at least $2x+(\nu(x)-2)/3$ gates. In particular, minimum gate count can exceed the minimum height of a representation tree by an unbounded amount. We give exact examples below. These results complement the earlier upper bound $2\lfloor x\rfloor+2k(k+1)^2+2$ for \emph{every} fusible $x$ of precision $k$. They do not determine the maximum cost over all such $x$ in a bounded interval.

\subsection{Two bounds on the stored values}
Put $C(m,k)=z_k+(m-k)/2$ for all nonnegative integers $m,k$. The increments $d_j=z_{j+1}-z_j$ satisfy $d_0=1/2$ and $d_{j+1}=(1-d_j)/2$. Induction gives $1/4\le d_j\le1/2$. Thus each fusion is legal and $C(m,k)$ is nonincreasing in $k$. Solving the first-order recurrence gives $d_j=1/3+(-1/2)^j/6$. Summation yields the displayed formula for $z_k$.

\begin{lemma}
After any $m$ gates, there is an integer $j\ge1$ such that the stored values lie on the grid $2^{-j}\mathbb Z$ and satisfy the following bounds. All are at most $A=C(m,j)$, and at most one \emph{distinct} value exceeds $B=C(m,j-1)-1/2$.
\end{lemma}
\begin{proof}
Initially take $j=1$, so $A=0$ and $B=-1/2$. In general, $A-B=d_{j-1}\in[1/4,1/2]$.

If the two inputs are equal, retain $j$. The grid suffices since $j\ge1$. The new bounds are $A+1/2$ and $B+1/2$. The output is at most the former, and every old value is at most the latter since $A\le B+1/2$.

If the inputs are different, their sum is at most $A+B$. Increase $j$ by $1$, which suffices for the division by $2$. The new bounds are
\[
 C(m+1,j+1)=\frac{A+B+1}{2},\qquad C(m+1,j)-1/2=A.
\]
The first equality follows from the recurrence for $z_{j+1}$. The first bound covers the new output and exceeds $A$. The second covers all old values. The argument allows duplicate registers and gates that never contribute to the output.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{extreme}]
A stored $x$ of precision at least $k$ forces $j\ge k$, so $x\le C(m,j)\le C(m,k)$. Using fewer gates only decreases this bound.

For the converse, $z_j$ has precision exactly $j$. This holds for $j=0,1$. If $z_{j+2}$ lay on grid $2^{-(j+1)}\mathbb Z$, then $z_{j+1}=2z_{j+2}-z_j-1$ would lie on grid $2^{-j}\mathbb Z$, a contradiction. The recurrence itself gives the required upper bound on precision. Adding $(m-k)/2$ preserves precision $k\ge2$, since the numerator on that grid changes by an even integer. The stated construction therefore attains the bound.
\end{proof}

\subsection{Minimum height and minimum size}
Unfolding a program gives a tree, and any root-to-leaf path uses at most as many gates as the program. Conversely, a short tree may require more gates than its height, even with unrestricted sharing.

The proof above gives $x\le C(\sigma(x),\nu(x))$ also at precisions $0$ and $1$. The closed form implies
\[
       6x+\nu(x)\le 3\sigma(x)+2,
\]
since $1-(-1/2)^k\le 3/2$. The Lean development also proves this convenient weaker inequality directly.

\begin{theorem}
For each integer $r\ge0$, put $x=z_{6r+2}+r$. The minimum tree height for $x$ is $6r+2$ and its minimum gate count is $8r+2$.
\end{theorem}
\begin{proof}
Take $k=6r+2$ and $m=8r+2$ in Theorem~\ref{extreme}. This gives the gate count and $\nu(x)=k$. The closed form gives $k-1<2x\le k$. By the height theorem (Theorem~\ref{th:h}) the minimum tree height is $\max\{\nu(x),\lceil 2x\rceil\}=k$. Only its elementary top-strip construction is needed here.
\end{proof}

\head{An exact algorithm for individual inputs.}
The extremal formula need not identify the shortest program for a given $x$. Our Lean function \decl{lean/Results/Shortest.lean}{140}{ENX.Sharing.shortest} first checks membership, then tries successive budgets through the proved cubic-overhead bound. It skips budgets violating the precision, magnitude or linear inequality above. Within a budget it enumerates unordered input pairs with repetition, keeping only strictly increasing outputs at most $x$. With $n$ gates left after producing $y$, the branch must have $2x\le2y+n$.

To see completeness, fix any successful program within the budget. Starting at $0$, repeatedly choose its least stored value above the current maximum until reaching $x$. Both inputs producing that value are strictly smaller by legality, so they are already available. Every selection consumes at least one remaining register of the original program. Each increase is at most $1/2$, so the pruning test succeeds along this branch. The first successful budget therefore gives a shortest program. This search may be expensive.

\section{Deleting a gate and translating an optimum}\label{sec:ray}
Set $\sigma(x)=\infty$ if no program produces $x$. Given a rational
$x$ and a budget $B$, both in binary, can one certify $\sigma(x)\le B$
with a short witness?
Even for an integer $n$ a full program can be exponentially long in
the input length. Indeed, a gate increases the current maximum by at
most $1/2$, and self-fusion adds exactly $1/2$, so $\sigma(n)=2n$.
We prove that a shortest program can always be chosen to have a short
initial part followed by repetitions of this one operation. The main
point is to preserve \emph{optimality}.

\begin{theorem}\label{ray}
If $\sigma(x)=m<\infty$ and $3m<8x+3$, then
\[
                    \sigma(x+d/2)=m+d\qquad(d=0,1,2,\ldots).
\]
\end{theorem}

\head{Why a hypothesis is needed.}
Both $15/16$ and $15/16+1/2=23/16$ cost four gates.
After $1/2,3/4$, fuse twice with $0$ to reach $7/8,15/16$.
Alternatively, fuse $1/2$ with $3/4$ to reach $9/8$, then fuse $9/8$
with $3/4$. Four gates are necessary since each gate can at most
double the common denominator.

\begin{lemma}\label{peel}
If a program of length $m$ stores $x$ and $8x>3m+1$, then a program
of length at most $m-1$ stores $x-1/2$.
\end{lemma}

\begin{proof}
A legal fusion is strictly larger than both of its inputs.
Keep only values needed for $x$, choose one producer per distinct
positive value and sort the retained values in increasing order.
This gives $0=a_0<a_1<\cdots<a_\ell=x$, where $\ell\le m$.
Call step $i$ full if $a_i=a_{i-1}+1/2$.

We first claim that in the absence of consecutive full steps,
\[
  8a_i\le3i+1,\qquad 8(a_i+a_{i-1})\le6i-2
\]
for $i\ge1$, with $8a_i\le3i$ at every nonfull step.
Indeed $a_1=1/2$ if a first step exists. At a nonfull step $i\ge2$
at least one input is at most $a_{i-2}$, giving
\[
   8a_i\le4(a_{i-1}+a_{i-2})+4\le3i.
\]
At a full step $i\ge2$ its predecessor was nonfull, so
$8a_i\le3(i-1)+4=3i+1$. In either case at least one of the
last two individual bounds saves one unit, giving the sum bound.

Since $8x>3m+1$, two consecutive full steps must occur. They give
three consecutive values $t,t+1/2,t+1$. Omit the gate producing $t+1$.
The two values strictly above $t$ so far have their translates by
$-1/2$ available, namely $t$ and $t+1/2$.

Now consider any later gate producing $z>t+1$. Each input is strictly
greater than $z-1>t$, so both translates are available by induction.
Translating both inputs preserves strict legality and translates the
output by $-1/2$. Thus even if $x=t+1$ the shorter program succeeds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ray}]
Self-fusion gives $\sigma(x+1/2)\le m+1$. If at most $m$ gates sufficed,
then $8(x+1/2)>3m+1$ would give a program for $x$ with fewer than $m$
gates by Lemma~\ref{peel}. This proves equality for one step. The
quantity $8x+3-3m$ increases by $1$ at each step, so induction applies.
\end{proof}

\section{A quadratic bound for the number of gates}\label{sec:quadratic}
Suppose $x=n+r$, with $n$ a nonnegative integer and $0\le r<1$.
If we can construct $a+r$ for some integer $0\le a\le n$, then
$2(n-a)$ self-fusions give $x$. How far can we move the construction
down without losing any possible fractional part?

Theorem~\ref{start} answers this question for a whole grid.
We use it to improve the construction in Section~\ref{sec:sharing}.
\begin{theorem}\label{cost}
For every $x\in\F$ of reduced denominator $2^k$,
\[
\boxed{2\lfloor x\rfloor+\lfloor k/3\rfloor\le \sigma(x)
\le 2\lfloor x\rfloor+B(k),\qquad B(k)\le 2+4k(k+1).}
\]
Here the sharper allowance used by the compiler is
\[
 B(k)=2+k\bigl(2(R(k)+1)+k\bigr)+\frac{k(k+1)}2 .
\]
Writing
$U(k)=\lfloor3B(k)/2\rfloor$, we have
$\sigma(x+d/2)=\sigma(x)+d$ whenever $x\ge U(k)$ and $d\ge0$ is an integer.
\end{theorem}

The cubic estimate of Section~\ref{sec:sharing} charged the maximum possible cost to
every row of every digit. We count the cost of a carry against the
change in the number of active states. This gives a quadratic bound
even for the construction of Section~\ref{sec:sharing}. Using $R(k)\le\lfloor\log_2 k\rfloor$
for $k>0$ gives $B(k)=\tfrac32 k^2+O(k\log(k+2))$.
The order of the optimal worst-case overhead remains unknown here.
\subsection{Charging the cost of a carry}
We recall the parts of the digit compiler relevant to its cost.
In the unit $[a,a+1)$ it starts with $a+1$ and subtracts the binary
digits of the deficit one at a time. A record stores a link to its
previous prefix and, separately, a link to the lower state for processing
additional digits. An exhausted record has no lower state. $0$ is
represented by a distinguished record with no lower state. Each link
to a lower state strictly decreases the integer endpoint of the unit.

Let $L(r)$ count the links obtained by repeatedly following the
lower state of $r$, ignoring all prefix links. The initial integer
record has $a+1$ links. No later record can have more. The shift counts previous increases of the binary position
offset in this unit. A lower call at shift $c$ reads position $j-c$
for the incoming position $j$. The compiler
also keeps a list of saved operands for the return path. Its length
is bounded by the record's shift $c$. This holds initially with no
operands. A limit step leaves both unchanged. An isolated step saves
one operand and increments the shift. The invariant is retained on
all previous prefixes, including the ones exposed during a carry.

\begin{lemma}\label{charge}
Consider a successful append at position $j\le k$ taking $r$ to $b$.
Allow $f$ recursive levels including this one, where $f$ is at least
the integer endpoint of $r$. If $C$ gates are emitted, then
\[
 \boxed{C+kL(r)\le 2f+j+k+kL(b).}
\]
\end{lemma}
\begin{proof}
Induct on $f$. No append succeeds when $f=0$. The shift $c$ never
exceeds the last position, which is strictly less than $j$.
If the lower state is $0$ the compiler needs at most $j-c$ gates
to form $1-2^{-(j-c)}$ and at most $c$ return gates.
Here $L(r)=1$ and $L(b)=0$.

For a positive lower state that still has a link, recurse at $j-c$ with $f-1$ levels. The
two outer records each contribute one link. The two self-fusions
and at most $c$ return gates are paid for by the decreases in $2f+j$.

Otherwise the lower state is positive and exhausted. Hence $L(r)=1$.
The carry returns a record $y$ either directly or by appending to an
earlier prefix $z$ at a position $i\le k$. In the latter case
$L(z)\ge1$ since that append succeeds. The induction bound therefore
charges at most $2(f-1)+k+kL(y)$ for the carry. This also covers a
direct return. The outer row uses at most $j-c-1$ gates to prepare the new operand
by copying a path, two self-fusions and at most $c+1$ return gates.
The path bound is \decl{lean/Results/Paths.lean}{179}{Emit.prepare\_ok}, applied to the isolated
point on the mesh of precision at most $j-c-1$. Now
$L(b)=1+L(y)$, which proves the bound.
\end{proof}

\subsection{From the scanner to exact minimization}
\begin{proof}[Proof of Theorem~\ref{cost}]
Sum Lemma~\ref{charge} over the successful digit appends.
Skipped or rejected positions leave the record unchanged and emit
no gates. Bound the fuel term at each step by $2(a+1)$.
The terms involving $L$ telescope and their net contribution to
the upper bound is nonpositive. Including the initial integer costs
at most
\[
 2(a+1)+\sum_{j=1}^k\bigl(2(a+1)+j+k\bigr)
 =2(a+1)+k(2(a+1)+k)+k(k+1)/2 .
\]
The symbolic gate list is assembled into a legal program and unused
gates are removed. Neither step increases the count. The integer case
uses just $2a$ self-fusions.

Let $n=\lfloor x\rfloor$, $r=x-n$ and $a=\min(n,R(k))$.
By Theorem~\ref{start}, $a+r$ is fusible. Compile it and add
$2(n-a)$ self-fusions. This proves the upper bound, including $k=0$.
The looser estimate follows from $R(k)\le k$ and also applies to
the construction of Section~\ref{sec:sharing}, which chose $a=\min(n,k)$.

For the lower bound we use the earlier inequality $6x+k\le3\sigma(x)+2$
and integrality of $\sigma(x)$. Finally, the deletion argument for
shared programs gives $\sigma(x+d/2)=\sigma(x)+d$ for all nonnegative integers
$d$ if $3\sigma(x)<8x+3$. For $n\ge U(k)$, we have
$3B(k)\le2n+1$, so $3\sigma(x)\le8n+1<8x+3$.
\end{proof}

\head{The least cost at a given precision.}
The lower bound in Theorem~\ref{cost} can be sharpened by one
rounding, and it is then attained for every integer part and every
precision. The following statement is not part of the formal
development.

\begin{proposition}\label{sharpmin}
For all nonnegative integers $n$ and $k$,
\[
  \min\{\sigma(x):\ x\in\F,\ \lfloor x\rfloor=n,\ \nu(x)=k\}
  =\max\{k,\ 2n+\lceil k/3\rceil\}.
\]
In particular $\sigma(x)\ge2\lfloor x\rfloor+\lceil\nu(x)/3\rceil$
for every $x\in\F$.
\end{proposition}
\begin{proof}
Let $x\in\F$ with $\lfloor x\rfloor=n$ and $\nu(x)=k$, and put
$m=\sigma(x)$. Then $m\ge k$ by Theorem~\ref{program}, and
$x\le C(m,k)$ as noted after the proof of Theorem~\ref{extreme}.
The closed form for $z_k$ gives
\[
   6x+k\le 3m+\tfrac23\bigl(1-(-1/2)^k\bigr)\le3m+1 .
\]
If $k>0$ then $x>n$, so $6n+k<3m+1$. Both sides are integers. Hence
$6n+k\le3m$, that is, $m\ge2n+\lceil k/3\rceil$. If $k=0$ then
$x=n$ and $m=2n$. This proves the lower bound.

To attain it, suppose first that $k\le3n$. For $k=0$ and $k=1$ take
$x=n$ and $x=n+1/2$, obtained by $2n$ and $2n+1$ self-fusions. For
$2\le k\le3n$ put $m=2n+\lceil k/3\rceil$, so that $m\ge k$, and
$x=z_k+(m-k)/2$. By Theorem~\ref{extreme}, $\sigma(x)\le m$ and
$\nu(x)=k$. Moreover
\[
  x=n+\frac{3\lceil k/3\rceil-k}{6}+\frac{1-(-1/2)^k}{9}.
\]
The first correction is $0$, $1/6$ or $1/3$, and the second lies in
$(0,1/6]$. Thus $\lfloor x\rfloor=n$.

Now let $k>3n$, so that the maximum equals $k$. For $n=0$ take
$x=1-2^{-k}$, obtained in $k$ gates by fusing with $0$. For $n\ge1$
compute $z_1,\ldots,z_{3n}$ in $3n$ gates and put $v=z_{3n-1}$. The
closed form gives
\[
        n-1<v<n<z_{3n}<v+1<n+1 .
\]
Put $x_{3n}=z_{3n}$ and $x_{j+1}=v\fu x_j$ for $3n\le j<k$. Each
$x_{j+1}$ is the midpoint of $x_j$ and $v+1$. So $n<x_j<v+1$ for
all $j$, the fusions are legal and $\lfloor x_j\rfloor=n$. If
$\nu(x_j)=j$, then $2^jx_j$ is odd, whereas $2^j(v+1)$ is even
because $\nu(v)=3n-1<j$. Hence $\nu(x_{j+1})=j+1$. Since
$\nu(z_{3n})=3n$, the number $x_k$ has precision $k$, and it is
obtained in $k$ gates.
\end{proof}

For example, the least cost of a fusible number in $[1,2)$ with
denominator $2^k$ is $3$ for $1\le k\le3$ and $k$ for $k\ge3$.

\head{A single bounded search.}
Use $u=\min(n,U(k))$, which may be larger than $a$.
Search at $y=u+r$ from budget $2u+\lfloor k/3\rfloor$ through
$2u+B(k)$ by iterative deepening. If $u<n$, then $u=U(k)\ge R(k)$,
and $y$ is fusible with the same reduced denominator. If the first
success uses $m$ gates, the optimal answer at $x$ is $m+2(n-u)$.
A witness needs at most $4B(k)$ explicit gates and the count
$2(n-u)$ in binary. Its total bit length also depends on the address
width and the size of the count. Search time may still be very large.

For instance, $R(32)=3$ gives $B(32)=1810$, compared with
$69{,}698$ in the first construction. Duplicate values may be
merged by redirecting later references to the first occurrence,
and gates not used in the output may be deleted.

\section{Short certificates for a binary gate budget}\label{sec:certs}

Fix $x=n+r$, where $n$ is a nonnegative integer and $0\le r<1$
has reduced denominator $2^k$. Write $A(k)=B(k)$ for the allowance
of Theorem~\ref{cost} and $C(k)=U(k)=\lfloor3A(k)/2\rfloor$.
We use $B$ without an argument for a proposed gate budget.
By Theorem~\ref{start}, $n\ge C(k)\ge R(k)$ suffices for fusibility.
\begin{theorem}\label{finite}
With $n,r,k$ as above, let $u=\min\{n,C(k)\}$ and $d=2(n-u)$.
For any nonnegative budget $B$,
\[
 \sigma(n+r)\le B
 \quad\Longleftrightarrow\quad
 d\le B\ \text{ and }\ \sigma(u+r)\le\min\{B-d,4A(k)\}.
\]
\end{theorem}
\begin{proof}
For $u=n$ use $2u+A(k)\le4A(k)$ whenever the target is fusible.
For $u<n$, the point $u+r$ is fusible and Theorem~\ref{ray} gives
$\sigma(n+r)=\sigma(u+r)+d$. The same upper bound applies to $\sigma(u+r)$.
\end{proof}

\head{A smaller instance of the same problem.}
Take $k$ to be the reduced denominator exponent of a nonnegative
dyadic input. If $B<d$, return a fixed negative instance such as
$(x,B)=(1,0)$. Otherwise replace the input by the target and budget
on the right of Theorem~\ref{finite}. The new numerator is less than
$(C(k)+1)2^k$, its denominator is at most $2^k$, and its budget is
at most $4A(k)$. Ordinary binary arithmetic performs this reduction
in polynomial time. Thus the decision problem has a kernel of
$O(k+1)$ bits, regardless of the original integer part or budget.

\head{What a verifier needs.}
For a rational $x$ in lowest terms put $k=\lfloor\log_2\operatorname{den}(x)\rfloor$.
A witness consists of a list of at most $4A(k)$ gates and a nonnegative
binary integer $d$. Reject if the list length plus $d$ exceeds $B$.
Replay the list from $0$, checking both addresses and strict legality
at each gate. If $y$ is the last value ($0$ for an empty list), accept
exactly when $y+d/2=x$.

Acceptance is sound by $d$ self-fusions. Conversely every obtainable
value is nonnegative and dyadic, so Theorem~\ref{finite} supplies a
witness whenever $\sigma(x)\le B$. A shortest initial program must have
its output last, since otherwise a proper prefix would suffice.
The witness certifies the upper bound. It need not certify that
smaller budgets fail.

\head{Complexity consequences.}
Let $w$ be the combined binary length of the original numerator and
positive denominator, and put $M=4(2+4w(w+1))$. Even without reducing the
input first, $k\le w$. The list needs $O(M\log(M+2))$ bits and the
count needs $O(\log(B+2))$ bits. After $j$ gates every stored number
is on the $2^{-j}$ grid and at most $j/2$. The reduced numerator and
denominator therefore have $O(M+1)$ bits. Equivalently one can replay
on a single grid of denominator $2^M$ using integer addition, comparison
and halving, then check the final equality by cross multiplication.
This proves that the binary budget problem is in $\mathsf{NP}$,
completing Theorem~\ref{th:shareintro} together with Theorem~\ref{cost}.

For a nonnegative dyadic input, Theorem~\ref{finite} also bounds
exhaustive search by $(4A(k)+1)^{O(A(k))}$ lists, independently of
the integer part. Trying these lists in order of length yields an
optimizer returning a compressed optimum in time $2^{O((k+1)^2\log(k+2))}$ times a
polynomial in input length. A nondyadic or negative input is rejected
directly. This leaves polynomial time in unrestricted precision open.

\head{An example.}
The gates $1/2,1,5/4,13/8$ are optimal for $13/8$ by the magnitude
bound. Since $12<8(13/8)+3$, the same four gates followed by
$2(N-1)$ self-fusions are optimal for $N+5/8$ for every integer
$N\ge1$. The optimum is $2N+2$, even for $N=10^{100}$.

\section{The work of a binary scan}\label{sec:work}
A carry may follow many pointers. The important observation is that it
also moves the next bit to the left. Charging separately for a full
carry at every recursive call therefore overestimates the work. We
show that a scan of $k$ binary places uses $O(k^2)$ operations on
records. This sharpens the estimate of Section~\ref{sec:alg}.
We begin with the scanner that skips a dyadic membership or weak
query of precision $k$ when its integer part is at least $k$.
We show that this choice sometimes forces a quadratic number of
records to be written. On a dyadic query that is not skipped, this
scanner is charged for all $k$ places. Once the test is exhausted
it keeps the answer and rejects the remaining bits, whereas the
procedure of Section~\ref{sec:alg} returns at once. At $17/16$, for
instance, the test is exhausted at the third place and the input
has four.
\parthead{Two counts}
The first count charges one unit per record created at initialization,
per bit decision, per invocation of the append operation with positive
recursion budget, and per record visited in a carry. The second count
includes the cost of finding and writing the records in a sequential list
and charges for binary arithmetic. We specify it below.

\begin{theorem}
For a scan of $k$ places starting at the integer $h$, take the target in $(h-1,h]$ in weak mode or $[h-1,h)$ in strict mode. If
$1\le h\le k$, the first count is at most $2k^2+2k$. For every
$k\ge1$, the reduced input
\[
                   t_k=k-1+2^{-k}
\]
is fusible. The membership test and the weak successor computation
both use at least $k^2/2$ units of the first count on $t_k$.
\end{theorem}

\begin{theorem}
For inputs of binary length at most $N\ge4$, the maximum charge
in the sequential list model is between $\lfloor N/4\rfloor^5$
and $Q(N)$ for each of membership and dyadic weak successor, where
\[
 Q(N)=896N^5+2688N^4+4256N^3+4752N^2+3200N+896.
\]
For either successor on arbitrary rational inputs the same upper
bound holds with $N$ equal to the sum of the input and output lengths.
\end{theorem}

The second theorem concerns a particular representation of the records
and a particular cost function. A different data structure may be
faster. The lower bound here concerns membership and weak successor.

\subsection{Why the carries add up to so little}

A record for $z>0$ represents $z=h-D$ with $h=\lceil z\rceil$.
It stores the last occupied position $\ell$ in the finite binary
expansion of $D$ ($0$ for $D=0$), a pointer to the preceding prefix,
a shift $c$, and either an exhaustion mark or a pointer to a lower
state $a$. $0$ has its own record. The record for an integer $h>0$
points to the record for $h-1$. All old records remain accessible.

A live record is one with a state pointer. A bit at position $j$
has value $2^{-j}$. An append at position $j>\ell$ tries to replace $z$ by $z-2^{-j}$.
An exhausted record rejects. A pointer to $0$ allows the append and
produces an exhausted record. If $a>0$ and its record is live, we
recurse at $a$ with position $j-c$. Otherwise $a>0$ is exhausted and
we carry in its deficit. In either recursive case the upper endpoint
of the new argument is at most $h-1$. The digit test guarantees that
the lower record's last position $d$ satisfies $d\le\ell-c$ when $a>0$.
Indeed $a$ lies on the mesh of spacing $2^{-(\ell-c)}$.

Carrying adds the last occupied bit to the deficit of $a$. Follow
parent pointers to drop the terminal run of $1$s, then append the digit $1$
at the first missing position to their left. If the run extends to
the binary point, the result is the next smaller integer, whose
record is already available.

\begin{lemma}
Suppose a carry starts at position $d$, makes $v$ visits including
the terminal lookup, and asks for an append at position $p$. Put
$p=0$ if it returns an existing integer record. Then
\[
                         v+p=d+1.
\]
\end{lemma}
\begin{proof}
At position $0$ there is one lookup and the carry ends. At a missing
positive position the carry makes one lookup and requests that position.
Otherwise it follows one parent pointer and continues one place to the
left. These three rules prove the identity by induction.
\end{proof}

Consequently $v+p\le \ell-c+1\le j$. The same inequality holds
for the live case with $v=0$ and $p=j-c$. If $f$ is the remaining
budget of recursive calls, the total work of the append is at most
$f+j$. In fact a recursive call costs at most $(f-1)+p$ by induction,
and the current invocation contributes $1+v$. A terminal call fits
the same bound. The scanner starts each append with $f\le h$.
Initialization and the $k$ decisions thus cost in all at most
\[
                    k+k(1+2k)=2k^2+2k .
\]

\parthead{Example}
At $a=9/8$ the deficit from $2$ is $.111$ in binary. The carry
visits positions $3,2,1,0$ and returns the record for $1$. At $a=7/8$
the deficit from $1$ is $.001$. The carry visits positions $3,2$
and requests an append at position $2$. Both cases give $v+p=4$.

\subsection{Inputs that force long chains}

Set $n=k-1$. For $t_k=n+2^{-k}$ the denominator is exactly $2^k$,
so the shortcut for $k\le n$ does not apply. The deficit from $k$ is
$.11\ldots1$ with $k$ $1$s. The test starts at $k$ with $k$ live
links down to $0$. A link into $0$ counts as a link.

A successful append loses at most one link in this chain. If the
child is $0$ or exhausted, the old chain has length $1$. Otherwise
the first link is retained and we apply the assertion recursively to
the child. Moreover an append on a chain of length $L$ creates at least
$L$ rows. It writes one at the root and must recurse on the remaining
chain whenever $L>1$.

Before decision $j+1$, $0\le j<k$, there are thus at least $k-j$
links. Each decision takes its bit. Indeed the current value is at
least $t_k>n$ on the $2^{-j}$ mesh, hence at least $n+2^{-j}$.
Subtracting $2^{-j-1}$ leaves at least $t_k$, including equality
at the final step. The chain is live, so the append succeeds. This
also proves that the scan ends at $t_k$, a fusible value. The final
row count $R$ satisfies
\[
                  R\ge k+\sum_{j=0}^{k-1}(k-j)=k+k(k+1)/2 .
\]
Each new row costs at least one unit of the first count.

\parthead{Sequential cost}
Write $w$ for the sum of the binary lengths of the numerator magnitude
and positive denominator, counting $0$ as one bit. For a path of $k$
places put $W=2(w+k+2)$, taking $k=0$ for a shortcut. The charge is
\[
             16C+32W(W+E+1),
\]
where $C$ counts full-subtractor cells and $E$ is the first count plus
list visits. Writing row $i$ costs $2i$ visits, so writes alone cost
$R(R+1)$. Thus the charge on $t_k$ is at least $k^5$.
Its input length is at most $3k+1$. Taking $k=\lfloor N/4\rfloor$
proves the lower bound for every $N\ge4$.

For the upper bound, the existing arithmetic and path estimates give
$w,k\le N$. Write $A(u)=u(u+1)+u$ for setup and $B(u)=(2u+2)u(u+1)$
for the reduction bound. With $r=N(N+1)$ and $s=2N^2+2N$ we have
\begin{align*}
 C &\le B(N)+2A(N)+N(3N+2)+B(2N+1),\\
 E &\le s+3(r+1)s+(r+1)+r(r+1).
\end{align*}
Indeed at most $r$ rows are present. Allow three lookups per unit
of the first count, one final probe and all writes. Substitution
with $W\le4N+4$ gives $Q(N)$.

\section{Stopping depths, missing points and cached carries}\label{sec:depth}
In the next sections $s(x)$ denotes the strict successor for all
rational queries. Put $\den(x)$ equal to the reduced denominator
of $x$, and recall $\precis(x)=\log_2\den(x)$ for dyadics.
The stopping depth $D(x)=\precis(s(x))$ counts the binary places
examined by the strict scanner on a nonnegative input.
\begin{theorem}\label{depth}
For every nonnegative dyadic $x$, both equivalences hold.
\[
\begin{array}{rcl}
x\in\F &\Longleftrightarrow& \den(s(x))\ge 2\den(x),\\
x\notin\F &\Longleftrightarrow& 2\den(s(x))\le\den(x).
\end{array}
\]
\end{theorem}

For example, $33/32$ lies in the gap between $1$ and $9/8$.
Its denominator drops from $32$ to $8$. Starting instead at $9/8$,
the next point is $19/16$, and the denominator doubles.

\parthead{An algorithmic consequence}
Computing the entire strict successor to decide membership would be
expensive. On an integer input the answer may require an enormous
number of places. Instead, after reducing the fraction and checking
that it is a nonnegative dyadic of precision $k$, run the strict
scanner for at most $\max(0,k-1)$ places. Accept exactly when it
has not stopped. On a nonmember the final bit is already unnecessary.
This assertion includes $k=0$, when the initial record is live.
\subsection{Which stopping depths occur?}
For $a\in\F$ let $h(a)$ be its maximum representation height.
We use the following established results from the height and gap theorems.
The outgoing gap has length $2^{-h(a)-1}$ and $a$ lies on the
$2^{-h(a)}$ grid. Passing to the successor raises $h$ by $1$.
For an integer $n\ge0$, every fusible $a>n$ has $h(a)>h(n)$.
These are the gap theorem, its halving property and uniqueness
of the largest gap on the tail.

\begin{proof}[Proof of Theorem~\ref{depth}]
For $x\ge n$ the strict answer $y=s(x)$ has a predecessor $a$ in
$\F$. Indeed the strict scan ends at an exhausted record and the
record invariant gives its predecessor. We have $n\le a\le x<y$.
Put $d=h(a)+1$. Since $a$ is on the grid of step $2^{1-d}$ and
$y=a+2^{-d}$, we have $D(x)=d$ exactly.
If $x\in\F$, then $x=a$, giving $\precis(x)\le d-1$.
Otherwise $x$ lies strictly between two consecutive points of
the $2^{-d}$ grid. A dyadic in this open interval must have precision
at least $d+1$. This proves both assertions by taking $n=0$.
\end{proof}

\begin{theorem}\label{spectrum}
Fix an integer $n\ge0$ and put $b=h(n)+1$. For every rational
$x\ge n$ we have $D(x)\ge b$, with equality precisely when
$n\le x<s(n)$. In $[n,n+1)$ the following sets of depths occur.
\begin{align*}
 \{D(x):x\in\F\cap[n,n+1)\}&=\{d\in\mathbb N:d\ge b\},\\
 \{D(x):n\le x<n+1,\ x\notin\F,\ \den(x)=2^k\}
   &=\{d\in\mathbb N:b\le d<k\}.
\end{align*}
\end{theorem}
\begin{proof}
The minimum and equality case follow from the gap at $a$ in the
preceding proof. To obtain any $d\ge b$, take $j=d-b$ successors
starting at $n$. By halving, the point reached is
\[
        a_j=n+2^{-h(n)}-2^{-h(n)-j}.
\]
It has depth $d$, and even $a_{j+1}$ is below $n+1$. If $k>d$,
choose $x=a_j+2^{-k}$. Its denominator is exactly $2^k$ since
$a_j$ is on the coarser grid of step $2^{1-d}$. This $x$ lies
strictly inside the gap and has depth $d$. Theorem~\ref{depth} excludes
every other depth for nonmembers.
\end{proof}

In particular the interval of possible depths for nonmembers is
empty for $k\le b$. At $k=b+1$ there is just one possible depth.

\phantomsection\label{sec:fibres}\head{How many inputs give one answer?}
Fix a gap between consecutive fusible numbers $[a,a+2^{-d})$. For each integer $r\ge0$ the rejected
nonnegative inputs on the grid of spacing $2^{-(d+r)}$ with strict
successor $a+2^{-d}$ are exactly
\[
             a+j2^{-(d+r)},\qquad 1\le j<2^r .
\]
There are $2^r-1$ of them, including none for $r=0$. At the next
precision, imposing reduced denominator exactly $2^{d+r+1}$ retains
precisely the odd indices $2j+1$, $0\le j<2^r$. The Lean theorems
\decl{lean/Results/Fibres.lean}{72}{ENX.Scan.Fibres.count} and \decl{lean/Results/Fibres.lean}{114}{exact\_count} give strictly increasing
enumerations with those finite domain sizes. The left endpoint is a
member. The right endpoint has a different strict answer.
\subsection{Keeping the active heap small}
Write $R(k)$ for the first nonnegative integer such that every
point of $2^{-k}\mathbb Z$ from that integer onward belongs to $\F$.
Theorem~\ref{start} gives
\[
  R(k)\le n\ \Longleftrightarrow\ k\le h(n)+1,\qquad
  R(k)\le\flog{k}\quad(k\ge1),\qquad R(0)=0 .
\]
The logarithmic estimate follows from $h(n)+2\ge 2^{n+1}$.
No evaluation of $h$ or of the exact threshold is needed.

\parthead{Membership and weak successor}
For a reduced nonnegative dyadic of precision $k$ with integer part
$n$, return the input as its own weak successor and accept it if
$n\ge\flog{k}$, treating $k=0$ separately. Otherwise run the original
weak scanner. The comparison uses the length of the binary expansion
of $k$. It never constructs $2^n$.

\parthead{Strict successor}
Here the final precision $k$ is unknown in advance. Theorem~\ref{spectrum} yields
$k\ge h(n)+1$, so $R(k+1)>n$. In particular
$n+1\le\flog{k+1}$. For an independent proof used in the cost
formalization, suppose instead that the $(k+1)$-grid is full above
$n$. The midpoint of the final gap would be fusible and strictly
between consecutive fusible numbers, a contradiction. Nondyadic
weak queries use the strict scanner because equality is impossible.

\parthead{Storage}
In every scan that is actually run, $n+1\le\flog{k+1}$.
Initialization uses $n+1$ rows. Each decision adds at most $n+1$
rows, since each recursive call descends to a lower unit. Thus
through $k$ decisions the heap has at most
\[
                    (k+1)\flog{k+1}
\]
rows. As an illustration, all the inputs $k-1+2^{-k}$ used to
prove the fifth-degree lower bound in Section~\ref{sec:work} now take the shortcut.

\parthead{A carry in one lookup}
A row stores the last position $d$ in a binary deficit and the
address of its parent, the prefix with that bit removed. At an
integer the last position is $0$ and the parent is the preceding
integer. The carry at position $0$ returns the parent. At positive
position $j$ different from $d$, it requests an append at $j$ in
the present row. If $j=d>0$, it continues at the parent at $j-1$.
Store the result for $j=d$ alongside each row. To fill a new entry
we need only the parent and possibly its saved result. All old
entries remain valid because all parent pointers point backwards.
The sentinel for $0$ has parent $0$. A stored result is either an
address or an address together with a position.

\subsection{What the cost theorem measures}\label{sec:cached}
The input length $w$ is the sum of the binary lengths of the
numerator magnitude and the positive denominator, allowing
unreduced fractions and counting one bit for $0$. Take $N=w$
for membership and dyadic weak queries. For either successor in
general add the length of the reduced answer to $w$ to obtain $N$.
The scanner uses $k\le N$ places. A shortcut has $k=0$.

\begin{theorem}
The program \decl{lean/Results/Cached.lean}{95}{ENX.Scan.Flat.Jump.cached} decides membership
and computes both least successors. With the charges below its
price is at most
\[
              8192(N+1)^3\bigl(1+\flog{N+1}\bigr)^2 .
\]
\end{theorem}
\begin{proof}
A pass over a list of length $L$ costs $L+1$ visits. Rows and their
saved carry results occupy parallel lists. For a decision starting
with $L$ rows and recursion budget $f$, the program reserves
$16(f+1)(L+f+1)$ visits. Each recursive level makes at most one
call and adds at most one row. The reservation permits twelve accesses
per level, two visits per position for each of the two list extensions,
and six further accesses for framing. Initialization uses the same
formula with $L=0$, $f=n+1$. Put $b=\flog{N+1}$. Each budget is
at most $b$, and $L\le(N+1)b$. Including an allowance for the
pretest gives a total event bound
\[
 E\le 8(w+1)+(N+1)16(b+1)((N+1)b+b+1).
\]
The binary arithmetic model counts full subtractor cells. Write
$A(u)=u(u+1)+u$ for setup and $J(u)=(2u+2)u(u+1)$ for reduction.
Charging a full extra setup even if the shortcut fails gives
\[
 C\le J(N)+3A(N)+N(3N+2)+J(2N+1).
\]
Substitution in $16C+32W(W+E+1)$ with $W=2(w+k+2)$ proves the
bound. Erasing the cache yields exactly the old heap at every step,
so the previous correctness and strict stopping proofs apply.
\end{proof}

This is \decl{lean/Results/Cached.lean}{153}{Jump.algorithms} in \source{lean/Results/Cached.lean}{\id{Results/Cached.lean}}.
The version \decl{lean/Results/Fast.lean}{21}{Fast.runFast} that omits the cache has a verified
$O(N^4\log(N+2))$ upper bound with the corresponding list charges.

\section{Narrow addresses and binary gcd reduction}\label{sec:quick}
We now distinguish two costs in a scan. Arithmetic on the input
requires wide words, while a reference to a stored record can use
far fewer bits. We compare three ways of charging for the same
answers and then change the arithmetic itself. The results below
refer to the functions under \source{lean/Results/Flat.lean}{\id{ENX.Scan.Flat}}. They describe
explicit charges in the formalization. In particular the lower
bounds apply to these choices of charges.
\topic{Two different improvements}
Write $\ell(k)=\lfloor\log_2 k\rfloor$ with $\ell(0)=0$. Let $d(k)$
count iterations of $\ell$ until reaching at most $1$. The first
cached scanner skips a nonnegative dyadic membership or weak query
of precision $k$ if its integer part is at least $\ell(k)$.
\decl{lean/Results/Star.lean}{59}{Star.cached} uses $\min(\ell(k),d(k)+3)$. The key height estimate is
$h(d(k)+3)+1\ge 2(k+2)$. For $k>1$, take $j=\ell(k)$. Then $h(d(j)+3)+1\ge 2(j+2)$ by induction, so the lower
bound \eqref{lower} at the next integer allows input $j+2$. That bound is at least $2^{j+3}$, since the tower
index dominates $2$ by Lemma~\ref{lem:visit} at input $j+2$
and $F_2(v)=v2^v$. This suffices since $k<2^{j+1}$. The cases $k=0,1$ follow from $h(3)\ge 6$. For strict scans, a
full grid one place finer than the answer would contain a point in the
last gap. Hence their initial record count is also at most $d(k+1)+3$
at output precision $k$. The height calculation is erased from execution.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
Program under \source{lean/Results/Flat.lean}{\id{ENX.Scan.Flat}} & Verified upper bound on price\\[2pt]\hline
\decl{lean/Results/Cached.lean}{95}{Jump.cached} & $8192(N+1)^3(1+\ell(N+1))^2$\\
\decl{lean/Results/Star.lean}{59}{Star.cached} & $8192(N+1)^3(4+d(N+1))^2$\\
\decl{lean/Results/Packed.lean}{96}{Packed.runPacked} & $32768(N+1)^3$\\\hline
\end{tabular}
\end{center}
The first two use full arithmetic words throughout. The last reprices
\decl{lean/Results/Cached.lean}{95}{Jump.cached} with unchanged answers and event counts. At $k$ places
its addresses and saved jobs fit $I=2(1+\ell(k+1))$ bits per field.
For $C$ subtractor cells, $E$ reserved list visits and $W=2(w+k+2)$,
it charges
\[
  16C+32W\bigl(W+32(w+k+2)+1\bigr)+32 I E.
\]
The inequality $(j+1)^3\le8\cdot2^j$ absorbs the logarithms. These
are precise abstract prices. The access count assigned to source
operations is a manual modeling step. Compiler and machine costs
are outside the verification.

\subsection{A cubic charge for a five-bit answer}\label{sec:packed}
The cubic estimate is sharp for \decl{lean/Results/Packed.lean}{96}{Packed.runPacked}.
Let $P_m(N)$ be the largest price for that program in mode $m$ under
a budget of $N$ bits. For membership the budget counts the input pair.
For either successor it counts the input and the reduced output pair.
For every mode and every $N\ge12$ the following two inequalities hold.
\[
 \boxed{\quad
 32\left\lfloor\frac{N-12}{4}\right\rfloor^3
 \ \le\ P_m(N)\ \le\ 32768(N+1)^3 .
 \quad}
\]
Lean states this directly as a universal upper estimate and an input
witnessing the lower estimate. It needs no convention for the maximum
of an empty set.

\topic{The witnesses}
Start the Fibonacci recurrence at $b_0=1$ and $b_1=2$.
For $n=0,1,2,\ldots$ use the fractions
\[
 x_n=\frac{b_{2n+2}}{b_{2n+3}}\,,
 \qquad \frac35,\quad\frac8{13},\quad
 \frac{21}{34},\quad\frac{55}{89},\ldots
\]
Consecutive terms are coprime. Each ratio is strictly between $1/2$
and $3/4$. The description of the first unit in Section~\ref{sec:model} therefore
excludes every $x_n$ from $\F$ and gives $3/4$ as both answers.
The output has just five bits under the pair convention.

\topic{The cost is paid before scanning}
The input has at most $4n+7$ bits since $b_i<2^{i+1}$.
Its length $w$ is at least $n+2$ since $b_{2i}\ge2^i$. Even a reduced
input goes through the same normalization code. After the initial
division of a smaller value by a larger one, Euclid's algorithm
encounters consecutive terms in descending order, since
\[
                  b_{i+2}\bmod b_{i+1}=b_i .
\]
There are at least $2n$ divisions at the fixed width $w$. Each costs
$w(w+1)$ subtractor cells, and each cell costs sixteen units. The
resulting price is at least $32n^3$. Taking $n=\lfloor(N-12)/4\rfloor$
proves the lower bound.

\topic{Interpretation}
The theorem \decl{lean/Results/ReductionCost.lean}{196}{ENX.Scan.Flat.Packed.sharp} in
\source{lean/Results/ReductionCost.lean}{\id{Results/ReductionCost.lean}} is specific to this reduction algorithm
and price model. A faster method for normalizing fractions would evade
the argument. In particular the theorem gives no cubic lower bound
for the membership problem itself. The separate theorem
\decl{lean/Results/ReductionCost.lean}{216}{Packed.live\_width} checks the narrow fields at every prefix of
each actual scan path. The price observer may use the final path length
because it does not participate in any branching decision.

\subsection{Replacing both reductions gives exponent \texorpdfstring{$2$}{2}}\label{sec:binarygcd}
The cubic cost above comes from dividing at full width in every
Euclidean round. The program \decl{lean/Results/NearCost.lean}{71}{Quick.run} changes the reduction of
the input and the reduction of the final answer. It still accepts an
arbitrary signed numerator and a positive denominator. It keeps the
saved jumps and the iterated pretest described above.

\topic{Dividing only at the end}
For two positive integers $a,b$ of at most $u$ bits each, remove a
factor of $2$ from both when possible and restore it in the answer.
If exactly one is even, halve it. Otherwise replace the larger by
half the difference, allowing $0$ for a tie. The gcd is preserved
up to the recorded factor, since an odd operand is coprime to $2$.
Each round at least halves $ab<2^{2u}$. After at most $2u$ rounds
one operand vanishes. Reserving two $u$-bit subtractors per round and
two divisions by the resulting gcd costs at most
$4u^2+2u(u+1)$ cells. The Lean proof in \source{lean/Results/Stein.lean}{\id{Results/Stein.lean}}
compares the resulting fields with the former routine.

\topic{How the bound depends on the scan}
Let $k$ count the places visited, taking $k=0$ if no scan occurs.
Write $A(k)=(1+\ell(k+1))(4+d(k+1))^2$ as above.
The address width is unchanged. We reserve $128(w+k+2)$ wide events
in place of $32(w+k+2)$ for control, including the binary gcd rounds.
With $P$ the resulting price, \decl{lean/Results/NearCost.lean}{79}{Quick.detailed} and \decl{lean/Results/NearCost.lean}{109}{Quick.algorithms}
give
\[
 P\le 12288(w+k+2)^2 + 2048(k+1)^2 A(k),
 \quad P\le 65536(N+1)^2 A(N).
\]
The second bound uses the budgets of the preceding section. Neither the final
depth nor the price bound is needed to choose the next digit.

\topic{Meaning of exponent \texorpdfstring{$2$}{2}}
Let $Q_m(N)$ denote the worst price under the budget used for $P_m$.
For each integer $p\ge1$, for all sufficiently large $N$,
\[
 (N+1)^2\le Q_m(N),\qquad Q_m(N)^p\le (N+1)^{2p+1}.
\]
The lower estimate uses the wide conversion charge. For the upper one,
put $j=\ell(N+1)$. A fixed polynomial in $j+1$ is eventually at most
$2^j$. Indeed, $(j+1)^b\le b^b2^j$ for $b\ge1$ by dividing $j$ by $b$.
Apply this with one extra power to absorb any constant.
This proves exponent $2$, leaving room for logarithmic factors.

\topic{The same inputs}
For the Fibonacci examples with $n=3i$, the denominator is odd and greater than $1$.
Membership skips the scan and both successors use two places.
Thus the new price is quadratic in input length on this subsequence,
where the old price is cubic. The larger control allowance makes the
new price higher on the small examples. See \decl{lean/Results/Exponent.lean}{69}{Quick.exponent} and
\decl{lean/Results/Separation.lean}{53}{Quick.separation} in \source{lean/Results/Exponent.lean}{\id{Results/Exponent.lean}} and \source{lean/Results/Separation.lean}{\id{Results/Separation.lean}}.
These comparisons concern the defined accounting rules only.

\subsection{Why the current list price exceeds a quadratic}\label{sec:lowercost}
For every $N\ge48$ there is a \emph{single reduced fusible input}
between 1 and 2 that fits the budget $N$ in all three modes. Count the
input for membership and include the full reduced answer for either
successor. In each case the price is at least
\[
                (N+1)^2\bigl(1+\lfloor\log_2(N+1)\rfloor\bigr).
\]
This is \decl{lean/Results/LogFloor.lean}{155}{Quick.superquadratic}. Together with the upper estimate for $P$, the upper and
lower estimates differ by at most a constant times $(4+d(N+1))^2$.
The exponent is $2$ even though the ratio to $N^2$ is unbounded.

\topic{A witness for every budget}
Put $j=\lfloor N/16\rfloor$, $k=2j+3$ and
\[
       a=2-2^{-j},\qquad t=a+2^{-k},\qquad z=t+2^{-(k+1)} .
\]
The height formula $h(a)=2j+2$ in Section~\ref{sec:single} gives $t=s(a)$
and $z=s(t)$ by gap halving. Both are below 2. Their reduced
denominators are $2^k$ and $2^{k+1}$. For example, with $N=48$
one has $a=15/8$, $t=961/512$ and $z=1923/1024$.
A fraction in this unit with denominator $2^b$ needs at most
$2b+3$ bits. Thus even the strict query with its answer needs
at most $8j+20\le N$ bits. The integer part is too small for the
pretest to skip the scan. Membership and weak successor scan $k$
places, strict successor scans $k+1$.

\topic{Why the rows grow}
At every depth $i=j,\ldots,2j+1$, the prefix value $r$ lies on the
$2^{-i}$ grid and satisfies $r\ge t>a$. Since $a$ is on that grid,
$r\ge a+2^{-i}$. In particular,
\[
        t<z\le a+2^{-(i+1)}\le r-2^{-(i+1)}.
\]
Exhaustion would make $r$ the least admissible answer, contrary to
the intervening fusible $z$. The next digit therefore triggers a
successful insertion in either mode, allocating at least one row.
With $q=j+2$ such steps, the reserved visits total at least
$16(1+\cdots+q)\ge8q^2$. Each visit costs $32$ times the address
width. Put $b=1+\lfloor\log_2(k+1)\rfloor$. The width is at least $2b$
bits. Since $N+1\le16(j+1)<8(k+1)$ and $b\ge4$, we have
$1+\lfloor\log_2(N+1)\rfloor\le b+3\le2b$. Hence
\[
  32\cdot 2b\cdot 8q^2
    \ge (N+1)^2\bigl(1+\lfloor\log_2(N+1)\rfloor\bigr).
\]

\topic{What this excludes}
\decl{lean/Results/LogFloor.lean}{169}{Quick.no\_quadratic} allows an arbitrary proposed constant and
an arbitrary minimum actual budget. Given a coefficient $C$ and a
threshold $M$, take $N=48+16M+2^C$. Then $j\ge M$, so the input
alone meets the threshold, and the logarithmic multiplier exceeds $C$. The factor comes
from charging full list passes at logarithmic address width. It leaves
open faster storage schemes and does not bound the cost of every
algorithm from below. The auxiliary \decl{lean/Results/Receipt.lean}{79}{Quick.receipt} and
\decl{lean/Results/Rounds.lean}{50}{Quick.round\_reserve} identify the two gcd contributions and check
that the allowance covers 24 events per active gcd round along with
the pretest reserve and 16 events per digit plus a framing slot.

\subsection{Matching bounds on each fixed range}
We finish the proof of Theorem~\ref{th:costintro} by giving explicit
constants.
The iterated logarithm factor in the global upper bound comes from bounding
the initial number of records in terms of the precision. On a fixed
range we can instead use the integer part of the query itself.
This gives a sharp order of growth for the same program.

\begin{theorem}[Fixed ranges]\label{fixedrange}
Fix an integer $B\ge2$. In any one of the three modes $m$, let
$Q_{m,B}(N)$ be the largest price of \decl{lean/Results/NearCost.lean}{71}{Quick.run} over input pairs
representing $0\le x<B$ with budget at most $N$. As before, charge the
input alone for membership and the input plus the full reduced answer
for either successor. The input need not be in lowest terms. Put
\[
        S(N)=(N+1)^2\bigl(1+\lfloor\log_2(N+1)\rfloor\bigr).
\]
For every $N\ge48$,
\[
 \boxed{\quad S(N)\le Q_{m,B}(N)\le
             \bigl(49152+2048(B+1)^2\bigr) S(N).\quad}
\]
\end{theorem}
The upper estimate in Lean also covers negative arguments, where the
floor converted to a natural number is $0$. The preceding construction gives the lower
estimate on the smaller open interval $(1,2)$, even when restricted
to reduced fusible inputs.

\begin{proof}[Proof of the upper estimate]
Let $k$ count places scanned and let $w$ be the input length.
The correctness proof gives $w,k\le N$. With a scan, the initial
recursion budget is $\lfloor x\rfloor+1\le B$. It stays within this bound.
At depth $i$ there are at most $(i+1)B$ rows. The initial charge
and the $k$ subsequent charges therefore reserve at most
\[
 E\le 16(k+1)(B+1)\bigl((k+1)B+B+1\bigr)
    \le32(k+1)^2(B+1)^2
\]
list visits in all. Without a scan $E=0$. Multiplication by the
address charge $64(1+\lfloor\log_2(k+1)\rfloor)$ gives the second
term of the upper bound. The arithmetic and wide control charge is
at most $12288(w+k+2)^2\le49152(N+1)^2$, proving the first term.
\end{proof}

\topic{Scope}
In \source{lean/Results/Compact.lean}{\id{Results/Compact.lean}}, the theorem
\decl{lean/Results/Compact.lean}{90}{ENX.Scan.Flat.Quick.Compact.sharp} pairs the upper bound for
all inputs with a common lower witness for all modes. Thus even
on $(1,2)$ the worst price is $\Theta(N^2\log N)$. The constants
above depend on $B$. For unrestricted inputs the question remains
whether the iterated logarithm factor in the global upper bound
can be removed. Neither estimate here is a lower bound on other
algorithms for fusibility.

\section{Further questions}\label{sec:open}
What is the worst excess of $\sigma(x)$ over $2\lfloor x\rfloor$
at precision $k$? The bounds of Theorem~\ref{cost} leave a gap
between linear and quadratic growth. This question can already
be asked on a fixed bounded interval. A separate issue is the
complexity of finding a shortest compressed program. The certificate
of Section~\ref{sec:certs} proves feasibility for a given budget.
Can the optimum be computed in polynomial time?

For the list implementation of Section~\ref{sec:quick}, can the
factor $(4+d(N+1))^2$ in the upper bound be removed when the
integer part is unrestricted? The example in $(1,2)$ forces the
ordinary logarithm in this model. It remains possible that another
representation of the records gives a faster algorithm.

\section{Formal verification and reproducibility}\label{sec:lean}
The \source{lean/lean-toolchain}{Lean 4.36.0} development proves the conjecture of ENX
(Theorem~\ref{th:main}) without restriction,
the height and order-type statements, the gap and grid estimates,
and the algorithmic results in the indicated models.
The declaration \decl{lean/Pilot.lean}{101}{Pilot.conjecture71} proves \decl{lean/Pilot/Target.lean}{60}{Pilot.Conjecture71}
without hypotheses. The proof combines
\decl{lean/Pilot.lean}{89}{Pilot.modelClosure} (Theorem~\ref{th:closure}) with
\decl{lean/Pilot/Target.lean}{98}{Pilot.conjecture\_of\_closure}, which derives the prescribed
split from closure. The declarations
\decl{lean/Pilot.lean}{97}{Pilot.model\_eq\_fusible} and \decl{lean/Pilot.lean}{147}{Pilot.model\_eq\_meek}
give the two set equalities pointwise. The internal successor statement is \decl{lean/Pilot.lean}{154}{Pilot.internal\_meek}
in Corollary~\ref{cor:meek}.

The formalization uses rational arithmetic. Every finite fusion tree
has a dyadic value by induction, and the inclusion of the rationals
in the reals preserves and reflects all comparisons in the definition
of legality and in the statement of the theorem. In particular taking
the least larger tree value gives the same successor in either
presentation. The file \source{lean/Pilot/TreeSpec.lean}{\id{Pilot/TreeSpec.lean}} gives a separate formulation using
finite trees, absolute distance and an iterated successor function.
The equivalence with the main formal statement is proved in
\decl{lean/Pilot/TreeBridge.lean}{79}{ENX.statement\_iff}. In this formulation
the existence of successors is proved from well-ordering and the
inequality $x\fuse x>x$, without using the prescribed split.

The formal and written proofs differ in some intermediate
constructions. Most importantly, the formal development defines
$\M$ one unit interval at a time, and its definition
\decl{lean/Pilot/Digit.lean}{206}{Pilot.Digit.Model} implements the
digit test of Proposition~\ref{prop:moves}, whereas here that test
is a consequence of Definition~\ref{def:model}. The relation
\decl{lean/Pilot/Digit.lean}{134}{Run} reads the positions of the
bits of a deficit, records the number of doublings as a shift and
accepts a final bit at once.
\decl{lean/Pilot/Digit.lean}{202}{Stage} adjoins one unit at a
time, so the status of a state is read from the part already
constructed.

The file \gaprule{Results/GapRule.lean} formalizes the gap rule
and proves that the two definitions give the same set. Its
declarations are in the namespace \id{ENX.GapRule}, and its
statements use only rational arithmetic. There
\gaprule{IsGapRule} states the clauses of
Definition~\ref{def:model} for a family of subsets of the grids,
and \gaprule{M} is the family defined from these clauses by
recursion. By \gaprule{M\_isGapRule} and
\gaprule{IsGapRule.unique} the clauses have exactly one solution,
as in Lemma~\ref{lem:welldef}. Theorem~\ref{th:equal} is
\gaprule{M\_eq\_fusible}, and \gaprule{M\_eq\_model} identifies the
set with that of the digit test. Theorem~\ref{th:rule} is
\gaprule{gap\_rule}, together with \gaprule{gap\_rule\_exists} for
the existence of $p$, $a$, $d$ and $S$ and
\gaprule{gap\_rule\_levels} for the assertion about $\nu$. It is
stated for the set of values of finite fusion trees and does not
mention $\M$.

The formal proof of these statements runs in the opposite direction
to the written one. It starts from the digit test, for which the
gaps are already known formally, shows that the set of that test
satisfies the clauses of Definition~\ref{def:model}, and concludes
by uniqueness. The formal statements of Theorem~\ref{th:main} and
of the later theorems of Section~\ref{sec:intro} do not mention $\M$.

The file \gapdirect{Results/GapRuleDirect.lean} formalizes the
direct arguments of Section~\ref{sec:model}. Its declarations are
in the namespace \id{ENX.GapRule.Direct}. Each theorem there assumes
only that a family of subsets of the grids satisfies the clauses of
Definition~\ref{def:model}, and it concerns the union of that
family. Neither the digit test nor the set of fusible numbers occurs
in the file, and nothing in its proofs identifies the family with
either of them. Lemma~\ref{lem:walls} is \gapdirect{wall}. Parts
(a)--(c) of Proposition~\ref{prop:dich} are \gapdirect{dichotomy},
where the second alternative of (b) is stated together with (c),
and by \gapdirect{all\_not\_isolated} the two alternatives exclude
each other. Part (d) is \gapdirect{gap\_from\_isolated}. In
Theorem~\ref{th:structure}, the description of the first unit is
\gapdirect{first\_unit\_direct}, and every positive integer is a
limit by \gapdirect{integer\_limit}. Assertions (S2) and (S3) are
\gapdirect{structure\_local}, and (S4) is
\gapdirect{wall\_structure} with \gapdirect{isolated\_rule}. The
uniqueness in Lemma~\ref{lem:welldef} is proved once more as
\gapdirect{unique\_direct}, by induction on the grids.

Two parts of (S1) are stated differently in this file.
Well-ordering is \gapdirect{ordered\_union}, which gives a least
element in every nonempty subset of the union. Its proof follows
the written one but chooses least elements where the written
proof takes a descending sequence. Closedness is
\gapdirect{outside\_gap} for rational points. Since the
formalization has no type of real numbers, \gapdirect{cut\_gap}
describes a positive real number outside $\M$ by the rationals
below it and the rationals above it, and produces a gap of $\M$
with one endpoint in each class. Corollaries~\ref{cor:gap},
\ref{cor:round} and~\ref{cor:onerule} are not proved in the file.

In the main development the derivation of the order properties of
$\M$ differs as well. For instance, for the closure argument it
suffices to approach rational outputs from below, and the required
limit statements are proved over the rationals.

The exported proof of Theorem~\ref{th:main} and its dependencies was
checked by Lean's kernel and by \source{verification/README.md}{\id{con-ron}} in verified mode.
Its axiom dependencies are propositional extensionality, classical
choice and quotient soundness.

\subsection{Public sources}\label{archive:public}
The \href{\LeanRepository}{GitHub repository}~\cite{software}
contains the \source{lean/README.md}{formalization guide}, the
\source{docs/theorems.md}{theorem index} and the
\source{verification/README.md}{verification instructions}.
Links to individual declarations use the revision
\href{\LeanRepository/commit/\revision}{\id{039676a}} so that line
numbers remain stable. The files \gaprule{Results/GapRule.lean} and
\gapdirect{Results/GapRuleDirect.lean} were added after that
revision and are linked on the main branch. To audit all 1,011 declarations and replay
the combined export and both single-theorem exports, run
\source{verification/check.sh}{\id{sh verification/check.sh}}
at the repository root. The \source{lean/final-index.tsv}{audit index}
links each name by line number to \source{lean/Audit.lean}{\id{Audit.lean}}
and the \source{lean/verification.txt}{axiom report}.
The 13 named declarations of the gap-rule file are audited
separately. The file
\href{\LeanRepository/blob/main/lean/GapRuleAudit.lean}{\id{GapRuleAudit.lean}}
prints their statements and axiom dependencies, and
\href{\LeanRepository/blob/main/lean/verify-gap-rule.sh}{\id{verify-gap-rule.sh}}
checks the axioms and replays \gaprule{gap\_rule},
\gaprule{gap\_rule\_exists}, \gaprule{gap\_rule\_levels},
\gaprule{M\_eq\_fusible} and \gaprule{M\_eq\_model} with
\id{leanchecker} and \id{con-ron}. The file
\gapdirect{Results/GapRuleDirect.lean} has 71 named declarations,
of which 63 are theorems. The file
\href{\LeanRepository/blob/main/lean/GapRuleDirectAudit.lean}{\id{GapRuleDirectAudit.lean}}
follows every declaration used in their statements and proofs. It
fails unless those from the rest of the repository are among the
87 that it lists, which are the definitions of the gap rule and
of a limit and arithmetic of grids and powers, and unless the only
axioms are the three listed above. The script
\href{\LeanRepository/blob/main/lean/verify-gap-rule-direct.sh}{\id{verify-gap-rule-direct.sh}}
runs this audit and replays the thirteen theorems named above
with both checkers. On
the main branch, \id{verification/check.sh} runs both scripts as
well.

Names below are relative to \source{lean/Results.lean}{\id{ENX}} unless otherwise indicated.
The statements in the proof sources specify the precise arithmetic,
search rules and cost functions.
\begin{itemize}
\item The membership and successor statements of Theorem~\ref{th:poly} are
\decl{lean/Results/Cursor.lean}{207}{Scan.member\_iff} and
\decl{lean/Results/Cursor.lean}{281}{Scan.successors}. The cost bound appears in
\decl{lean/Results/SinglePass.lean}{108}{Scan.Flat.Counted.algorithms}.
For Theorem~\ref{th:searchintro} see \decl{lean/Results/Weak.lean}{141}{Search.dyadic\_calls}
and \decl{lean/Results/Weak.lean}{181}{Search.binary\_calls}. The corrected recursion is
\decl{lean/Results/Recursive.lean}{167}{Recursive.recursive\_iff}.
\item Theorems~\ref{th:h} and~\ref{th:cuts} correspond to
\decl{lean/Results/Statement.lean}{61}{representation\_heights}, \decl{lean/Results/Ordinal.lean}{360}{Cuts.exact\_cut} and
\decl{lean/Results/Tower.lean}{173}{Cuts.integer\_cut}. The formal order isomorphisms use explicit
finite Cantor sums and the extra least point for $\iota$.
\item For Theorem~\ref{th:g} see \decl{lean/Results/Gaps.lean}{213}{largest\_gap}, \decl{lean/Results/Gaps.lean}{202}{tail\_half}
and \decl{lean/Results/SharpInput.lean}{78}{diagonal\_from\_three}. The sharper claims use
\decl{lean/Results/IndexCut.lean}{43}{narrow\_band}, \decl{lean/Results/IndexCut.lean}{89}{index\_cut}, \decl{lean/Results/SharpInput.lean}{52}{gap\_input\_cut},
\decl{lean/Results/SmallWalls.lean}{61}{second\_wall} and \decl{lean/Results/SmallWalls.lean}{42}{third\_wall}.
For the grid estimate see \decl{lean/Results/GridLevel.lean}{48}{grid\_additive}. The endpoint
comparison is \decl{lean/Results/GridPeak.lean}{235}{closed\_grid\_minimum}.
\item Under \source{lean/Results/Circuits.lean}{\id{Sharing}}, see \decl{lean/Results/Circuits.lean}{121}{small\_program}, \decl{lean/Results/Frontier.lean}{98}{sharp\_cap},
\decl{lean/Results/Shortest.lean}{143}{shortest\_correct} and \decl{lean/Results/Peel.lean}{150}{Optimal.ray}.
See \decl{lean/Results/Trim.lean}{143}{Emit.code\_ok} for the compiler and
\decl{lean/Results/Certificates.lean}{100}{certificate\_iff} and \decl{lean/Results/GridBudget.lean}{114}{Grid.bounded\_verifier}
for the certificates. The bit complexity and class membership
deductions are mathematical consequences of these bounds.
\end{itemize}

\subsection{Further declarations in the formalization}
\subsubsection{Grid thresholds and program size}\label{archive:grids}
For the first missing grid point see \decl{lean/Results/FirstHole.lean}{7}{ENX.Mesh.one\_hole}.
Under \source{lean/Results/Circuits.lean}{\id{ENX.Sharing}}, the bounds of Theorem~\ref{cost}
use \decl{lean/Results/Amortize.lean}{119}{Emit.charge}, \decl{lean/Results/SmallCode.lean}{67}{Emit.adaptive\_quadratic},
\decl{lean/Results/SmallCode.lean}{113}{Optimal.quadratic} and \decl{lean/Results/Tight.lean}{16}{Optimal.tail}. The sharper
certificate bound is \decl{lean/Results/Tight.lean}{93}{quadratic\_certificate}.
Proposition~\ref{sharpmin} is not formalized.

\subsubsection{Stopping depths and cached scans}\label{archive:scan}
The files below are in the \href{\LeanRepository/tree/\revision/lean/Results}{\id{Results}} directory.
For Theorem~\ref{spectrum} see \decl{lean/Results/MissSpectrum.lean}{91}{ENX.Scan.miss\_spectrum}
in \source{lean/Results/MissSpectrum.lean}{\id{MissSpectrum.lean}}. For counts of inputs with a given
answer see \decl{lean/Results/Fibres.lean}{72}{ENX.Scan.Fibres.count} and \decl{lean/Results/Fibres.lean}{114}{exact\_count}.
The next two paragraphs use names relative to \source{lean/Results/Flat.lean}{\id{ENX.Scan.Flat}}.
The implementation without cached carries is \decl{lean/Results/Fast.lean}{21}{Fast.runFast}.
For \decl{lean/Results/Cached.lean}{95}{Jump.cached} see \decl{lean/Results/Cached.lean}{153}{Jump.algorithms} in \source{lean/Results/Cached.lean}{\id{Cached.lean}}.

\subsubsection{Address widths and reduction costs}\label{archive:width}
The iterated logarithm test is used in \decl{lean/Results/Star.lean}{59}{Star.cached}.
See \decl{lean/Results/ReductionCost.lean}{196}{Packed.sharp} and \decl{lean/Results/ReductionCost.lean}{216}{Packed.live\_width} for the price
and address width of \decl{lean/Results/Packed.lean}{96}{Packed.runPacked}, with the cubic lower
bound in \source{lean/Results/ReductionCost.lean}{\id{ReductionCost.lean}}. The binary gcd proof is in
\source{lean/Results/Stein.lean}{\id{Stein.lean}}.

\subsubsection{The final implementation}\label{archive:quick}
For \decl{lean/Results/NearCost.lean}{71}{Quick.run} see \decl{lean/Results/NearCost.lean}{109}{Quick.algorithms} and \decl{lean/Results/NearCost.lean}{79}{Quick.detailed}.
The cost comparisons use \decl{lean/Results/Exponent.lean}{69}{Quick.exponent} in \source{lean/Results/Exponent.lean}{\id{Exponent.lean}}
and \decl{lean/Results/Separation.lean}{53}{Quick.separation} in \source{lean/Results/Separation.lean}{\id{Separation.lean}}.
The lower bounds use \decl{lean/Results/LogFloor.lean}{155}{Quick.superquadratic} and
\decl{lean/Results/LogFloor.lean}{169}{Quick.no\_quadratic}. The charge calculations are
\decl{lean/Results/Receipt.lean}{79}{Quick.receipt} and \decl{lean/Results/Rounds.lean}{50}{Quick.round\_reserve}.
For Theorem~\ref{fixedrange} see \decl{lean/Results/Compact.lean}{90}{Quick.Compact.sharp}
in \source{lean/Results/Compact.lean}{\id{Compact.lean}}. These charges describe the algorithms in
the formal model. Compilation and hardware timings are outside
the model.

\subsection{Verification record}\label{archive:record}
The \source{verification/replay.txt}{December 14 replay} confirmed the audit of 1,011 named
declarations, of which 13 use no axioms. All remaining dependencies
are drawn from propositional extensionality, classical choice and
quotient soundness. Both \source{verification/README.md}{\id{leanchecker}} and
\source{verification/README.md}{\id{con-ron --verified}} accepted the single-root export for the
conjecture (4,956 declarations including dependencies) and the
combined export (11,039). Both also accepted the bounded-range export of
7,068 declarations. These counts overlap. The independent checker
models some inductive blocks in process, including the Lean syntax type
and, for the last two exports, \decl{lean/Results/Records.lean}{8}{ENX.Scan.R}.

The audit of the gap-rule file on December 16 found the same three
axioms for each of its 13 named declarations. Both checkers accepted
the single-root exports of the five declarations named in
Section~\ref{archive:public}, which contain between 4,971 and
5,079 declarations including dependencies.

The audit of the file on Section~\ref{sec:model} on December 17
found the same three axioms and no dependency outside its list.
Both checkers accepted the export of its thirteen main theorems,
which contains 4,232 declarations including dependencies.

For individual checks, use \source{lean/lean-toolchain}{Lean 4.36.0}
and run the corresponding command from the directory containing
\source{lean/lakefile.toml}{\id{lakefile.toml}}. The commands below
run the axiom audit, the meekness replay, the combined replay and
the bounded-range replay, respectively.
\begin{quote}\raggedright
\source{lean/verify.sh}{\id{sh verify.sh}}\\
\source{lean/audit-export.sh}{\id{sh audit-export.sh}}\\
\source{lean/replay-combined.sh}{\id{sh replay-combined.sh}}\\
\source{lean/replay-compact.sh}{\id{sh replay-compact.sh}}
\end{quote}
The checkers validate the formal proofs. Correspondence with the
mathematical exposition requires separate inspection.

\subsection{Supplementary code}
The accompanying Python file \source{python/FusibleDigits.py}{\id{FusibleDigits.py}} implements
the prefix algorithm and includes a finite check against a separate
enumeration by legal fusions. For each height $k=1,\ldots,12$
the check compares the weak successors at all points of mesh
$2^{-k}$ from $0$ through $k/2$ with those obtained from trees
of height at most $k$. This comparison is justified by rounding
and Theorem~\ref{th:h}. All 45,069 comparisons agree. The extended checks also test the
ordinal codes on 38,422 tree values and strict successors on
27,477 rational queries in gaps. These computations serve as checks
on the implementation and examples only.

\section*{AI provenance}
This work was done substantially by AI systems, and the author is
its only human contributor.

GPT-6.3 Astra (OpenAI) produced the first version of the paper.
That version contained the proof that every fusible number is meek,
with the set $\M$ defined by the digit test of
Proposition~\ref{prop:moves}, and the consequences that now occupy
Sections~\ref{sec:height}--\ref{sec:quick}. The same system wrote the Lean
development~\cite{software}, apart from the two files on the gap rule.

Claude Fable 5.2 (Anthropic) found the gap rule and rewrote the
paper around it. Definition~\ref{def:model}, Theorem~\ref{th:rule},
the direct proof of Theorem~\ref{th:structure}, the derivation of
the digit test from the rule and the present form of
Sections~\ref{sec:intro}--\ref{sec:block} and~\ref{sec:conclusion}
are its work. The formal proof of the gap rule in
\gaprule{Results/GapRule.lean} was also written by Claude.

A review of an intermediate version by ChatGPT (OpenAI) led to two
corrections and to Proposition~\ref{sharpmin}. ChatGPT also wrote
the formal proofs of Section~\ref{sec:model} in
\gapdirect{Results/GapRuleDirect.lean}. Unpublished notes
generated by Gemini (Google) suggested parts of the digit and
exchange arguments.

The author posed the questions, directed the work and is
responsible for the paper.

\section*{Acknowledgments}
Earlier working notes on binary deficits suggested parts of the
digit and exchange arguments.

\end{document}